\documentclass{article}
\usepackage[T1]{fontenc}
\usepackage{booktabs,graphicx}
\usepackage[hyperfootnotes=false]{hyperref}
\usepackage{times,natbib,xcolor}
\usepackage{amsmath,amssymb,amsthm}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem{proposition}[theorem]{Proposition}
\newcommand{\R}{\mathbb R}
\newcommand{\E}{\mathbb E}

\newcommand{\class}{\mathrm{cls}}

\newcommand{\Lip}{\operatorname{Lip}}

\newcommand{\ind}{\mathbf 1}

\hypersetup{pdftitle={Approximate Attention Rank and State Dimension in Transformer Retrieval},pdfauthor={Zhonghan Wang},hidelinks}
\title{Approximate Attention Rank and State Dimension\\ in Transformer Retrieval}
\author{Zhonghan Wang\\\small Independent Researcher\\\small\texttt{wangzhonghan0311@gmail.com}}
\date{Preprint v5.3 $\cdot$ December 2026}
\begin{document}
\raggedbottom
\maketitle
\begin{abstract}
How many attention patterns are needed to retrieve $D\ge2$ minima over the same $T$ tokens? We center the data probabilities of every query and head in one run and stack the rows across layers. Let $\delta_T$ be the supremum over inputs of the distance to rank less than $D$ in maximum row $\ell_1$ norm. For two layers, a fixed nondegenerate target and fixed polynomial budgets on parameters and second-layer inverse temperature, uniform error $E$ at row dimension $n$ satisfies $E+C Q_*\delta_T\ge c/n^2$ for $n^2\le T^a$, $0<a<1$, where $Q_*$ measures downstream amplification. At error $T^{-a}$, even input-dependent fits with $Q_*\delta_T=O(T^{-a})$ force $n=\Omega(T^{a/2})$. With sufficient polynomial budgets, uniform attention matches this rate, whereas one head with $D$ directions and positions suffices at constant dimension.

\end{abstract}

\section{How much can one direction save?}
Consider the average of the minima of $x^2$, $(1-x)^2$ and $(2x-1)^2$ over the same $T$ scalar tokens. At error $T^{-1/2}$, one head can solve this problem in two layers with constant state dimension by asking three different questions. What if all its attention patterns are nearly combinations of two, and the two are allowed to change with the input?

Our answer depends on how far the network can amplify a small probability error. If the amplified discrepancy is of order $T^{-1/2}$ or less, the row dimension must grow as $\Omega(T^{1/4})$ under the budgets below. Even uniform averaging can attain this rate. Small singular values on samples alone give no such guarantee.

We study the continuous generalized retrieval task of \citet{yuheads}. On $T$ inputs $x_t\in[0,1]^d$, the target is
\begin{equation}\label{eq:task}
 H_T(X)=F(v_1,\ldots,v_D),\qquad
 v_i=\min_{t\in S_i} f_i(x_t).
\end{equation}
Here $|S_i|\ge T/4$. The functions $f_i:[0,1]^d\to[0,1]$ are $C^2$ with distinct unique minimizers and positive definite Hessians there. The $C^1$ scalar function $F$ on $[0,1]^D$ has no zero partial derivative at the vector of global minima. Functions are fixed. Sets may change with $T$. Throughout $D\ge2$ and $0<\epsilon<1$. We call these targets nondegenerate.

\paragraph{What to count.}
On one input, subtract the mean over data columns from each probability row. Count directions in their joint span across heads, queries and layers. Exact rank treats even an arbitrarily small new direction as a full one. We allow a different approximate span on every input and bound the largest row error in $\ell_1$. Our main result relates this error, the network's gain and its state dimension (Theorem~\ref{thm:robust}). A local interpolation argument lets us use these unrelated fits together without ever evaluating a low-rank replacement network.

\paragraph{Why count directions across rows?}
\citet[Theorem 2 and Conjecture 1]{yuheads} prove a single-layer lower bound and propose that efficient retrieval requires $Lh\ge D$ for $L$ layers of $h$ heads. For $Lh<D$ their proposed bound is $\log M=\Omega(|\log\epsilon|a_L T^{b_L}/(n_{\rm head}h))$, with $a_L,b_L>0$. We read the constant as uniform in length. The conjecture leaves the multilayer recurrence open. We allow all data rows to update as in \citet{yuinfo}. As the parallel simulation of \citet{xie} illustrates, one head can issue many different queries. Our question is how much they must differ after normalization, even when later queries adapt to earlier answers.

\begin{table*}[t]
\centering
\caption{Row dimension at uniform error $T^{-a}$, $0<a<1$, for fixed nondegenerate targets with $S_i=[T]$. Fix $d,D,L$ with $D,L\ge2$ and polynomial budgets on $M$ and later inverse temperatures. Lower bounds hold for each such choice. Upper bounds use sufficiently large fixed budgets. Positions and residuals are allowed. The first row permits input-dependent fits and any fixed $C_0\ge0$.}
\label{tab:summary}
\small
\begin{tabular}{@{}llll@{}}
\toprule
Depth & Restriction on attention across inputs & Necessary & Matching construction \\
\midrule
Two & $Q_*\delta_T\le C_0T^{-a}$ & $\Omega(T^{a/2})$ & $O(T^{a/2})$, uniform attention \\
Fixed $L$ & $\operatorname{rank} A(X)<D$ & $\Omega(T^{a/L})$ & $O(T^{a/L})$, uniform attention \\
Fixed $L$ & $\operatorname{rank} A(X)\le D$ & $\Omega(1)$ & $O(1)$, one head with positions \\
\bottomrule
\end{tabular}
\end{table*}

\section{Model and results}\label{sec:results}
There are $T$ data rows and one fixed initial classification row. Each layer uses all data keys and optionally the classification key. Fix the convention throughout. Write $U=T$ or $T+1$. With layer indices suppressed and $\alpha$ now a head index, the equations are
\begin{align}
 P^\alpha_{ts}&=
 \frac{\exp(\beta\langle Q^\alpha u_t,K^\alpha u_s\rangle)}
 {\sum_{j=1}^{U}\exp(\beta\langle Q^\alpha u_t,K^\alpha u_j\rangle)},\nonumber\\
 u'_t&=G\left(e u_t+
 O\,\mathop{\rm concat}_{\alpha}\sum_sP^\alpha_{ts}V^\alpha u_s\right).
 \label{eq:model}
\end{align}
The final layer uses only the scalar classification output. Each residual flag $e$ is zero or one. The model has no normalization, masks or extra rows. We allow layer-dependent positive inverse temperatures $\beta_\ell$. The constructions use a common value throughout each network.

Initial data states depend only on the row's own input and position. The lower bound allows arbitrary such encoders. The constructions use a one-hidden-layer encoder with a charged position table when needed. A joint encoder can read position features as inputs. In the additive case the position vector is added only after the content map. Each $G$ is a shared feed-forward map (FF) with one hidden layer and a 1-Lipschitz activation. We use hard sigmoid $\rho(u)=\min(1,\max(0,u))$ in the constructions. All affine entries including biases have magnitude at most one. Initial data and classification rows and all nonfinal output rows lie in the Euclidean unit ball. This bound excludes hidden FF activations and the final scalar. We charge all dense parameters, including zeros, repeated units, position entries, classification parameters and a slot for each adjustable inverse temperature. Their count is $M$. The final FF is scalar. We count the full row dimension $n$. We assume standard dense projections and positive widths, so dimensions and head counts are bounded by $M$. For arbitrary local encoders the lower bound need only charge the remaining network.

\subsection{One matrix for the entire computation}
Let $P(X)$ stack the $T$ data columns of every used probability row, over all heads, queries and layers. Set
\[
 A(X)=P(X)(I-\mathbf1\mathbf1^\top/T).
\]
A participating classification key affects the probabilities but is omitted here. We measure the row error by
\[
 \mathcal E_D(A)=\inf_{\operatorname{rank} B<D}
 \max_i\|A_{i,:}-B_{i,:}\|_1 .
\]

\paragraph{Rank and ablation.}
Jointly uniformizing all rows can preserve a mean even when a single ablation matters. An external observer of the original run can also encode a correction to a retrieval output in one input-dependent mixing weight (Proposition~\ref{prop:intervene}). We bound what the network generates on its own.

\paragraph{Gain after forming the first probabilities.}
Let $d_*$ be the largest rank of the vertically stacked value projections in one layer, at least one by convention. In particular $d_*\le\min(n,\sqrt M)$ by dense counting. Use Euclidean operator norms and define
\begin{align*}
 a_\ell&=1+\Lip(G_\ell)\left(1+\|O_\ell\|
 (\textstyle\sum_h\|V_\ell^h\|^2)^{1/2}\right),\\
 b_\ell&=\beta_\ell\max_h\|(Q_\ell^h)^\top K_\ell^h\|\quad(\ell>1),\quad b_1=0,\\
 Q_*&=\textstyle\prod_{\ell=1}^L a_\ell(1+b_\ell),
 \; B_*=\max_\ell b_\ell,\; q_*=Q_*e^{2B_*}.
\end{align*}
These gains charge the realized row maps and later scores. The first scores can be arbitrarily large. We use $Q_*$ for accuracy bounds and $q_*$ when controlling later attention to one exceptional token. Appendix~\ref{sec:gains} proves the propagation estimates.

\subsection{Two layers under approximate rank}\label{sec:threshold}
For a network $\mathcal N$ let
\begin{equation}\label{eq:distance}
 E=\|\mathcal N-H_T\|_\infty,\qquad
 \delta_T=\sup_X\mathcal E_D(A(X)).
\end{equation}
The fitted matrix can be chosen anew after seeing the entire input. Its entries may be signed. The basis may depend arbitrarily on $X$. By duality the row error equals
$\sup_{\|v\|_\infty\le1}\|(A-B)v\|_\infty$.
The same $B$ must work for every such test of the centered data columns. The classification column is never tested.

\begin{theorem}[Two-layer separation]\label{thm:robust}
Fix a nondegenerate target with $S_i=[T]$, $d,D$, $0<a<1$ and either classification convention. Fix $C_M,C_\beta>0$ and $p,b\ge0$. For all sufficiently large $T$, every two-layer network in \eqref{eq:model} with
\[
 M\le C_M T^p,\qquad \beta_2\le C_\beta T^b
\]
and row dimension at most an integer $n\ge1$ with $n^2\le T^a$ satisfies
\begin{equation}\label{eq:robust}
 \boxed{ E+C Q_*\delta_T\ \ge\ c/n^2. }
\end{equation}
Here $Q_*=a_1a_2(1+b_2)$. The positive constants and length threshold depend only on the fixed data above. Positions, arbitrary residual flags and unrestricted first inverse temperature are allowed.
\end{theorem}

\paragraph{The dimension cost.}
If $E\le T^{-a}$ and $Q_*\delta_T\le C_0T^{-a}$ for a fixed $C_0\ge0$, then $n^2\ge cT^a/(1+CC_0)$ inside the window. Outside it $n>T^{a/2}$ already. With sufficiently large fixed budgets, Theorem~\ref{thm:uniform} matches this rate with $\delta_T=0$. Conversely, allowing rank at most $D$ gives constant dimension by Theorem~\ref{thm:positive}. These constructions use a single head. No construction is required to attain the cap on every input.

\paragraph{The error at fixed width.}
For any $0\le\tau\le c/(2C)$, requiring $Q_*\delta_T\le\tau/n^2$ forces $E\ge c/(2n^2)$. With sufficiently large fixed budgets and residuals allowed, the infimum of $E$ is therefore $\Theta(n^{-2})$ for large $n$ in the window. The upper bound takes $m=w=\lfloor n/(2D)\rfloor-1$ in Theorem~\ref{thm:uniform}. Fix the budgets before choosing $\tau$ and taking the infimum.

\paragraph{A witness on one input.}
If $E\le c/(2n^2)$, some $X$ satisfies
\begin{equation}\label{eq:newwitness}
 \mathcal E_D(A(X))\ge c/(2C n^2 Q_*).
\end{equation}
Indeed the proof needs only a finite set of inputs, even for discontinuous encoders. There is no assertion that this tolerance is sharp. For instance, if $Q_*=O(T^\nu)$, the dimension cost above applies for $\delta_T=O(T^{-a-\nu})$. High gain can make this a very small tolerance.

\section{Using a different fit on every input}\label{sec:overview}
We explain why Theorem~\ref{thm:robust} loses only one factor of $Q_*$. Appendix~\ref{sec:robust} gives the proof.

\subsection{What must hold simultaneously?}
Give each of the $D$ minima a disjoint group of tokens. Each variable token can take a prescribed low value near its minimizer or a high filler. A guard keeps the outer derivative away from zero. Use $H$ distinct low levels per group, each repeated $k^2$ times. Changing just one minimum by one level changes the target by at least a constant times $1/H$. We will take $H$ of order $n^2$.

A natural approach would be to recover a basis from $D-1$ query rows and project the others onto it. Two difficulties arise. First, a basis chosen on one input need not work on any other. Second, solving for the coefficients can amplify a small error. For instance, the rows $(s,0),(1,t)$ with $0<s,t<1$ admit a rank-one fit with row error $st$ by changing the first row to $(s,st)$. Lower bounds on the two diagonal entries alone lose a factor.

\paragraph{Select only large masses.}
Use a table of states depending only on local choices. Denote the unnormalized weight from query $i$ to key $j$ by $w_{ij}$. Initially it is exact. For each tested query let $\Lambda_i$ be its total unnormalized weight on fixed keys. If some free group can attract more than a large constant times $\Lambda_i$, freeze the maximizing assignment of the strongest group and pin the query. A low query could itself fix a minimum, so we test low options only in the upper half of each group.

Each selection retires one group. Its probability on that group stays bounded below. Later selections put little mass on all earlier groups combined, since these groups are already fixed. Test each selected row against the group indicator centered using permanent filler positions. After $D$ selections the resulting square matrix has determinant bounded away from zero. All selections survive on \emph{one} completion, across layers. A rank-deficient fit on this input must pay constant row error up to the table discrepancy.

\subsection{From compatible fits to common records}
Otherwise the remaining denominators are comparable to their respective $\Lambda_i$ after a trim. Subtract the mean weight $\bar w_i$ on the fixed filler reservoir $\mathcal R$ and use the array
\[
 y_{ij}=(w_{ij}-\bar w_i)/\Lambda_i.
\]
This removes dependence on all choices except the query and key options. On a common input we recover $y$ by testing centered probabilities against $e_j-\mathbf1_{\mathcal R}/|\mathcal R|$ and scaling rows by the denominator divided by $\Lambda_i$. The row error increases by a bounded factor.

In layer one, suppose we ask for low queries against high keys. A token cannot be both. But up to $D$ low queries coexist with all the desired keys outside those queries' own positions. Those rectangles therefore have accurate fits, possibly unrelated. This is enough. Lemma~\ref{lem:missing} excludes $O(D)$ positions and their queries. At most $D-1$ selected rows then interpolate every remaining row off its own position with coefficients bounded by two. The proof maximizes a determinant against bounded tests. Deleting one more column preserves at least half the determinant outside a bounded set of positions.

Fit each of the four pairs of query and key options separately. Pin the exceptions and fit them again as fixed queries. In layer two the table has only fixed classification queries. All remaining attention means can now be compared using sums of just $O_D(n)$ numbers,
\[
  (\phi_\nu(j))_\nu \otimes (1,u_j),
\]
where the features are the selected rows and a constant. Their total absolute mass is bounded. The features are fixed before completing the input. This is the step that allows an input-dependent rank hypothesis.

\paragraph{Compress twice.}
Sort the low levels and use $m$ separated strips. A digit in a strip sets a prefix of $k$ tokens low, giving $k+1$ options. A bundle of $m$ digits has $(k+1)^m$ possible words before binning. At precision $\theta$ relative to its own mass, only $(1+6/\theta)^{O_D(n)}$ bins are needed. For $\theta$ a small constant times $(HQ_*)^{-1}$, polynomial gains and $n^2\le T^a$ allow $m=O(n)$, since $k$ can grow polynomially in $T$.

Binning also by total prefix length yields pairs whose minima remain separated after resetting common lows. Each such pair becomes one binary block. One merge leaves enough blocks for another because $H$ is a sufficiently large multiple of $m^2$. After the first merge, the state of a row varies across inputs agreeing on its own block by at most $\xi=O_D(a_1(\theta+\delta_T))$. Choose one representative per row and option. On each completion the resulting table perturbs second-layer probabilities by at most $4b_2\xi$ in $\ell_1$.

If fewer than $D$ groups retire, flipping a final block changes a minimum but moves the output by at most $O_D(Q_*(\theta+\delta_T))$. If all groups retire, compare their determinant to the image of a \emph{single} rank-deficient fit on the surviving completion, with entry error at most $\delta_T+4b_2\xi$. Either way,
\[
  1/H\lesssim E+Q_*(\theta+\delta_T).
\]
Absorb the $\theta$ term to obtain \eqref{eq:robust}.

\section{Joint witnesses and matching constructions}
\subsection{Rank at fixed depth}

For $D$ selected rows $i_j$ and $D+1$ distinct data columns $s_0,\ldots,s_D$ consider
\begin{equation}\label{eq:rank}
 \left|\det[P_{i_j,s_k}-P_{i_j,s_0}]_{j,k=1}^D\right|.
\end{equation}
Let $\Delta_D(P)$ be the maximum, or zero if impossible. This is unchanged by centering. Write $\sigma_D$ for the $D$th singular value of $A$.

\begin{theorem}[A common-input rank bound]\label{thm:rank}
Fix the functions in \eqref{eq:task}, $D\ge2$ and $L\ge1$. Write
\begin{align*}
 H_0&=\min(T,1/\epsilon),\\
 Z&=2+T+M^2+\max_{\ell\ge2}\beta_\ell
\end{align*}
with empty maximum zero. For sufficiently large $T$ and sufficiently small $\epsilon>0$, uniform error at most $\epsilon$ implies either
\begin{equation}\label{eq:lower}
 d_*\log(2+H_0 Q_*)\ge c H_0^{1/L}\log(2+T/H_0)
\end{equation}
or there is an input on which each of $\Delta_D(P)$, $\sigma_D(A)$ and $\mathcal E_D(A)$ is at least $Z^{-C_{D,L}}$. The left side of \eqref{eq:lower} can be replaced by $n\log Z$ after adjusting $c$.

For $L=2$, the three lower bounds in the rank alternative can be taken as
\[
 c_\eta Z^{-35D/8-\eta},\qquad
 c_\eta Z^{-11/2-\eta},\qquad
 c_\eta Z^{-21/4-\eta}
\]
respectively, for any fixed $\eta>0$.

At every fixed $L$ and $0<\epsilon\le T^{-1-\gamma}$ for fixed $\gamma>0$, one can further require either the same three $Z^{-C_{D,L}}$ witnesses or
\begin{equation}\label{eq:many}
 d_*\log(2+TQ_*)\ge c_\gamma T^{1/L}\log T .
\end{equation}
\end{theorem}

Constants and length thresholds may depend on the fixed functions, depth and any specified exponent slack. They are independent of widths, sets and network parameters. The exponents are sufficient. We do not assert optimality.

The proof gives local bounds that can be much larger. For $H$ occupied low levels and $N$ variable positions per component, under either sufficient condition in Appendix~\ref{sec:supply}, the same input gives
\begin{align}
 \Delta_D(P)&\gtrsim(\theta_1/N)^D,\nonumber\\
 \sigma_D(A)&\gtrsim\Phi/\sqrt N,\qquad \mathcal E_D(A)\gtrsim\Phi .
 \label{eq:witness}
\end{align}
Here $\theta_1$ and $\Phi$ are from \eqref{eq:schedule}. At two layers $\theta_1\asymp1/(H Q_*)$ and $\Phi\asymp\theta_1^{1+\kappa}/(H a_2)$ for arbitrarily small fixed $\kappa>0$. In particular, if $Q_*$ is bounded, all three quantities must exceed a positive constant for sufficiently small fixed accuracy and large length, \emph{even with unbounded state dimension and head count}.

\begin{corollary}[Polynomial accuracy]\label{cor:rate}
Let $\epsilon=T^{-a}$, $0<a<1$, and let later inverse temperatures be at most $T^{O(1)}$. In the absence of a rank witness as in Theorem~\ref{thm:rank},
\begin{equation}\label{eq:price}
 n\log(2+M)=\Omega(T^{a/L}\log T).
\end{equation}
\end{corollary}
\begin{proof}
If $n$ is at least a sufficiently small constant times $T^{a/L}$, use $M\ge n$. Otherwise absorb the $O(n\log T)$ part of $n\log Z$ into the lower bound.
\end{proof}

The stronger alternative \eqref{eq:many} restores a logarithmic factor below reciprocal length. Without such a witness, polynomial parameter and later temperature bounds imply $d_*\gtrsim T^{1/L}$. For fixed dimension and later temperatures polynomial in $T$ one needs $\log(2+M)\gtrsim T^{1/L}\log T$. At $\epsilon\asymp1/T$ we still only get $n\log Z\gtrsim T^{1/L}$. For $L=1$ the only used rows are classification queries. Fewer than $D$ heads force a deficit.

Theorem~\ref{thm:fine} sharpens the two-layer bound at fine precision (Appendix~\ref{sec:precision}).

\paragraph{What the other witnesses cost.}
The proof of Theorem~\ref{thm:rank} tracks signed sums of columns instead, so it can certify a determinant and singular value on the same input at arbitrary fixed depth. In the two-layer window with $H\asymp n^2$ and the hypotheses of Appendix~\ref{sec:supply}, its row estimate \eqref{eq:witness} is of order $(H Q_*)^{-1-\kappa}/(H a_2)$. Equation~\eqref{eq:newwitness} gives order $(H Q_*)^{-1}$ with no condition $T\gtrsim q_*$. It does not upgrade the other two witnesses. When $T\ge Cq_*$, Theorem~\ref{thm:front} can give a stronger first-layer bound.

\subsection{Two ways to match the bound}
For the upper bounds assume $f_i$ and $F$ are $K$-Lipschitz in maximum norm and $|F|\le K$, $K\ge1$. This holds for some constant for every fixed smooth target. The constructions do not require nondegeneracy.

\begin{theorem}[Rank $D$ suffices]\label{thm:positive}
For arbitrary nonempty $S_i$, $T\ge D$, there is a two-layer one-head approximant of error below $\epsilon$ with $n=2D(2D-1)$ and
\[
 \operatorname{rank} A(X)\le D,\qquad
 M\le C_{d,D,K}(T+\epsilon^{-p_{d,D}}).
\]
Its inverse temperature is $O_{D,K}(\log(2T)/\epsilon)$. It works under either classification convention and any residual flags.
\end{theorem}

Appendix~\ref{sec:positive} recovers the lower endpoint of a small distribution even if query labels are lost. For $D\ge3$, $Lh=2<D$, refuting the proposed head requirement with positions under \eqref{eq:model}, even at $\epsilon=T^{-2}$. At fixed accuracy this construction has bounded $q_*$, consistent with Theorem~\ref{thm:front}. Uniform layers preserving a pooled vector extend it to fixed $L>2$.

\begin{theorem}[Uniform attention]\label{thm:uniform}
For all $S_i=[T]$, arbitrary fixed $L\ge1$, $0<\epsilon<1$, $m=\lceil(8K/\epsilon)^{1/L}\rceil$ and $1\le w\le m$, a single head with residuals, no positions and $n=2D+2Dw$ suffices with
\[
 \log(2+M)\le C_{d,D,L,K}\,(m/w)\log(2Tm).
\]
Every attention row is uniform. Either classification convention works.
\end{theorem}

\begin{corollary}[Optimal error below rank $D$]\label{cor:error}
Fix a nondegenerate target $H_T$ with $S_i=[T]$, $d,D,L$ with $D,L\ge2$, $0<a<1$ and either classification convention. Allow positions and residuals. Fix $C_M,C_\beta>0$ and $p,b\ge0$ before choosing any networks. For each $T,n$ and integer $0\le r<D$, let $E_r(T,n)$ be the infimum of $\|N-H_T\|_\infty$ over networks $N$ in \eqref{eq:model} with
\[
 M\le C_M T^p,\quad \max_{\ell>1}\beta_\ell\le C_\beta T^b,\quad
 n'\le n,
\]
where $n'$ denotes the row dimension of $N$. Require $\operatorname{rank} A(X)\le r$ on every input. Set $\inf\varnothing=+\infty$.

For $T\ge T_0\ge n_0^{L/a}$, $n\ge n_0$ and $n^L\le T^a$, every fixed budget above gives $E_r(T,n)\ge c n^{-L}$. Sufficiently large fixed budgets also give $E_r(T,n)\le C n^{-L}$. The positive constants and thresholds depend only on the target, $d,D,L,K,a$, the classification convention and the budgets.
\end{corollary}
Apply Theorem~\ref{thm:rank} at error $c n^{-L}$ for the lower bound and Theorem~\ref{thm:uniform} with $w=m=\lfloor n/(2D)\rfloor-1$ for the upper bound (Appendix~\ref{sec:error}). For a reference output $Y_T$ with $\|Y_T-H_T\|_\infty\le T^{-a}$, every independently run replacement $N$ in this same class satisfies
\[
 \|N-Y_T\|_\infty\ge c n^{-L}-T^{-a}.
\]
This bound is positive exactly when $n^L<cT^a$.

Fixing budgets first matters. At any one length a polynomial family could otherwise substitute the $w=1$ network at arbitrary finite cost. For the exact caps in Table~\ref{tab:summary}, combine Corollary~\ref{cor:rate} with $w=m$ below rank $D$ and use Theorem~\ref{thm:positive} at cap $D$.

\begin{corollary}[A layer for additive positions]\label{cor:positions}
For uniform attention with strictly additive position codes and $\epsilon=T^{-a}$, $0<a<1$, the optimal worst-subset cost $n\log(2+M)$ at fixed depth $L\ge2$ is of order $T^{a/(L-1)}\log T$. This holds already for the lower bound when all sets are the same half of the positions. The upper bound uses residuals. The lower bound allows arbitrary residual flags. At depth one that case is impossible for sufficiently small error.
\end{corollary}

\begin{theorem}[Why charge later temperatures?]\label{thm:escape}
With the classification key excluded, for every fixed $D\ge3$ a smooth nondegenerate full-set target admits accuracy $T^{-2}$ with one head, $L=\lceil\log_2 D\rceil+2$ layers, residuals, fixed $n$ and polynomial $M$, yet $\operatorname{rank} A(X)\le2$ for every input. Positions are used. At $D=3,L=2$ the same rank bound is attainable for a different target with error $O(1/T)$. In the first construction a common inverse temperature of size $\exp(O_D(T^2\log T))$ suffices.
\end{theorem}

\paragraph{How the exception works.}
The counterexample uses real precision. It stores tiny exponential moments and uses large later scores to resolve their product on a positional grid (Appendix~\ref{sec:escape}). This is why a bound on parameter count alone does not suffice.

\subsection{How uniform averaging attains the rate}
Consider a scalar minimum of token values $y_t$ in a known interval $[A,A+W]$. Divide the interval into $w$ segments of length $q=W/w$ with left endpoints $l_j=A+(j-1)q$. Uniformly average, in parallel, the values
\[
 \min\{1,\exp[-\lambda(y_t-l_j)]\},
 \qquad \lambda=8m\log(2U)/W .
\]
A clipped negative logarithm of each average gives a progress variable $s_j$ from zero to $q$. Thresholds are offset so the variables are exactly $q$ for segments passed by the minimum and exactly zero for segments ahead. One segment can be partial. The sum $B=A+\sum_j s_j$ approximates the minimum to order $W/m$. Signals as small as $\exp(-\lambda q)/U$ may matter. Resolving them costs only $\exp(O((m/w)\log T))$ in gain.

The following identity makes the depth count possible. For any scalar function $\Phi$,
\begin{align*}
 \Phi(B)=\Phi(A)+\sum_{j=1}^w
 \big[\Phi(l_j+s_j)-\Phi(l_j)\big].
\end{align*}
Full segments telescope, and the partial segment finishes the calculation. To emit a channel for the next round, each summand uses only the previous endpoint, one channel average and the local token. It is therefore a function of three variables irrespective of $w$. Approximate each summand directly by a shallow network. Even the last nonlinear $F$ has a parallel expansion of this form by applying the identity once in each coordinate. Appendix~\ref{sec:uniform} accounts for tolerances, slots and all dense entries.

For a common half-set encoded additively, swap pairs across its boundary. Both content and position sums are unchanged. After a uniform first read only $L-1$ rounds can convey the swaps. Conversely, a residual layer can prepare masked features (Appendix~\ref{sec:position}).

\section{Concentration and exclusions}
We next fix any sufficiently small positive accuracy. These statements apply with arbitrary state dimension and head counts. In the next theorem $P_1,A_1$ denote the first-layer stacks.

\begin{theorem}[Distinct first-layer reads]\label{thm:front}
If $T\ge C q_*$, uniform approximation forces, on one input,
\begin{align*}
 \Delta_D(P_1)&\gtrsim Q_*^{-2D},\\
 \sigma_D(A_1)&\gtrsim Q_*^{-3/2-\kappa},\qquad
 \mathcal E_D(A_1)\gtrsim Q_*^{-1-\kappa}
\end{align*}
for any fixed $\kappa>0$. On that input $D$ distinct first-layer queries each put mass at least $c Q_*^{-2D}$ on a different data position.
\end{theorem}

Thus if $Q_*=T^{o(1)}$ and $B_*=o(\log T)$, these $D$ rows each have data logit range at least $(1-o(1))\log T$. A sharper law for the worst range reveals a cost of imposing positions additively. Write
\[
 s=\max_i(T-|S_i|),\qquad
 R=\sup_{X,t,h}\big(\max_j z^h_{tj}-\min_j z^h_{tj}\big),
\]
where $z$ denotes first-layer logits and $j$ ranges only over data keys. This extremum need not be on the rank witness input.

\begin{theorem}[Optimal first-layer range]\label{thm:span}
Fix $L\ge2$, sufficiently small fixed accuracy and an actual gain budget $q_*\le q$. Uniformly for $q_\epsilon\le q\le T$, the infimum of $R$ over approximating networks with additive input states $u_t=g(x_t)+p_t$ is
\begin{equation}\label{eq:range}
 \log(T/q)+\log(1+s/q)+O(1).
\end{equation}
Allowing a joint encoder of position and content gives $\log(T/q)+O(1)$ instead. Constants can depend on accuracy. Both upper bounds use a single head, fixed dimension, polynomially many parameters, arbitrary residual flags and either classification convention. The lower bounds also hold at depth one.
\end{theorem}

\begin{figure}[t]
\centering
\begingroup
\setlength{\unitlength}{1pt}
\definecolor{gainblue}{RGB}{24,65,134}
\definecolor{gainrust}{RGB}{161,58,20}
\definecolor{gaingreen}{RGB}{0,99,87}
\begin{picture}(222,137)
\footnotesize
\put(0,71){\makebox(0,0){\rotatebox[origin=c]{90}{$(\inf R)/\log T$}}}
\linethickness{0.5pt}
\color{black!25}
\put(27,44){\rule{144pt}{0.5pt}}
\put(27,71){\rule{144pt}{0.5pt}}
\put(27,98){\rule{96pt}{0.5pt}}
\put(27,125){\rule{96pt}{0.5pt}}
\put(99,17){\rule{0.5pt}{108pt}}
\put(171,17){\rule{0.5pt}{60pt}}
\color{black}
\put(27,17){\rule{151pt}{0.5pt}}
\put(27,17){\rule{0.5pt}{113pt}}
\put(19,17){\makebox(0,0){0}}
\put(14,44){\makebox(0,0){$1/2$}}
\put(14,98){\makebox(0,0){$3/2$}}
\put(19,71){\makebox(0,0){1}}
\put(19,125){\makebox(0,0){2}}
\put(27,8){\makebox(0,0){0}}
\put(99,8){\makebox(0,0){$1/2$}}
\put(171,8){\makebox(0,0){1}}
\put(184,16){\makebox(0,0)[l]{$\tau$}}

\color{gainrust}
\put(27,125){\rotatebox{-36.869898}{\rule{180pt}{1.35pt}}}
\put(130,120){\rule{14pt}{1.35pt}}
\put(148,120){\makebox(0,0)[l]{$s=\lfloor T/2\rfloor$}}
\color{gaingreen}
\put(27,98){\rotatebox{-36.869898}{\rule{90pt}{1.35pt}}}

\put(130,104){\rule{14pt}{1.35pt}}
\put(148,104){\makebox(0,0)[l]{$s\asymp\sqrt{T}$}}
\color{gainblue}
\linethickness{1.1pt}
\put(27,71){\rotatebox{-20.556045}{\rule{153.792pt}{1.35pt}}}
\put(130,88){\rule{14pt}{1.35pt}}
\put(148,88){\makebox(0,0)[l]{$s=0$}}
\end{picture}
\endgroup
\caption{Optimal first-layer range divided by $\log T$ in the limit, at gain budget $q\asymp T^\tau$. The three curves follow from Theorem~\ref{thm:span} for additive inputs. The middle curve joins the full-set curve at $\tau=1/2$. A joint encoder follows the full-set curve for every exclusion pattern.}
\label{fig:range}
\end{figure}

Figure~\ref{fig:range} illustrates the law. At bounded gain, excluding a fixed fraction doubles the leading range cost compared with full sets. Excluding $T^{\alpha}$ positions adds $\alpha\log T$ up to a bounded term. At growing gain this extra cost becomes bounded as soon as $q$ is comparable to the largest excluded set. Range and rank are optimized separately. The range construction uses more than $D$ groups.

\paragraph{Why exclusions cost range.}
Place a minimizer at all $s$ excluded positions. Changing any one of order $T$ eligible fillers to that minimizer changes the target by a constant. Let $p'_j$ denote the probability of the changed key $j$ at a fixed other query.

With additive embeddings the score of an external key splits into a content term and a position term. If their ranges on the relevant inputs are $A$ and $B$, then $A+B\le R$. Changing a single key gives $\sum_j p'_j\le e^A$. Competition with the already present minimizers gives $\max_j p'_j\lesssim e^B/(1+s)$. Therefore
\[
 \sum_j(p'_j)^2\lesssim e^R/(1+s).
\]
The simpler pointwise bound also gives $e^{2R}/T$. Both survive concatenation by using squared value norms as head weights. The query at the changed row is exceptional. It reaches the classification output only through an off-diagonal probability, charged once via \eqref{eq:mix}. The resulting squared influence bound \eqref{eq:square} gives the maximum of two lower bounds, which equals \eqref{eq:range} up to a constant.

For the converse, make one group of queries per coordinate and threshold. If a key is eligible let $b=1$, otherwise $b=0$. Use weights proportional to $M_0^b w$, with $M_0=1+s/u$ and $w$ a smooth or piecewise smooth content weight between one and $2T/u$. Here $u$ is proportional to the allowed gain. Return the means of $b$ and $1/w$. A known linear combination of the two cancels all ineligible contributions in the numerator. It is exactly zero in the ideal no-hit case and at least $1/(4u)$ on a hit.

To avoid needing residual labels, allocate groups in proportions with distinct subset sums. The uniform second layer obtains moments of the threshold responses. Even when responses coincide, the mass at each value identifies every group there. This recovers the matching responses continuously at fixed accuracy. Appendix~\ref{sec:span} bounds the gain of the detector, handles rounding of group sizes and gives the joint encoder variant.

\section{What do the fitted queries retrieve?}\label{sec:experiments}
We test two restricted families from \eqref{eq:model} with two layers, one head, no classification key and a uniform second read. We use final iterates and five paired seeds. Neither study measures $\delta_T$. In A every width lies outside the window of \eqref{eq:robust}, since $n^2\ge81>384^{5/8}\ge T^{5/8}$. Appendix~\ref{sec:training} gives the protocols and dense realizations.

\begin{figure*}[t]
\centering
\input{expfig}
\caption{A. Mean probability mass for each active free query, in its original row order. Each seed has four columns for the left, right and middle winners and all other tokens (L, R, M, O). B. Mean attained ranges for fits with threshold supervision only. Left, lines connect increasing lengths at fixed gain. Right, paired additive minus joint ranges at every positive exclusion count. Points may overlap. Bars span five seeds. Spans below $.15$ PDF points are omitted. The three slopes $g=2,4,8$ correspond to gain budgets $q=1088,2048,3936$.}
\label{fig:trained}
\end{figure*}

\paragraph{A. Learning a division of labor.}
For the opening example we supply three distance features and three equal position groups. Each group sees every value. In the free arm $r$ groups learn score mixtures and all three learn readouts. No assignment labels are supplied. Two controls fix the scoring directions and either fix or learn the decoder. At each width we match dense parameter count, hidden widths and temperature. Passing requires error at most $T^{-5/8}$ on all 5,378 sequences, including rare and near-tied extrema and single-token changes.

Among 870 fits, 299 missed the tolerance, with worst error $.3757$. At $n=9$, all 15 free fits with two active queries failed across three lengths. All 45 fixed omissions failed too. With three free queries all 15 passed. At $T=384,n=9$ the two-query minus three-query difference in maximum error was $.181\pm.016$ (mean $\pm$ sample SD). Each free two-query fit reached numerical rank two. What did those directions retrieve?

On separate probes with three distinct winners we assign queries to winners by calibration mass, then freeze that assignment. At $n=9$ with three free queries, every assigned winner was the unique top key on every test probe, with mean mass at least $.9849$ per assignment. Nine fits used a nonidentity permutation. With two free queries at this width, every fit had at least one group assigning less than $.10$ mean mass to each winner (Figure~\ref{fig:trained}A). At $n=201$ all 30 free fits with two or three active queries passed the error test, but only three passed the probe test. Thus finite accuracy need not entail specialization. Training failures imply no lower bound.

At $T=384$ the first common passing widths for the free arm were $201,201,9$ under caps $0,2,3$, all grid boundaries. The fixed two-query model first passed at 105. Width also changes $M$, hidden width and temperature (Table~\ref{tab:width}).

\paragraph{B. Changing the gain.}
Average the minima of $x^2$ and $(1-x)^2$ on the first $T-s$ tokens. The detector slope $g$ varies the gain from $1084.30$ to $3926.89$ equally in both encodings. Endpoints attain the full-domain ranges. Both losses penalize range. One also uses true threshold labels with a response target $1/g+.15$.

\paragraph{Held-out success can hide violations.}
All 1,220 fits met the $.05$ tolerance on the original held-out set (maximum $.04213$). A post hoc stress test found violations in \textbf{57 of 610 scalar-only fits}, all at $g=2$, and in \textbf{0 of 610} with threshold labels. Merging identical pairs at $s=0$ gives $47/565$ and $0/565$ (Appendix~\ref{sec:stress}). The worst violation reached $.05399$. The 553 remaining scalar-only fits are undecided. All 610 fits with labels have a separate uniform bound of $.04535$.

For these certified fits the mean full-set joint range rose with length and fell with gain (Figure~\ref{fig:trained}B). All 260 paired gaps at $s>0$ were positive. Increasing exclusions from half to three quarters reduced the mean gap in five of nine settings. At $s=q$ mean gaps were $8.199$ to $8.695$, versus $\log 2$ before the unknown additive constant. Length trends depend on the loss (Table~\ref{tab:budgets}). Theorem~\ref{thm:span} concerns infima and leaves $q_\epsilon$ unspecified. These fits establish neither optimality nor a universal scaling law.

\section{Related work and limits}
\paragraph{Heads and retrieval.}
\citet[Theorem 2 and Appendix E.3]{xie} already use positions as parallel workers in two single-head loops for binary inputs and Boolean decisions. Their gating mechanism adapts to continuous retrieval when the group label survives (Appendix~\ref{sec:positive}). Our layers need not share weights. The endpoint decoder also handles loss of that label. The rank lower bound concerns the joint distribution patterns a network itself must generate.

The single-layer model in \citet[Section 3]{yuheads} permits positions, whereas their two-layer experiments in Table 5 omit them. \citet[Section 3]{yuinfo} allow data and classification queries over all data keys. Their Theorem 1 and Section 6.1 concern targets involving pairs of positions. Section 5.3 and Appendix D.1 compare single-position retrieval, and Appendix C.1 tests recovery of maximizing positions. \citet[Theorem 1]{hsuxu} bound value dimension, precision and norm for linear classifiers that recover both extrema of an integer list from one shared representation. Here a nonlinear decoder need only return a single continuous function of the minima.

\paragraph{Which matrix is approximated?}
\citet{bhoja} ask which attention matrices narrow heads can represent. \citet{amsel} study query and key dimension in nearest-neighbor search. \citet[Theorem 1]{linformer} approximate the action of an attention matrix on a value column. Preserving one output allows cancellation among columns. In \eqref{eq:distance}, one fit per input must approximate all centered rows in a norm that tests every bounded value vector. Even then this fit need not be a realizable attention layer. The determinant argument in Lemma~\ref{lem:missing} uses the maximum-volume principle of cross approximation \citep{goreinov,savostyanov}. The additional issue is that each row can forbid a different column and only small common restrictions are known to admit fits.

\paragraph{Sensitivity.}
\citet[Lemma 5]{hahn} bounds single-token influence in a fixed network. \citet[Section 5.3]{chiang} use logarithmic scaling for FIRST. Other work explains the effects of normalization \citep{rofin}, dispersion of softmax weights \citep{vel}, score gaps \citep{hayase} and critical scaling in attention dynamics \citep{chen}. Theorem~\ref{thm:span} isolates the cost of exclusions at fixed gain budget. Our decoder uses stability of finite-support moments related to \citet{wuyang}. For exact injectivity of neural moment maps and the limitations of piecewise linear maps see \citet{amir}.

\paragraph{Limits.}
The guaranteed row discrepancy can be too small to resolve numerically. The proof uses worst-case real arithmetic. The error law is not uniform as $a$ approaches one, and a logarithmic gap in the resource bound remains at $\epsilon\asymp1/T$, outside the scope of Theorem~\ref{thm:robust}. Appendix~\ref{sec:first} discusses a first-layer obstruction without residuals. Appendix~\ref{sec:checks} reports finite proof checks.

\section{Conclusion}
One head can supply $D$ directions. At two layers, losing even one at the tolerance in Theorem~\ref{thm:robust} costs as much asymptotically in state dimension as uniform averaging. The causal role of each direction remains a separate question.

\label{end:body}
\section*{Impact Statement}
This work studies mathematical limits of retrieval on synthetic inputs. A rank certificate can coexist with directions that cancel in the output. Treating it as an attribution score could lead to misleading explanations or unsafe pruning decisions. Neither the proofs nor the controlled tests establish reliability or resource savings in deployed systems.

\section*{AI Disclosure Statement}
The author directed the research, set the objectives and verification criteria, reviewed the arguments and results, and takes responsibility for the paper. Generative AI tools assisted with proof development, literature checks, experimental design and code, data analysis, and drafting. Checks included reviewing the derivations, replaying predictions from stored weights, and regenerating tables and figures. The experiments use programmatically generated inputs and require no generative AI service.

\clearpage

\appendix
\section{Tracking the growth of perturbations}\label{sec:gains}
We use Euclidean norms on states. Define the layer gains
\begin{equation}\label{eq:gains}
 a_\ell=1+\Lip(G_\ell)
 \left(1+\|O_\ell\|_{\rm op}\Big(\sum_h\|V_\ell^h\|_{\rm op}^2\Big)^{1/2}\right),
 \quad
 b_\ell=\beta_\ell\max_h\|(Q_\ell^h)^\top K_\ell^h\|_{\rm op}\quad(\ell\ge2).
\end{equation}
The first gain $a_1$ is included, and $b_1$ is defined to be zero regardless of the actual first scores. Set
\[
 Q_*=\prod_{\ell=1}^L a_\ell(1+b_\ell),\qquad B_*=\max_{\ell\ge1} b_\ell,
 \qquad q_*= Q_* e^{2B_*}.
\]
These account for the Lipschitz constants of the realized row maps and operator norms of the projections. In particular $a_\ell\le C(1+M)^2$, $b_\ell\le M\beta_\ell$ for $\ell\ge2$. Indeed, the sum of squared Frobenius norms across all value projections is at most $M$, the output projection has norm at most $\sqrt M$, and the FF has Lipschitz constant at most $M$ by the same estimate for its two affine maps. Dense projection gives $n\le M$.

We give a more precise convention when the concatenated value width $m_v$ can be smaller than $n$. In any layer the raw values need only retain their common stacked image. With $V$ the vertical concatenation of its value maps, factor through the orthogonal projection onto the row space of $V$. This space has dimension at most $\min(n,m_v)$, hence at most $\sqrt M$ by $nm_v\le M$ and the charged dense value maps. The projection is a contraction and changes none of the head readouts after applying the corresponding value map. Use
\[
 d_*=\max\left(1,\max_\ell\operatorname{rank} V_\ell\right)\le \min(n,\sqrt M)
\]
as the dimension of recorded states. The argument does not require all recorded coordinates to belong to the same head. For reachability of a particular raw mean in Appendix~\ref{sec:first} one may instead keep all $n$ coordinates.

Here are two estimates used throughout. They do not depend on the number of heads. Changes in raw convex means can always be measured before the value projections. If a unit-ball table approximates row states to error $\xi$, later-layer logits differ by at most $2b_\ell\xi$ and probability rows by at most $4b_\ell\xi$ in $\ell_1$. This follows by integrating the softmax derivative, whose action on increments $v$ is $p_j(v_j-\sum_k p_kv_k)$. In particular the raw averages differ by at most $(1+4b_\ell)\xi$. Concatenating after applying the value maps costs at most the square root of the sum in \eqref{eq:gains}. No first-layer logit comparison is needed.

For the second estimate compare two actual runs at a later layer. Let $x_t$ be their preceding row-state distances and $x'_t$ their new distances, using the scalar distance if the only requested output is the classification readout. Interpolate the input states linearly. The derivative of each logit has magnitude at most $b_\ell(x_t+x_j)$. The head's raw mean therefore moves by at most
\[
 C(1+b_\ell)\left(x_t+\sum_j p_{tj}x_j\right),
\]
where $p$ denotes the head probabilities averaged over the interpolation. Every entry is at most $e^{2B_*}/T$, since all interpolated states are in the unit ball. For each $t$ choose a head maximizing this bound. Combining values, projections, residual and FF gives a row-stochastic matrix $P_\ell$ with that same entry bound, zero on any excluded key, satisfying
\begin{equation}\label{eq:transport}
 x'\le C a_\ell(1+b_\ell)(I+P_\ell)x .
\end{equation}
Unused rows at the final layer can be formally filled with stochastic rows and their output distances set to zero. The matrices may depend on the pair of runs. Normalizing each factor by two and multiplying gives, for $L\ge2$, a stochastic matrix $W$ with
\begin{equation}\label{eq:mix}
 x^{\rm out}_{\class}\le C_L(Q_*/a_1)\sum_j W_{\class,j}x^{(1)}_j,
 \qquad W_{\class,j}\le e^{2B_*}/T\quad(j\ne\class).
\end{equation}
Indeed, in the expansion of the product only the identity term lacks a mixing factor. In every other term the rightmost stochastic factor supplies the entry bound and all other factors take convex combinations. Thus one pays the exponential only once, even with many layers. For $L=1$ use the identity and the scalar classification output.

\section{Proof of the two-layer separation}\label{sec:robust}
Throughout this appendix $L=2$ and all sets are full. We prove Theorem~\ref{thm:robust} with the supremum in~\eqref{eq:distance} restricted to a finite input family chosen below. Write $\delta$ for this restricted maximum. Only the bounds of Appendix~\ref{sec:gains} and the elementary counting argument given here are needed. Write $C_D$ for positive constants depending only on $D$, which may increase between occurrences.

\subsection{Interpolation with one missing column per row}\label{sec:missing}
A query may need a different token at its own position than the key array we want to fit. We call this position its \emph{owner}. The hypothesis below tests only sets of rows that can occur together after their owner columns are omitted. In particular the sets need not share a single low-rank approximation.

\begin{lemma}[Compatible restrictions]\label{lem:missing}
Fix an integer $r\ge0$ and $\eta\ge0$. Consider a finite real matrix with column set $J$. Each row $i$ has an owner $\pi(i)\in J$ or no owner. Its entry in its own column may be undefined. For every set $I$ of at most $r+1$ rows, restrict these rows to $J\setminus\pi(I)$, omitting all their owners. Suppose this rectangle is within $\eta$ in maximum row $\ell_1$ error of some rank-at-most-$r$ matrix. The approximation may depend on $I$.

There exist at most $r$ selected rows and a set $\mathcal J$ of at most $3r$ columns containing the selected owners such that every row with owner outside $\mathcal J$, and every ownerless row, is approximated on $J\setminus(\mathcal J\cup\{\pi(i)\})$ by a linear combination of the selected rows. Each coefficient has magnitude at most $2$, and the row error is at most $2(r+1)^2\eta$. Ignore missing owners in set operations. If every row is ownerless, one may take $\mathcal J=\varnothing$ throughout.
\end{lemma}
\begin{proof}
\textbf{Step 1. A determinant ratio.}
Put $\mathcal V_0=1$. Let $\mathcal V_s$ be the maximum of $|\det(RY)|$ over selections $R$ of $s$ distinct rows and matrices $Y$ of $s$ test columns. Each test has sup norm at most one and vanishes on every selected owner. Undefined entries are omitted in the product. Set it to zero if there are too few rows. Maxima exist by compactness. Then
\begin{equation}\label{eq:rratio}
 \mathcal V_{r+1}\le (r+1)^2\eta \mathcal V_r .
\end{equation}
For any $r+1$ rows, the approximating rows on their common rectangle have a linear dependence. Normalize its largest coefficient in magnitude to one. Replace that actual row by the corresponding combination of actual rows, preserving absolute determinant. The new row has $\ell_1$ norm at most $(r+1)\eta$ on the rectangle. Each cofactor is bounded by $\mathcal V_r$, since deleting a row relaxes the support restriction. Expansion gives~\eqref{eq:rratio}.

\paragraph{Step 2. Removing another owner's column.}
Take the largest $s\le r$ with $\mathcal V_s>0$. Then $\mathcal V_{s+1}/\mathcal V_s\le(r+1)^2\eta$, using~\eqref{eq:rratio} if $s=r$ and zero otherwise. If $s=0$, $\mathcal V_1$ bounds each row on its allowed columns in $\ell_1$. For $r=0$ we have $\mathcal V_1\le\eta$ by the ratio bound, while for $r>0$ it is zero. Use the empty list and $\mathcal J=\varnothing$.

For $s>0$ let $R$ be the maximizing rows restricted to the complement of their owners, $Y$ the maximizing test matrix there, and $S=RY$. Every row of $S^{-1}R$ has $\ell_1$ norm at most one. Replacing column $a$ of $Y$ by a test $\chi$ multiplies $\det S$ by $(S^{-1}R\chi)_a$. By maximality its magnitude is at most one whenever $\|\chi\|_\infty\le1$. Now use duality.

Exclude the selected owners and each column $j$ with $\sum_a |(S^{-1}R)_{aj}|>1/2$. At most $2s$ additional columns qualify since the total absolute sum is at most $s$. For any remaining owner $j$, zero its row in $Y$ to form $Y'$. The rank-one determinant identity gives
\[
 \frac{\det(RY')}{\det S}
 =\det\!\left(I-(S^{-1}R)_{:,j}Y_{j,:}\right)
 =1-Y_{j,:}(S^{-1}R)_{:,j}\ \ge\ \frac12 .
\]
Indeed each test entry has magnitude at most one. Thus $|\det(RY')|\ge\mathcal V_s/2$ with no condition number assumption. For an ownerless row use $Y'=Y$. If no row has an owner, skip all exclusions, including the large columns.

\paragraph{Step 3. Interpolate.}
Fit row $i$ on these $s$ tests by the selected rows. Cramer's rule gives coefficients at most $2$ because the replacement determinant is admissible for $\mathcal V_s$. The retained tests vanish at every new owner and still vanish at the replaced row's owner. Append row $i$ and one test supported off all their owners, with signs chosen to attain the residual $\ell_1$ norm there. Subtract the fitted combination from the last row. The absolute determinant equals $|\det(RY')|$ times this residual norm and is at most $\mathcal V_{s+1}$. For a selected row use its unit coefficient, without appending a duplicate. Restricting further to omit $\mathcal J$ can only decrease the error. The error is at most $2\mathcal V_{s+1}/\mathcal V_s$, as claimed.
\end{proof}

Two details distinguish this argument from interpolation on a complete matrix. We maximize over bounded tests, so column replacement controls a \emph{row sum} by duality. Deleting one additional owner must preserve the determinant even if the maximizing rows are ill-conditioned. One cannot simply complete the missing entries first. In a $3\times3$ array with its diagonal missing, put ones at $(1,2),(2,3),(3,1)$ and zeros in the reverse positions. Any pair of rows has only one common observed column, but the two directed cycle products in a rank-one completion would have to agree.

\subsection{Inputs and selection of large masses}\label{sec:rtest}
Write $z_i=\min f_i$. There are disjoint neighborhoods of the minimizers, a common filler outside them and small constants $\lambda,\zeta>0$ as follows. Each neighborhood realizes all levels $[z_i,z_i+\lambda]$ of its own function. On the other neighborhoods and the filler, $f_i>z_i+2\lambda$. On the product of the level intervals, $|\partial_iF|\ge\zeta$. Take small disjoint relative balls leaving room for the filler. A segment in the cube starting at a minimizer realizes an interval even at a boundary point. Uniqueness gives positive gaps on the other closed balls. Shrink $\lambda$ last, using continuity of the partial derivatives.

\paragraph{Binary product.}
For integers $H,k\ge1$ take $N=Hk^2\le T/(8D)$ variable positions per group, all disjoint. Give group $i$ a fixed guard at level $z_i+3\lambda/4$. The $H$ low levels are
\[
 z_i+\lambda/4+j\lambda/(4H),\qquad 1\le j\le H,
\]
each repeated $k^2$ times. Every variable position independently chooses its low token or the filler (high). All other data rows are fillers, including a permanent reservoir $\mathcal R$ with $|\mathcal R|\ge T/2$ for large $T$. Changing a group minimum between distinct grid or guard levels changes the target by at least $g_0/H$, where $g_0=\min\{1,\lambda\zeta/4\}$, by the mean value theorem. The guards keep all minima in the derivative box, and a change in one group cannot move any other minimum.

Later a free block consists of original positions of one group with two joint assignments. Within an active group every low block minimum is below every high block minimum and every fixed level of that group. Choices of different blocks are independent. A completion specifies all remaining bits, giving one input. Groups that are retired are fixed permanently. All original indices of a free block count as free even if their two states coincide. All other indices count as fixed.

\paragraph{Local tables.}
On a given product each fixed row (including the classification row) has one table state. A free row has a state for each bit of its block. These states are all in the Euclidean unit ball. A table's error $\xi$ bounds the largest Euclidean distance from the actual input state to that layer, over rows and completions. For the first layer use the exact encoder table. For the second layer take representatives after the first merge as specified in Appendix~\ref{sec:rclose}. Once chosen, a layer's table is restricted along with the product, never recomputed. The second layer uses only classification queries.

\paragraph{Selection at either layer.}
Work on the local table of the current layer. A potential query $i$ specifies a row, head and allowed local option. Let $\Lambda_i$ be the sum of the positive unnormalized weights $w_{ij}$ over all fixed participating keys, including the classification key if present. Set $\Upsilon=4D!(2D)^D$. In the first layer, sort free singletons in each group by increasing low level, breaking ties arbitrarily. Test all fixed queries and all high queries, but only low queries above the first $\lfloor N_g/2\rfloor$ ranks in a group of size $N_g$. In layer two use the reduced product, skip the ordering step and test all classification queries.

For each tested query maximize the total unnormalized weight on the free keys of a single group over groups and compatible assignments, obtaining $W_i$. Use the full product for keys, including the lower half. For a free query its own block must agree with its option but still counts in the group sum. If any tested query has $W_i>\Upsilon \Lambda_i$, select one such query, record its winning set of free indices, pin the winning group's maximizing assignment and retire that group. If the selected query is still free in another group, pin its option. If it is low, keep only strictly lower levels there free, fixing other unpinned positions high. A high query requires no other changes. Recompute after each selection.

\paragraph{Stopping the test.}
If no tested query qualifies, fix the lower half high in each surviving group in layer one. Skip this cut in layer two. Every remaining query, including a newly fixed high query, was tested. Here and below a weight is evaluated on the table, with the denominator taken over exactly the keys used by the network. Throughout the resulting product its denominator $Z_i$ satisfies
\begin{equation}\label{eq:rdenom}
 \Lambda_i\le Z_i\le (1+D \Upsilon)\Lambda_i.
\end{equation}
Indeed $Z_i$ was bounded by $\Lambda_i+DW_i$ before the cut. Update $\Lambda_i$ once after the cut, since it can only increase, and freeze it. If the selection count reaches $D$, go directly to the determinant in Appendix~\ref{sec:rcert}. Each selection retires one group. Appendix~\ref{sec:rmerge} checks the supply of strictly lower positions.

\subsection{Short records from compatible restrictions}\label{sec:rfeatures}
After~\eqref{eq:rdenom} put $r=D-1$. Let $\rho$ bound the maximum row $\ell_1$ distance between table and actual probabilities on every completion. Use $\rho=0$ in layer one and $\rho=4b_2\xi$ in layer two.

\paragraph{Removing the denominator.}
Let $\bar w_i$ be the average weight on $\mathcal R$. For query option $i$, a free key $j$ with compatible block bit $\tau\in\{0,1\}$ gives
\[
 y_{ij}(\tau)=\frac{w_{ij}(\tau)-\bar w_i}{\Lambda_i},\qquad
 \frac{w_{ij}(\tau)}{\Lambda_i}=\frac{T\bar w_i}{\Lambda_i}\frac1T+y_{ij}(\tau),
 \qquad 0\le \frac{T\bar w_i}{\Lambda_i}\le 2.
\]
The last bound follows since $\Lambda_i\ge |\mathcal R|\bar w_i$ and $|\mathcal R|\ge T/2$.

On any rectangle of query options and free keys simultaneously realized by one completion, test the data probabilities against $\mathbf1_{\{j\}}-|\mathcal R|^{-1}\mathbf1_{\mathcal R}$ for each column $j$, then scale row $i$ by $Z_i/\Lambda_i$. This recovers $y$ from the table. Although $Z_i$ depends on the other keys, it cancels, so $y_{ij}(\tau)$ does not.

The tests have zero sum, ignore centering and multiply row $\ell_1$ error by at most $1+T/|\mathcal R|\le3$ before scaling. By~\eqref{eq:rdenom}, each rectangle is within
\begin{equation}\label{eq:reta}
 \eta=3(1+D \Upsilon)(\delta+\rho)
\end{equation}
of rank at most $r$ in maximum row $\ell_1$. Apply the same tests and scalings to the corresponding rows of an optimal fit to the actual centered stack on this input. Rank cannot increase. Such a fit exists by closedness and compactness of a bounded sublevel set.

\paragraph{Moving queries in layer one.}
Make four arrays $y$, one for each common query bit and common key bit. Free blocks are singletons. Each free query owns its position. Omit its own column even for equal bits. For any set of rows, assign the query bit to all their owners and the key bit to every other free position. This works for several heads at one owner. Thus~\eqref{eq:reta} holds on the rectangle in Lemma~\ref{lem:missing}. Apply the lemma to each array and fix the union of exceptional sets high, at most $12r$ positions. Retain each selected row numerically on the remaining columns even if its query option is no longer available.

\paragraph{Fixed queries.}
Include every fixed query, in particular the exceptions at their high option, retaining $\Lambda_i$ from~\eqref{eq:rdenom}. For each key bit, set all remaining free blocks to that bit and apply the ownerless case of Lemma~\ref{lem:missing}. Include the newly fixed keys in the full denominator $Z_i$, leaving the scale $\Lambda_i$ unchanged. The bounds~\eqref{eq:rdenom} persist by restriction. This suffices for layer two, where all table queries are fixed and keys in a block share one bit.

\paragraph{Result.}
The shared features $\phi_\nu(j,\tau)$ are $1/T$ and at most $6r$ selected rows, each supported on its associated key bit. Each selected row has absolute sum at most $3+D\Upsilon$, since its row sum before taking the difference is at most $1+D\Upsilon$ by~\eqref{eq:rdenom}, and $T\bar w_i/\Lambda_i\le2$. At selection time use its query option and put every other free key at the array's key bit, omitting the query column if present.

For each query option $i$ there are coefficients $|\alpha_{i\nu}|\le 2$ such that on every completion with that option,
\[
 \sum_j\left| \frac{w_{ij}(\tau_j)}{\Lambda_i}
 -\sum_\nu \alpha_{i\nu}\phi_\nu(j,\tau_j)\right|\le 4D^2\eta .
\]
Sum over the remaining free keys outside the query's block, with block bits $\tau_j$. Use $T\bar w_i/\Lambda_i$ for $1/T$. For each key bit use the fit from the matching query array, setting the other arrays' coefficients to zero. Restrict to columns taking that key bit and sum the two bounds of $2D^2\eta$ each. The coefficients are fixed for the query option before any of the other free bits are chosen. The omitted self key, if present, is unchanged when comparing completions at a fixed query option.

\subsection{Merging blocks}\label{sec:rmerge}
For table input $u_j(\tau)$ at a remaining position use the record
\[
 v_j(\tau)=\big(\phi_\nu(j,\tau)\big)_\nu\otimes(1,u_j(\tau)).
\]
Its dimension is at most $s_0=(1+6r)(n+1)$. For a bundle $\mathcal B$ of blocks put
\[
 \omega_{\mathcal B}=\sum_{U\in\mathcal B}\max_{\tau=0,1}\sum_{j\in U}\sum_\nu|\phi_\nu(j,\tau)|.
\]
Over disjoint bundles the sum of $\omega_{\mathcal B}$ is at most $2+6r(3+D\Upsilon)$, by summing over both bits and using Appendix~\ref{sec:rfeatures}. In any assignment, the sum of the $v_j(\tau)$ in a bundle has norm at most $\sqrt2 \omega_{\mathcal B}$.

For $0<\theta<1/2$ a maximal $\theta \omega_{\mathcal B}/2$-separated net partitions this ball into bins of diameter at most $\theta \omega_{\mathcal B}$, numbering at most $(1+6/\theta)^{s_0}$ by packing balls of radius $\theta \omega_{\mathcal B}/4$. Use one bin if $\omega_{\mathcal B}=0$.

\paragraph{Locality after merging.}
Suppose each new free block is a bundle with two assignments whose record sums differ by at most $\theta \omega_{\mathcal B}$. Fix every block outside these disjoint bundles. Compare completions agreeing on the new block of the query, or arbitrary completions for a fixed query. All changed positions lie outside the query's old block. The query option is identical on both sides, even if its old block has now been fixed. In the denominator and vector numerator, scaled by $\Lambda_i$, the summed errors from Appendix~\ref{sec:rfeatures} on each side are each at most $4D^2\eta$ because table states have norm at most one.

The summed difference from the fitted contributions is at most $C_D\theta$ by the total bundle mass. On each changed key the fitted denominator and numerator contribution is $\sum_\nu \alpha_{i\nu}\phi_\nu(j,\tau)(1,u_j(\tau))$. Contraction along the feature index costs at most $2\sqrt{1+6r}$ by Cauchy--Schwarz. Division costs at most the sum of the denominator and numerator differences. Both scaled denominators are at least one, and the exact table numerator norm is at most its denominator. Thus corresponding table raw means differ by at most
\begin{equation}\label{eq:rraw}
 C_D(\theta+\delta+\rho).
\end{equation}

\paragraph{Finding the pairs.}
In a group with $N'$ remaining blocks and low-level multiplicity at most $\mu$, take integers $m\ge32$ and $k\ge1$ satisfying
\begin{equation}\label{eq:rsize}
 N'\ge16m(\mu+k),\qquad s_0\log(1+6/\theta)\le (m/4)\log(k+1).
\end{equation}
Sort by low level, make $2m$ strips of length $\lfloor N'/(2m)\rfloor$, and use only odd strips. The skipped strips are longer than $\mu$ so distinct used strips have strictly separated low levels. Divide each used strip into digits of $k$ consecutive blocks. A bundle takes the same digit index from each used strip. Discard all tails. A word in $\{0,\ldots,k\}^m$ sets the indicated prefix of each digit low and the rest high.

Bin words by record sum and also by total symbol sum. There are at most $mk+1\le(k+1)^{m/4}$ symbol sums (use $m\le 2^{m/4-1}$). By~\eqref{eq:rsize} one joint bin has at least $(k+1)^{m/2}$ words. Their projection onto the set of possible first differing indices is injective, so there are at least $m/2$ such indices. For a pair witnessing one such index revert every common low to high on both sides. Additivity preserves the record difference. Equal symbol sums keep a low on both sides. The first surviving low on one side is in the first differing strip, and on the other side it is strictly later.

\paragraph{Finishing the merge.}
Each bundle admits at least $m/2$ cuts after a used strip separating the two minima. The last digit cannot be a first difference for two words of the same sum. Averaging over the $m-1$ internal cuts thus gives one cut valid for a fraction at least $m/(2(m-1))>1/2$ of the bundles in the group. Keep one pair for each such bundle, calling the earlier minimum low. Fix unused blocks high. All new lows are below all new highs and all fixed group levels, since old high and fixed levels exceeded every old low. The new block count is at least $N'/(16mk)$, since a used strip contains at least $N'/(8mk)$ complete digits under~\eqref{eq:rsize}. An old low level meets at most one used strip and at most $\mu/k+2$ of its digits. The new multiplicity is at most $\mu/k+3$.

\paragraph{Supply.}
Initially $N=Hk^2$ and $\mu=k^2$. In the first layer, a pinned low query in a surviving group leaves at least $\lfloor N_g/2\rfloor-k^2$ positions strictly below its level. Pinning a high query loses at most one position. While $N_g\ge 8(k^2+1)$ either operation retains at least $N_g/4$. There are at most $D$ selections in total. The half cut and at most $12r$ exceptions therefore leave at least $c_D' H k^2$ positions in every surviving group for $H$ sufficiently large, where $c_D'=4^{-D}/4$ suffices. Indeed before trimming the size is at least $4^{-D}Hk^2$. The trim preserves half, and the exceptions cost at most a further quarter of that lower bound.

After the first merge there are at least $c_D'Hk/(16m)$ free blocks per surviving group and multiplicity at most $k+3$. In the second layer the table classification queries are fixed. Retiring a group imposes no restriction on any surviving group. Thus $H\ge \nu_0 m^2$ for $\nu_0=8192(1+3r)4^D$ suffices for the first part of~\eqref{eq:rsize} twice, since $2k+3\le5k$. Indeed $c_D^\prime\nu_0\ge1280=16^2\cdot5$, with slack for the exceptions. We arrange the second part in Appendix~\ref{sec:rclose}.

\subsection{A certificate when all groups have been selected}\label{sec:rcert}
Suppose $D$ selections have occurred.
Take one common completion. For selection $t$, let $J_t$ be its then free winning indices. They are disjoint across selections and $|J_t|\le N\le|\mathcal R|$. Use the zero-sum test
\[
 \psi_t=\mathbf1_{J_t}-(|J_t|/|\mathcal R|)\mathbf1_{\mathcal R},\qquad
 \|\psi_t\|_\infty\le1 .
\]
Form the square matrix of selected table probability rows against the $\psi_t$ on this completion. Use each selected row's own layer table on that same input. A selected row has denominator at most $\Lambda_i+D W_i$, using its selection-time values. The reservoir subtraction costs at most $\Lambda_i$ before division. The diagonal is at least $(W_i-\Lambda_i)/(\Lambda_i+D W_i)\ge 1/(2D)$. An earlier test is supported entirely on keys already fixed, so entries below the diagonal are bounded by $\Lambda_i/W_i<1/\Upsilon$ in magnitude since the current denominator is at least $W_i$. All entries have magnitude at most one. Each nonidentity determinant term uses a below-diagonal entry. Hence the absolute determinant is at least $(2D)^{-D}-(D!-1)/\Upsilon\ge (2D)^{-D}/2$.

The table at a given layer never changes under further restrictions. A query is pinned at selection, and in that layer its unnormalized winning mass remains fixed. On every surviving completion its denominator stays at most $\Lambda_i+D W_i$ in the original table. The maximum defining $W_i$ covered all other groups and compatible choices. The below-diagonal bounds also hold across layers. All indices in earlier tests are fixed in the new layer, including those in $\mathcal R$. Their weights may change across layers. We bound their sum by the new row's own fixed mass. The same row cannot be selected twice within a layer. Once pinned, its fixed mass includes its earlier winning mass, while every remaining group mass is no larger than that winning mass.

\subsection{Closing the two-layer bound}\label{sec:rclose}
\paragraph{First-layer localization.}
If layer one selects all $D$ groups, skip the merges and put $\xi=0$ in the determinant comparison below. Otherwise perform the first merge. By~\eqref{eq:rraw} with $\rho=0$ and Appendix~\ref{sec:gains}, the first output at any row on any two completions agreeing on that row's new block differs by at most
\begin{equation}\label{eq:rlocal}
 \xi=C_D a_1(\theta+\delta).
\end{equation}
For a fixed row there is no agreement condition. The residual is identical in each comparison. Choose one actual output state for each row and allowed block bit as its table state, using any completion having that bit. For a fixed row use one representative without a bit. Each state is in the unit ball. Though representatives may come from different completions, the resulting table approximates every true state on \emph{each single completion} to error $\xi$.

\paragraph{The large-mass case.}
If $D$ selections occur, fix one common completion for all layers. Each row in the matrix of Appendix~\ref{sec:rcert} is within $\delta+4b_2\xi$ per entry of the image of a single optimal fit $B$ of rank below $D$ to $A(X)$ on that completion. Indeed the tests have zero sum and sup norm at most one, and the second-layer probability perturbation is at most $4b_2\xi$. If all selections are in layer one, drop the latter term. Take a dependence of the approximating rows with maximum coefficient magnitude one. As in~\eqref{eq:rratio}, expansion along the resulting row bounds the determinant by $D\cdot D!(\delta+4b_2\xi)$. Each entry in the replaced row is at most $D(\delta+4b_2\xi)$ in magnitude, and every other row has entries of magnitude at most one. Using~\eqref{eq:rlocal} when the second layer is reached, and $a_1,a_2\ge 1$, for some $c_D''>0$,
\begin{equation}\label{eq:rbig}
 Q_*(\theta+\delta)\ge c_D'' .
\end{equation}

\paragraph{The collision case.}
Otherwise at least one group survives the second merge. Compare the all-high completion with one obtained by flipping a single final block of that group to low. By Appendix~\ref{sec:rtest} the target gap is at least $g_0/H$. The table classification state is fixed. Every other active group is kept unchanged, so the single-coordinate derivative bound applies. Apply~\eqref{eq:rraw} with $\rho=4b_2\xi$ to the table, and compare the two true raw means to their table means using Appendix~\ref{sec:gains}. Include the possible residual discrepancy $2\xi$. The difference of the two true scalar outputs is at most
\[
 C_D a_2\big(\theta+\delta+(1+b_2)\xi\big)\ \le\ C_D Q_*(\theta+\delta).
\]
By the triangle inequality, we have $g_0/H\le 2\|\mathcal N-H_T\|_\infty+C_D Q_*(\theta+\delta)$. Enlarging the constant using~\eqref{eq:rbig} gives the same inequality in both cases, since $g_0/H\le1$.

\paragraph{Closing the scales.}
Choose a fixed sufficiently small $\gamma>0$ so that $\theta=\gamma/(H Q_*)$ contributes at most $g_0/(2H)$ and is below $1/2$.

\paragraph{Block parameters.}
Take $m=\lceil \nu_1 n\rceil$ with a sufficiently large fixed $\nu_1\ge32$, then $H=\lceil \nu_0 m^2\rceil$ and $k=\lfloor\sqrt{T/(8DH)}\rfloor$. For $n^2\le T^a$ and large $T$, $k\ge1$ and $\log(k+1)\ge (1-a)\log T/4$. By \eqref{eq:gains} and the fixed budgets, $Q_*\le T^\sigma$ eventually for $\sigma=1+5p+b$. Since $H\le T$, $\log(1+6/\theta)\le (\sigma+2)\log T$ eventually. Since $s_0=(1+6r)(n+1)\le 2(1+6r)n$, taking $\nu_1\ge32(1+6r)(\sigma+2)/(1-a)$ suffices in~\eqref{eq:rsize}. The length threshold can depend on $\nu_1,\nu_0$ and $\gamma$.

Now $H\le C' n^2$. After absorbing the $\theta$ term the estimate reads
\[
 \frac{g_0}{2C'n^2}\le\frac{g_0}{2H}\le
 2\|\mathcal N-H_T\|_\infty+C_D Q_*\delta ,
\]
which proves~\eqref{eq:robust}. The constants in the merges are independent of all widths, the number of heads and the first inverse temperature.

\paragraph{Why the comparison of scales can matter.}
For instance, consider the resource regime $d_*\asymp n$, $Q_*\ge T$ with $b_2$ tending to infinity. The length condition of Theorem~\ref{thm:front} fails. At depth two, \eqref{eq:thin} would require $k\gtrsim HQ_*$ with $Hk^2\le T/(8D)$, which is impossible for large $T$. In \eqref{eq:sufficient}, $\log(2+H Q_*)\ge\log T$ and $\log(k+1)=O(\log T)$ force $H\gtrsim n^2$. Thus taking fewer levels in that sufficient condition cannot recover the factor lost in \eqref{eq:witness}. This compares two guarantees. It supplies no converse on the optimal tolerance in \eqref{eq:robust}.

\section{Proof of the rank lower bound}\label{sec:lower}
We prove Theorem~\ref{thm:rank}. We keep the following two facts true while restricting a product family of inputs. First, a row that has completed a layer knows essentially only the choice in its own block. Second, a single collection of signed columns maintains a quantitative certificate on \emph{every} remaining input. Blocks may grow from one layer to the next. All restrictions here select original inputs, without adding rows or modifying a network.

\subsection{Hard inputs and a local description}
Write $z_i=\min f_i$. Take pairwise disjoint small relative closed balls $V_i$ around the minimizing points, and a filler $x_0=x_H$ outside them. There are positive constants $a,b$ such that
\begin{itemize}
\item[$\bullet$] $f_i(V_i)$ contains $[z_i,z_i+a]$, while $f_i>z_i+2a$ on all other balls and at $x_0$,
\item[$\bullet$] $|\partial_i F|\ge b$ on $\prod_j[z_j,z_j+a]$ for each $i$.
\end{itemize}
Indeed uniqueness and compactness give the gaps. A segment inside each ball starting at the minimizer supplies a nontrivial interval by continuity, also for a boundary minimizer. Then shrink $a$ using continuity of the partial derivatives. No Hessian estimate is needed.

Choose integers $H,k\ge1$ with $N=H k^L\le T/(8D)$ and $H\le ab/(32\epsilon)$. The required lower bound on $H$ will be a constant independent of network parameters. Choose $H k^L$ rows and a permanent guard row in each $S_i$, all these choices globally distinct. This is possible greedily since $D(N+1)\le T/4$. For group $i$ the guard has level $z_i+3a/4$ in $V_i$. Each other selected row has two options, a low point in $V_i$ or the high option $x_0$. Use $H$ distinct low levels $z_i+a/4+ja/(4H)$, $1\le j\le H$, each repeated $k^L$ times. All unused rows take $x_0$. A change within one group cannot change the minimum of another. The guard keeps every minimum in the derivative box.

At each stage an active group has disjoint \emph{blocks} of rows, with two possible assignments per block. Choices are independent across all free blocks. In each group all block minima in their low options are strictly below all block minima in their high options and below all fixed same-group levels. Only old low levels can become new low levels. All possible group minima are grid levels or the guard. We track a lower bound on the number of blocks per active group and an upper bound $P$ on the multiplicity of a low level within a group. Initially $N=H k^L$ and $P=k^L$. Groups that leave the construction have all their choices fixed.

A local table assigns a unit-ball state to every row as a function of its block's option, or a constant for a fixed row, including the classification row. Its error is the maximum Euclidean distance to the corresponding actual states over all rows and completions. We start with the exact encoder table. We use the following one-layer argument on the table. The resulting attention is called table attention. We later compare its minors and states with actual evaluations.

\subsection{One signed column per retired group}\label{sec:pivot}
Work in one layer on its local table. A possible query $i$ specifies its row, head and local option. The last layer needs only classification queries. Write $w_{ij}>0$ for the exponential of its score against data column $j$ in a chosen local option. If query and key are in the same free block they must use the same option. Include a classification key in denominators exactly when it participates.

Let $\mathcal R$ be a permanent reservoir of at least $T/2$ fixed filler rows. Use the same original data indices at every layer. Write
\[
 \bar w_i=|\mathcal R|^{-1}\sum_{j\in\mathcal R}w_{ij},\qquad
 d_{ij}=w_{ij}-\bar w_i,\qquad
 B_i=\sum_{j\ \mathrm{fixed}}w_{ij}.
\]
The sum for $B_i$ includes any participating classification key. Partition the data indices by the choices already committed at this stage. Rows of a still free block count only as free, even if two options have identical encodings or the same weight. All other rows are fixed. The temporary tests below leave this partition unchanged. In particular $T\bar w_i\le 2B_i$. At this layer the table stays fixed under further restrictions. Thus $B_i$ can only increase for a surviving query.

Each earlier pivot $t$ chose a set $J_t$ of then free data indices in a single group, fixed their options permanently and stored signs $\omega_{jt}\in\{-1,1\}$. Define
\[
 f_t=\sum_{j\in J_t}\omega_{jt}
 \left(e_j-\frac1{|\mathcal R|}\sum_{k\in\mathcal R}e_k\right),
 \qquad d_i f_t=\sum_{j\in J_t}\omega_{jt}d_{ij}.
\]
Here $e_j$ is a coordinate vector in $\R^T$. The $J_t$ are disjoint. In any current layer $|d_i f_t|\le 3B_i$ since its pivot keys are fixed. With $r$ pivots the residual for each still free data column and option is
\begin{equation}\label{eq:residual}
 R_i(j)=d_{ij}-\sum_{t=1}^r (d_i f_t)c_t(j).
\end{equation}
The coefficients depend on the original column and its local choice. They start empty. We maintain, for every simultaneous assignment of the remaining free blocks,
\begin{equation}\label{eq:budget}
 \sum_{j\ \mathrm{free}}\sum_{t=1}^r |c_t(j)|\le C_D .
\end{equation}
We use $C_D$ for constants that can increase a bounded number of times in the proof.

\paragraph{The choice of a row and a group.}
On any restricted product define the row score to be
\[
 M_i=\max_{g,\ \text{compatible assignments}}
 \sum_{j\ \mathrm{free\ in\ group}\ g}|R_i(j)|.
\]
The maximization includes the query's own group, with the compatibility rule above. All unassigned groups are independent. From \eqref{eq:budget} the table denominator $Z_i$ on every compatible completion of this product satisfies
\begin{equation}\label{eq:denom}
 B_i\le Z_i\le C_D(B_i+M_i).
\end{equation}
Indeed sum the expression for $w_{ij}$ from \eqref{eq:residual} over the free data rows, using the reservoir bound. This estimate uses a sum of absolute residuals, so no factor of $T$ is needed.

For a chosen query, maximize this score on a specified product containing the query. Pin the maximizing assignment of the winning group and retire that group. Use its free columns as $J_{r+1}$, with signs of their residuals, assigning either sign to a zero. Pin the query option if needed. For the remaining columns update
\[
 u_t=\sum_{j\in J_{r+1}}\omega_{j,r+1}c_t(j),\qquad
 v(j)=R_i(j)/M_i,\qquad
 c_t(j)\gets c_t(j)-u_tv(j),\qquad c_{r+1}(j)=v(j).
\]
Only positive scores are selected. After fixing the query's block any remaining assignment was compatible with the query, so $\sum_j |v(j)|\le D$. If the previous bound in \eqref{eq:budget} was $C$, the next is at most $C+D(1+C)$, starting at zero. This proves \eqref{eq:budget} through at most $D$ pivots. The residual becomes zero on the pivot row and remains zero on all earlier pivot rows. This is true under arbitrary later block merges. A later option still selects the earlier local choice at the \emph{same original index}. Neither coefficients nor pivot columns are reset between layers.

\paragraph{Keeping lower entries small within one layer.}
Fix a tolerance $0<\theta<1/2$ and integer $K_0\ge2$. For each active group of $N_g$ blocks sort by the low level, with ties ordered arbitrarily. In product $\mathcal P_j$, $1\le j\le K_0$, allow all high options and only the low options beyond rank $\lfloor j N_g/(2K_0)\rfloor$. The full product is $\mathcal P_0$. During this test the free index set and $B_i$ are those before the temporary cuts. A block with a temporarily excluded low still contributes its high assignment to the free sum exactly once, with no contribution to $B_i$. Only after committing a restriction do such indices become fixed. Denote by $\lambda_j$ the maximum of $M_i/B_i$ over its allowed query options, computing $M_i$ on that same product. The $\lambda_j$ decrease weakly. Recompute the products after every pivot.

If $\lambda_{K_0}\le\theta$, fix the excluded lower half high in each group and finish the layer. Every surviving query has been tested, including the newly fixed high choices. On this restriction
\begin{equation}\label{eq:stop}
 \sum_{j\ \mathrm{free}} |R_i(j)|\le D\theta B_i
\end{equation}
for every compatible completion, using $B_i$ from the test. Otherwise take a pivot by the following rule.
\begin{itemize}
\item[$\bullet$] If $\lambda_1\ge1$, take a maximizing query there but maximize its group score over the full product. The selected $M_i$ is at least $B_i$.
\item[$\bullet$] If $\lambda_1<1$, choose $1\le j<K_0$ with $\lambda_j/\lambda_{j+1}\le\theta^{-1/(K_0-1)}$. Such a pair exists by multiplying ratios. Select a maximizing query from $\mathcal P_{j+1}$ but maximize its group score over $\mathcal P_j$. Keep only options allowed by $\mathcal P_j$, fixing discarded lows high.
\end{itemize}
If the query fixes a low in another group, retain there only the allowed blocks of strictly lower low level. Set other unselected blocks high. The gap of one band leaves at least $N_g/(2K_0)-P-2$ blocks when any one low level has multiplicity at most $P$. A high query needs only its own block fixed in addition to any band restriction. In the first case the gap is between $\mathcal P_0$ and $\mathcal P_1$. All newly fixed values are higher than every retained low in their group. Thus at most one group is retired per pivot, and surviving sufficiently large groups lose at most a constant fraction.

Let $F_*=[f_1,\ldots,f_r]$. Replacing its $(r+1)$-st column at the time of selection by $f_{r+1}-\sum_{t\le r}u_t f_t$, using the original columns, defines right multiplication of the final list by a unit upper triangular $E$ with $\|E\|\le C_D$. For any final completion, restrict the table probability stack to the selected queries and multiply by $F_* E$. The result is lower triangular. Its diagonal entries are $M_i/Z_i$ for the selection scores, positive and at least $c_D\theta$ by \eqref{eq:denom}. In the first case each such entry is at least $c_D$. In the second it is at least $c_D\lambda_{j+1}$. Any later row in this same layer has entry at that transformed column of absolute value at most $\lambda_j$. Indeed its query and the chosen key assignment were jointly allowed on the wider product, and its denominator dominates its fixed-key sum at that test. A query in the retired group causes no exception because compatible self keys were tested.

All transformed entries are bounded by $C_D$. On a diagonal layer block of size $p\ge1$, divide each column by its diagonal. The result is unit lower triangular with entries at most $C_D\theta^{-1/(K_0-1)}$ in absolute value. Its inverse is a sum of the first $p$ powers of a strictly triangular matrix, with alternating signs. Thus the layer block has smallest singular value at least
\begin{equation}\label{eq:samemin}
 c_D\theta^{1+(p-1)/(K_0-1)} .
\end{equation}
When only classification queries are needed, all rows being tested are fixed in the table. Use the maximum on the full product at each step, with no trim. Stop if $\lambda_0\le\theta$. Otherwise the pivot diagonal is at least $c_D\min(1,\lambda_0)$ by \eqref{eq:denom}. Each later entry of this column in the layer has absolute value at most $\min(C_D,\lambda_0)$ by the transformed column bound and the full test. Column scaling now yields $c_D\theta$ without the extra exponent. The first layer, which has an exact input table, needs no conditioning estimate for its determinant.

\subsection{Summing records without paying for the number of rows}\label{sec:digits}
When the test \eqref{eq:stop} succeeds, record at each remaining data column
\begin{equation}\label{eq:record}
 (1/N,c_1(j),\ldots,c_r(j))\otimes(1,\Pi u_j),
\end{equation}
where $N$ is the original number of variable rows per group and $\Pi$ is the projection in Appendix~\ref{sec:gains}. Use any orthonormal coordinates on its range. For any bundle $E$ of still free blocks let
\[
 m_E=\sum_{B\in E}\max_{\text{options of }B}
 \sum_{j\in B}\left(1/N+\sum_t|c_t(j)|\right).
\]
The sum of $m_E$ over disjoint bundles is at most $C_D$. Indeed all block maxima can be realized simultaneously, so \eqref{eq:budget} applies. The norm of the sum of records in a bundle is at most $\sqrt2m_E$. Partition the ball of this radius into sets of diameter $\theta m_E$ using a maximal separated set at distance $\theta m_E/2$. Volume comparison of disjoint balls shows that at most
\begin{equation}\label{eq:bins}
 (1+6/\theta)^{(D+1)(d_*+1)}
\end{equation}
bins suffice, even when $m_E$ is very small. In particular there is no length factor in this count. Changing the same old block assignment to the same new one on both sides of a comparison preserves record differences exactly.

Suppose each retained bundle becomes a new free block whose alternative summed records differ in norm by at most $\theta m_E$. Compare completions with the same new choice at the query row, or arbitrary completions for a fixed query row. The row's own new block does not change. Everywhere else, on changing keys, use the approximation
\[
 w_{ij}\simeq\bar w_i+\sum_t(d_i f_t)c_t(j).
\]
By \eqref{eq:stop} the sum of absolute residuals is at most $D\theta B_i$ on each side. The coefficients reconstructing the approximate denominator and projected numerator from \eqref{eq:record} are $N\bar w_i$ and $d_i f_t$, each bounded by $3B_i$. Thus both exact differences are at most $C_D\theta B_i$, the vector one in Euclidean norm. The projected numerator has norm at most the denominator, which is at least $B_i$. Division proves
\begin{equation}\label{eq:rawclose}
 \|\Pi(\text{raw table mean}_1-\text{raw table mean}_2)\|_2\le C_D\theta .
\end{equation}
The same conclusion holds without binning if all remaining free blocks have combined mass at most $C_D\theta$ and are left unmerged. No operation here asks the network to replace a token by a virtual value.

\subsection{Compression by digits}
Take an integer $m\ge32$ with
\begin{equation}\label{eq:size}
 (D+1)(d_*+1)\log(1+6/\theta)\le\tfrac14m\log(k+1).
\end{equation}
In one group of $N'$ blocks remaining after the pivots and trim, assume $N'\ge16m(P+k)$ with low multiplicity at most $P$. Sort by low level. Form $2m$ consecutive strips of length $v=\lfloor N'/(2m)\rfloor$, ignoring leftovers. Use odd strips only. Since $v>P$, different used strips have strictly separated low levels. Within each used strip take consecutive runs of $k$ blocks as digits, discarding the tail. Combine the first digit of every used strip into a bundle, then the second digits, and so on. Symbol $l\in\{0,\ldots,k\}$ sets the first $l$ blocks of a digit low and the rest high.

Within one bundle bin the summed record by \eqref{eq:bins} and also by total symbol sum, which has at most $mk+1\le(k+1)^{m/4}$ possibilities. One joint bin contains at least $(k+1)^{m/2}$ words. There are at least $m/2$ possible first differing indices among pairs in this bin. Indeed projection onto these indices is injective. For such a pair turn all common lows back to highs in place. The record difference is unchanged. Prefix activation leaves lows on at most one side in each digit. Equal total symbol sum ensures both sides keep at least one low. One word's first surviving low is in the strip of the first difference, and the other's is strictly later. Thus the cut after that strip separates their minima.

By averaging, one common cut works for at least half the bundles in the group. Keep the associated pairs as new binary blocks. Set all others high. This preserves separation because all old high and fixed levels were above every old low. At least $N'/(16mk)$ new blocks remain. Each old level occurred consecutively, so it meets only one used strip and at most $P/k+2$ of its digits. Its new multiplicity is at most $P/k+3$.

\subsection{Comparing actual probabilities and tables}\label{sec:close}
Fix $0<\kappa\le1$ and take $K_0$ large enough that $(D-1)/(K_0-1)\le\kappa$. Put $p_\ell=1+\kappa$ for $\ell<L$, $p_L=1$. With $H$ low levels and a sufficiently small constant $\omega>0$ depending only on the target and fixed $D,L,\kappa$, set
\begin{equation}\label{eq:schedule}
 \theta_L=\frac{\omega}{H a_L},\qquad
 \theta_{\ell-1}=\frac{\omega}{a_{\ell-1}(1+b_\ell)}
 \prod_{j=\ell}^L\theta_j^{p_j},\qquad
 \Phi=\prod_{\ell=1}^L\theta_\ell^{p_\ell}.
\end{equation}
In particular $\theta_1\le\cdots\le\theta_L<1/2$. The local table input error is initially $\xi_0=0$. For two completions as in \eqref{eq:rawclose}, actual means differ after projection by at most $C_D\theta_\ell+2(1+4b_\ell)\xi_{\ell-1}$. An optional residual differs by at most $2\xi_{\ell-1}$. After projections, concatenation and FF a valid bound is
\[
 \xi_\ell=C_D a_\ell(\theta_\ell+(1+b_\ell)\xi_{\ell-1})\le2 C_D a_\ell\theta_\ell .
\]
The last inequality follows by induction with $\omega$ small. Take for each new option a true state from a completion with that option, separately for each row. This gives the next table with error $\xi_\ell$ and preserves the norm bound. The last step bounds the scalar output difference.

Suppose $D$ pivots have been obtained. Their indices $I$ are distinct triples of layer, head and query row. Indeed, within one layer the query option is pinned at selection and its table state stays fixed. The update in Appendix~\ref{sec:pivot} gives $R_i^{\rm new}(j)=R_i(j)-M_i v(j)=0$ for every compatible remaining column option. Subsequent updates and restrictions preserve these zeros. The same triple would have score zero and cannot be selected again. On any completion, normalization divides the whole row by one positive denominator and preserves the zeros. Reusing a head and row in a different layer gives a different triple.

Choose any one remaining complete input. Let $Y$ be the table probability matrix restricted to $I$ and multiplied by $F_*E$. Normalize each selected row in its own layer on this same completion. Centering leaves this product unchanged because the columns of $F_*$ have zero sum. Let $Y+\Delta=A_I F_* E$ be its actual counterpart. In layer $\ell$ the perturbation block of rows has norm at most
\[
 \|\Delta_{\ell,:}\|\le C_D b_\ell\xi_{\ell-1}
 \le C_D'\omega\prod_{j=\ell}^L\theta_j^{p_j}.
\]
For $\ell=1$ it is exactly zero. This estimate uses $\|f_t\|_\infty\le1$, the coefficient bound for $E$ and the $\ell_1$ probability error. By \eqref{eq:samemin} the diagonal layer blocks have inverse norm at most $C_D\theta_\ell^{-p_\ell}$. The other blocks below the diagonal have bounded norm. Forward substitution bounds the block column of $Y^{-1}$ starting at layer $\ell$ by $C_{D,L}\prod_{j=\ell}^L\theta_j^{-p_j}$. Empty blocks may be omitted. Indeed each substitution multiplies by at most the inverse bound of one new block and a bounded off-diagonal matrix, with at most $2^L$ paths. It follows that $\|Y^{-1}\Delta\|\le1/2$ by reducing $\omega$. The identity
$Y+\Delta=Y(I+Y^{-1}\Delta)$ then gives
\begin{equation}\label{eq:cert}
 |\det(A_I F_*)|\ge c_D \prod_{\text{pivots }i}\theta_{\ell(i)}\ge c_D\theta_1^D,
 \qquad \sigma_D(A_I F_*)\ge c_{D,L}\Phi .
\end{equation}
Here $\det E=1$, $\|E\|\le C_D$, and the unperturbed determinant is the product of the actual table diagonals. The singular value estimate charges each represented layer once, up to the arbitrarily small overhead $\kappa$. The determinant estimate has no such overhead in the two-layer schedule.

Each column of $F_*$ has zero sum, $\ell_1$ norm at most $2N$ and $\ell_2$ norm at most $\sqrt{2N}$. Thus $\sigma_D(A)\ge c_{D,L}\Phi/\sqrt N$. For any rank-deficient approximation to the stack, multiplication on the right by $F_*$ and restriction to $I$ preserve its rank deficit. The difference on the resulting square matrix has norm at most $D$ times the largest row $\ell_1$ error, proving $\mathcal E_D(A)\ge c_{D,L}\Phi$. The same conclusion holds if approximating the uncentered data stack. Finally, fix one data guard as reference $s_0$. Expand each mixed column as a sum of original column differences from $s_0$ with coefficient sum in absolute value at most $2N$. Determinant multilinearity gives a single nonzero term with distinct columns and magnitude at least $c_D(\theta_1/N)^D$. All three witnesses use the same input.

\subsection{How many blocks suffice?}\label{sec:supply}
There are two independent sufficient conditions for the same witnesses \eqref{eq:cert}, \eqref{eq:witness}. For integers $H,k$ with $H\ge H_{\min}$, $N=H k^L\le T/(8D)$ and $H\le ab/(32\epsilon)$, either one of
\begin{align}
 d_*\log(2+H Q_*)&\le c H^{1/L}\log(k+1),\label{eq:sufficient}\\
 k&\ge C/\theta_1\label{eq:thin}
\end{align}
suffices. The constants here and below can depend on the fixed target functions, $D,L,\kappa$.

For \eqref{eq:sufficient} take the same $m$ at all stages, the least integer at least 32 satisfying \eqref{eq:size} for $\theta_1$. By \eqref{eq:schedule},
\[
 \log(1/\theta_1)\le C_{D,L,\kappa,\omega}\log(2+H Q_*),\qquad
 m\le C\big[1+d_*\log(2+H Q_*)/\log(k+1)\big].
\]
There is a constant $C_0$ depending only on $D,K_0$ such that each group of size $N_g\ge C_0 m(P+k)$ surviving this layer has at least $N_g/(C_0 mk)$ new blocks. Indeed each of at most $D-1$ prior pivots costs a factor at most $4K_0$ in block count in a surviving group, the trim costs at most a factor two, and the digit step costs $16mk$. The displayed size condition with a sufficiently large $C_0$ also guarantees each intermediate supply requirement of the pivot and digit steps. After $\ell$ layers the size is at least $H k^{L-\ell}/(C_0m)^\ell$ and multiplicity at most $(1+3\ell)k^{L-\ell}$. Thus $H\ge(2+3L)(C_0m)^L$ suffices for all rounds, by $k\le k^{L-\ell+1}$ before round $\ell$. Take $H_{\min}$ large and $c$ small for this implication.

For \eqref{eq:thin} no dimension or entropy estimate is needed. Keep whole levels through the restrictions in Appendix~\ref{sec:pivot}. Whenever a rank cut splits a level, discard the rest of that level by fixing its free choices high. When a query is pinned in a surviving group, do the same at its level. The loss is at most a constant number of extra levels per restriction. Since there are at most $D$ pivots and $L$ trims and retained fractions are bounded below by a fixed constant, $H_{\min}$ can ensure a whole level survives in each remaining group. All fully retained levels in a given round have the same multiplicity $k^{L-\ell+1}$. After the trim, keep at each such level exactly the fraction $1/k$ of its blocks with smallest individual masses $m_E$ for singleton bundles. Fix the rest high. The total retained mass is $O_D(1/k)$ by averaging. Thus \eqref{eq:rawclose} holds and the choices remain local without any merges.

In both arguments failure to obtain $D$ pivots leaves a group at the end. Set all remaining blocks high, then flip one block to low. Since its low level lies below every other fixed or high alternative in the group, the target changes by at least $ab/(4H)$. But the classification row has no free option, so the outputs differ by at most $2C_Da_L\theta_L<ab/(8H)$. This contradicts uniform approximation since $2\epsilon\le ab/(16H)$.

\subsection{From the local estimates to the stated thresholds}\label{sec:powers}
Take $H=\min(\lfloor T/(8D)\rfloor,\lfloor ab/(32\epsilon)\rfloor)$, comparable to $H_0$. With $k=\lfloor(T/(8DH))^{1/L}\rfloor$, $\log(k+1)$ is comparable to $\log(2+T/H_0)$. Thus either the resource bound \eqref{eq:lower} holds or \eqref{eq:sufficient} yields all the witnesses. Taking $H=H_{\min}$ and $k=\lceil C/\theta_1\rceil$ in \eqref{eq:thin} instead shows that for fixed sufficiently small accuracy and bounded $Q_*$ all three lower bounds are positive constants independent of length, state dimension and parameter count once $T$ is sufficiently large.

For explicit powers of $Z$ a convenient shortcut uses $a_\ell\le C Z$ and $1+b_\ell\le C Z^{3/2}$. The recursion gives $\theta_1^{-1}\le C Z^{3^L\cdot 3L}$, for example, by starting at exponent two and adding at most $5/2$ plus twice the sum of the later exponents at each step. This already gives an exponent depending only on $D,L$. We next obtain much better powers at $L=2$ by decreasing both the number of active columns and the required vertical precision of the target.

Let $0<\nu<1$. Start with the preceding $H$ and take
\[
 k=\lfloor(T/(8DH))^{\nu/2}\rfloor,\qquad
 H'=\left\lceil C_\nu\left(1+\frac{d_*\log(2+H_0Q_*)}{\log(k+1)}\right)^2\right\rceil .
\]
If \eqref{eq:lower} fails with a sufficiently small constant, then $H'\le H$, since $\log(k+1)\gtrsim_\nu\log(2+T/H_0)$. Choose $C_\nu$ large enough for \eqref{eq:sufficient} at $H'$ using $\log(2+H'Q_*)\lesssim\log(2+H_0Q_*)\lesssim\log Z$. Thus we need only $N=H' k^2\le C_\nu d_*^2 Z^\nu\log^2 Z$ variable positions per group. In particular the target gap is of order $1/H'$ even if $\epsilon$ is much smaller.

We spell out the powers also for the fine-precision proof below, where the inverse gap parameter is denoted by $H'$ as well. In either case $N,H'\le C_\nu d_*^2 Z^\nu\log^2 Z$. A scalar final FF of hidden width $w$ has Lipschitz constant at most $w\sqrt n\le M/\sqrt n$ by its two Frobenius norms. Thus $a_2\le C Z/\sqrt{d_*}$. In the two-layer schedule
\[
 \theta_2^{-1}\le C_\nu Z^{1+\nu}d_*^{3/2}\log^2 Z,\qquad
 \theta_1^{-1}\le C Z^{5/2}\theta_2^{-1},\qquad
 \Phi=\theta_1^{1+\kappa}\theta_2 .
\]
Since $d_*\le\sqrt M\le Z^{1/4}$, taking $\nu,\kappa$ sufficiently small relative to any $\eta>0$ proves, on a single input,
\begin{equation}\label{eq:powers}
 \Delta_D(P)\ge c_\eta Z^{-35D/8-\eta},\qquad
 \sigma_D(A)\ge c_\eta Z^{-11/2-\eta},\qquad
 \mathcal E_D(A)\ge c_\eta Z^{-21/4-\eta}.
\end{equation}
The first bound uses $N/\theta_1\lesssim Z^{7/2+2\nu}d_*^{7/2}\log^4 Z$. The last two use $\theta_1^{-1}\theta_2^{-1}\lesssim Z^{9/2+2\nu}d_*^{3}\log^4 Z$ and the additional factor $\sqrt N$ only for the singular value. Without the scalar-width saving the same calculation gives exponents $9D/2+\eta$, $23/4+\eta$, and $11/2+\eta$, respectively.

\section{When the first layer must contain the directions}\label{sec:front}
The layered argument admits a shorter one-step version at fixed accuracy. We prove Theorem~\ref{thm:front}. Use the guards and binary choices of Appendix~\ref{sec:lower} with $H$ a sufficiently large fixed constant, independent of width. Put
\[
 \theta=c_1/Q_*,\qquad k=\lceil C_1 Q_*\rceil,\qquad N=H k ,
\]
using $k$ copies per level. If $T\ge C q_*$, we have $N\le T/(8D)$ by increasing $C$. Run only the first-layer pivot selection, on its exact table. The supply of levels covers the at most $D$ band cuts and trims.

Suppose fewer than $D$ pivots result. In a surviving group there are at least $c_D N$ free positions. The total record mass bound in Appendix~\ref{sec:digits} gives a position $j$ whose singleton mass, including the maximum over both its options, is at most $C_D/N$. Fix all other free choices high and vary only $j$. For every query row except $j$ its query and residual are unchanged. The estimates giving \eqref{eq:rawclose} now use a record difference $O_D(1/N)$ and residual error $O_D(\theta)$, hence its first state changes by at most $C_D a_1(\theta+1/N)$. At $j$ the trivial bound two suffices. By \eqref{eq:mix} the total output change is at most
\[
 C_{D,L} Q_*(\theta+1/N)+ C_L q_*/T .
\]
With $c_1$ small and $C_1,C$ large in that order, this is below $ab/(8H)$. The target gap is at least $ab/(4H)$, impossible for $\epsilon$ below a fixed positive constant.

Consequently there are $D$ pivots from the first layer alone. Its diagonal bounds, \eqref{eq:samemin} with $(D-1)/(K_0-1)\le\kappa$, and the column estimates after \eqref{eq:cert} imply on the same input
\[
 \Delta_D(P_1)\ge c Q_*^{-2D},\qquad
 \sigma_D(A_1)\ge c Q_*^{-3/2-\kappa},\qquad
 \mathcal E_D(A_1)\ge c Q_*^{-1-\kappa}.
\]
Here $P_1$ includes all used first-layer queries and $A_1$ denotes its centered data stack. Expand the witnessed difference determinant into ordinary probability determinants. Only $D+1$ terms can survive since the common reference column cannot occur twice. In one such determinant a permutation product of $D$ entries has magnitude at least $c_D Q_*^{-2D}$. Each entry is at most one. Therefore each of the $D$ selected queries places probability at least $c_D Q_*^{-2D}$ at its own distinct data position. Its within-row data logit range is at least $\log T-2D\log Q_*-O(1)$. This is a common-input statement. The sharper range bound in Appendix~\ref{sec:span} optimizes over inputs separately.

\section{An exact additive cost for the first score range}\label{sec:span}
We prove Theorem~\ref{thm:span}. All constants here are uniform over the admissible subsets. Accuracy is a sufficiently small fixed constant. Write $s_i=T-|S_i|$, $s=\max_i s_i$. The first-layer range $R$ takes a supremum over all inputs of the largest within-row spread of the data logits across all used queries and heads. The classification key, if present, can decrease individual data probabilities and is excluded from this range. We allow unrestricted widths and numbers of heads in the lower bound.

\subsection{Forcing many separate changes}
Choose $i$ with $s_i=s$. Use the separated neighborhoods and constants $a,b$ justified in Appendix~\ref{sec:lower}. Put a guard in $S_i$ of level $z_i+3a/4$ and a minimizing point of each other component at a distinct position of its own set. Put the filler $x_H$ at all remaining positions of $S_i$ and the minimizer $x_L$ of component $i$ elsewhere. There are at least $T/4-D$ filler positions $j$ in this set. Replacing any one by $x_L$ decreases precisely the $i$th minimum by $3a/4$. Thus the target changes by at least $3ab/4$. Denote these alternatives by $X^j$ and the original by $X^0$. At sufficiently small error every output changes by at least a fixed $c>0$.

For one query row $t$ and head, write $p_j,p'_j$ for the probabilities of data key $j$ on $X^0,X^j$, respectively. Consider $j\ne t$. The query does not change, and outside this key the conditional distribution is unchanged. Thus the change of the raw mean is at most $2(p_j+p'_j)$. For any encoding we have
\[
 \sum_{j\ne t}(p_j+p'_j)^2\le C e^{2R}/T
\]
by the pointwise bound $e^R/T$. Sums over $j$ always range over the alternatives just constructed.

With additive positions the same query's scores away from its own position have the form $c(x_k)+d_k$. Put $A=|c(x_L)-c(x_H)|$ and let $B$ be the range of the $d_k$ away from $t$. We have $A+B\le R$. To see this, independently place the two tokens in the appropriate order at positions maximizing and minimizing $d_k$, holding the query token fixed. If all offsets are equal use any two distinct other data positions. By changing just one logit,
\[
 \sum_{j\ne t}p'_j\le e^A\sum_{j\ne t}p_j\le e^A .
\]
For $s\ge2D+2$, there are at least $s-D-1$ other $x_L$ keys outside the set and away from the query, so $p'_j\le C e^B/(1+s)$. The same estimate with a larger $C_D$ follows from $p'_j\le1$ for smaller $s$. Multiplying the bound for the sum by the bound for the maximum gives
\[
 \sum_{j\ne t}(p'_j)^2\le C_D e^R/(1+s).
\]
Also $\sum p_j^2\le e^R/T$. We have therefore bounded the squared sum of $p_j+p'_j$ by $C_D V$ with
\[
 V=\min(e^{2R}/T,\ e^R/(1+s))
\]
in the additive case. For a joint encoder take $V=e^{2R}/T$.

\paragraph{From one head to the final output.}
For $t\ne j$ let $z_{tj}$ be the root mean square of $p_j+p'_j$ across heads at row $t$, with weights proportional to $\|V_1^h\|_{\rm op}^2$. Use zero if the weights all vanish, and set $z_{jj}=0$. Then $\sum_j z_{tj}^2\le C_D V$ for every $t$. Norms after concatenation bound the first-layer change at $t$ by
\[
 2\ind_{\{t=j\}}+2a_1 z_{tj}.
\]
The diagonal term uses the unit state bound when $L\ge2$ and never occurs at the classification row. Applying \eqref{eq:mix} to each pair of runs gives output change at most
\[
 C_L q_*/T + C_L Q_* \sum_t W^{(j)}_{\class,t} z_{tj}.
\]
If $q_*/T$ exceeds a sufficiently small constant then $q\ge q_*$ already implies the claimed bound for $q\le T$ after increasing the additive constant. Otherwise the first term is below half the required change. Squaring, applying Jensen and summing over $j$ gives
\begin{align}
 T&\le C Q_*^2\sum_{t,j} W^{(j)}_{\class,t} z_{tj}^2
 \le C' Q_*^2 e^{2B_*} V .\label{eq:square}
\end{align}
Indeed the classification coefficient is at most one and every data coefficient is at most $e^{2B_*}/T$, even though the matrices can depend on $j$. The classification contribution is at most $C_D V\le C_D e^{2B_*}V$ since $B_*\ge0$. Consequently $R\ge\log(T/q)-C$ in both settings. In the additive case also $R\ge\log(T(1+s)/q^2)-C$. The maximum of the two logarithms differs from $\log(T/q)+\log(1+s/q)$ by at most $\log 2$. This proves the lower bounds, including the correct coefficient of the excluded-position penalty.

\subsection{Exact cancellation of ineligible keys}\label{sec:cancel}
We construct networks for every $1\le u\le T$, with $q_*\le C_\epsilon u$. Use fixed $K$ bounding target magnitudes and Lipschitz constants. Choose an integer $m\ge 12K/\epsilon$ and thresholds $t=j/m$ for $0\le j<m$ in each coordinate, $J=Dm$ labels altogether. For label $h=(i,j)$ let $\phi_h(x)$ be one for $f_i(x)\le t$, zero for $f_i(x)\ge t+1/m$, and linear in $f_i$ between. Write
\[
 A=\log(2T/u),\qquad M_0=1+s/u,\qquad
 w_h(x)=e^{A\phi_h(x)},\qquad r_h(x)=1/w_h(x).
\]
Set the membership bit $b_h(k)=\ind_{\{k\in S_i\}}$. If the classification key participates, give it bit zero, $\phi_h=0$ and $r_h=1$. Let $s_i'=U-|S_i|$. The query of group $h$ asks for logits $A\phi_h(x_k)+(\log M_0)b_h(k)$, whose spread is at most $A+\log M_0$. Write $\mathbb E_h$ for its attention mean. The identity
\begin{equation}\label{eq:cancel}
 x_h=\mathbb E_h b_h-\gamma_i\mathbb E_h r_h
 =\frac{M_0\sum_{k\in S_i}(w_h(x_k)-1)}
 {\sum_k M_0^{b_h(k)}w_h(x_k)},\qquad
 \gamma_i=\frac{M_0|S_i|}{M_0|S_i|+s_i'}
\end{equation}
uses only additive position features. It removes the unknown contribution of ineligible tokens. If $v_i\ge t+1/m$ this gives zero. If $v_i\le t$, the numerator $N$ is at least $M_0 T/u$ and the denominator is at most
$N+M_0 T+(s+1)2T/u\le N+3M_0 T$,
so $x_h\ge1/(4u)$.

\paragraph{Encoder accuracy and bounded entries.}
In the initial shallow encoder approximate $\phi_h$ and $r_h$ separately, with output in $[0,1]$, to errors $\zeta/(u(1+A))$ and $\zeta/u$, respectively. Here $\zeta>0$ is a small absolute constant. This can be done directly from the input by Lemma~\ref{lem:compile}, with polynomial width in $T$, since $r_h$ has Lipschitz constant at most $A\Lip(\phi_h)$. Approximation to a third of the tolerance followed by an affine shrink and shift suffices to preserve the range. The logit error is at most $\zeta/u$ and \eqref{eq:cancel} therefore has error at most $5\zeta/u$ by the softmax derivative estimate. Choose $\zeta\le1/400$. The real query responses $\widetilde x_h$ then satisfy
\[
 \rho(8u\widetilde x_h-1/2)=
 \begin{cases}1&v_i\le t,\\0&v_i\ge t+1/m.\end{cases}
\]
For a joint encoder replace $f_i(x)$ by $b f_i(x)+(1-b)$ inside the two content functions and take membership one on all data. This is a Lipschitz function of $(x,b)$, so the same shallow implementation applies. One may give the classification key the dummy value one with membership one as well. Take $M_0=1$ and $\gamma_i=1$ using all $U$ keys as eligible in the identity, with any participating dummy contributing $w_h=1$. Then the score range is at most $A$.

\subsection{A single head without a label bypass}\label{sec:weights}
When group labels survive a residual, gating on the matching label suffices. We give a single implementation that also works with no residuals. Assign the $U$ participating positions to the $J$ queries in proportions
\[
 \pi_g=2^{g-1}/(2^J-1),\qquad 1\le g\le J,
\]
rounding counts with error at most one. These positive weights have distinct subset sums. The number of labels depends on accuracy but is fixed in this length theorem. Use an arbitrary duplicate query for an excluded classification row. A query stores its one-hot group vector. Keys store the content features $\widetilde\phi_h$ and the additive membership bits, and values simultaneously send the bits and $\widetilde r_h$ for all labels. Use a small fixed scale $\alpha$ on all state entries. Set the common inverse temperature to $(A+\log M_0)/\alpha^2$. Coefficients $A/(A+\log M_0)$ and $(\log M_0)/(A+\log M_0)$ in the key projection give the required scores. All later query matrices are zero.

For each label $h$ let $d_h(g)$ be the clipped detection value $\rho(8u\widetilde x_h(g)-1/2)$ using the two received coordinates for $h$ in group $g$. Only $d_h(h)$ must be correct. For each $h$ the first FF directly approximates the powers $d_h(g)^r$, $1\le r\le2J-1$, from the same affine combination. This requires only fixed-accuracy linear splines of the clipped powers on their unit transition interval, constant outside, with slopes $O_\epsilon(u)$ on the original input scale. A hinge on the bounded, scaled affine input can be implemented by a scaled hard sigmoid. Splitting its outgoing coefficient uses $O_\epsilon(u)$ copies. Thus a single hidden layer suffices with Lipschitz constant $O_\epsilon(u)$, even after counting all labels and powers. Linear interpolation can preserve the output interval $[0,1]$.

The second layer takes uniform means. For each $h$, in the absence of spline and rounding errors it receives
\[
 \mathcal M(d)=\left(\sum_g\pi_g d_g^r\right)_{r=1}^{2J-1},
 \qquad d_g=d_h(g).
\]
This continuous map from the compact cube is injective. Equal moments, including the constant, imply equality of the two discrete measures by the Vandermonde matrix on their joint support of at most $2J$ points. Each atom's mass identifies its exact set of labels by uniqueness of subset sums, even when several values coincide. Thus the inverse on the image is uniformly continuous. The desired scalar function of these moments recovers the corresponding $d_h(h)$ for every $h$, forms
$m^{-1}\sum_j(1-d_{(i,j)}(i,j))$ for each $i$, and applies $F$. Each argument is within $1/m$ of $v_i$ by the threshold guarantees. On the product of the ideal moment images this is a fixed continuous function, independent of $T,u$ and the sets. For example, it has a uniformly accurate Lipschitz approximation on the entire moment cube by taking the infimum of its values on that compact image plus a sufficiently large constant times distance. Uniform continuity proves this by separating near and far points. Apply Lemma~\ref{lem:compile} to this approximation. Choose both approximation errors at most $\epsilon/6$. The fixed Lipschitz constant allows an additional $\epsilon/6$ from the moment error, which is bounded coordinatewise by the chosen spline tolerance plus $J/U$. Choose that tolerance first, then take $T$ sufficiently large. No inverse operation is required at inference.

Use disjoint banks as in Appendix~\ref{sec:positive}, with blank receiving slots and the FF reading only the received bank. The one-hot query, membership and content slots are disjoint. A common scale $\alpha$ small enough in terms of $J$ keeps all intermediate norms below one. The second FF can absorb the scale. Extra layers uniformly copy the pooled vector before the final readout. Projection norms, $a_{\ell>1}$ and the dimension are bounded in terms of fixed accuracy and functions alone, $b_{\ell>1}=0$, and $a_1=O_\epsilon(u)$. The construction charges its position table and has polynomial parameter count in $T$. For a common budget $q$ above a fixed constant, take $u=q/C_\epsilon$ with $C_\epsilon\ge1$ large enough. Replacing $u$ by $q$ in the logarithms then costs only an additive constant. The large $J$ and its smallest group fraction preclude a uniform claim as $\epsilon$ varies.

\section{Fine precision at depth two}\label{sec:precision}
\begin{theorem}[Two layers at fine precision]\label{thm:fine}
Under the assumptions of Theorem~\ref{thm:rank}, let $L=2$ and $0<\epsilon\le T^{-1-\gamma_0}$ with $\gamma_0>0$ fixed. Uniform error at most $\epsilon$ implies the same three two-layer witnesses at the same $Z$ or
\begin{equation}\label{eq:fine}
 d_*\log(2+Q_*+1/\epsilon)\ge c\sqrt T\log(1/(T\epsilon)).
\end{equation}
The constants are uniform over this accuracy range.
\end{theorem}

If $d_*\le c_{\gamma_0}\sqrt T$ with a sufficiently small constant, \eqref{eq:fine} forces $d_*\log(2+Q_*)\gtrsim\sqrt T\log(1/(T\epsilon))$ by absorption. Thus \eqref{eq:many} also admits the sharper two-layer witnesses. Indeed, either $d_*\gtrsim\sqrt T$ already or use $\log(1/(T\epsilon))\ge\gamma_0\log T$ after absorption. In particular, for fixed dimension and second inverse temperature polynomial in $T,1/\epsilon,M$, a deficit forces $\log(2+M)=\Omega(\sqrt T\,|\log\epsilon|)$. The threshold itself needs no additional dependence on accuracy.

We prove Theorem~\ref{thm:fine} with exactly the threshold \eqref{eq:powers}. The proof uses only as many letters and columns as needed to force a collision. Write $B_0=1/(T\epsilon)$ and take $\epsilon\le T^{-1-\gamma_0}$ for fixed $\gamma_0>0$. Fix $0<\nu<1$, let $S=\min(Z,2+TQ_*)$, and set
\[
 B=\lfloor\min(S,B_0)^\nu\rfloor,\qquad
 m=\left\lceil C_1 d_*\log S/\log B\right\rceil .
\]
Here $C_1$ is a sufficiently large constant. The alphabet size $B$ tends to infinity uniformly for large $T$. Suppose $d_*\log(2+Q_*+1/\epsilon)<c\sqrt T\log B_0$ with $c$ small. Then $d_*\log S\le 2c\sqrt T\log B_0$ since $T\le1/\epsilon$. If $B_0\le S$, then $\log B\gtrsim_\nu\log B_0$. Otherwise the original hypothesis gives $d_*\le c\sqrt T$ because $B_0<1/\epsilon<2+Q_*+1/\epsilon$, and $\log B\gtrsim_\nu\log S$. Thus in either case $m\le C_\nu C_1 c\sqrt T+1$.

For each group make $C_2m$ strips of $m+D$ original positions, where $C_2$ is a large fixed integer depending on $D,K_0$. Choose $c$ small for $N=C_2m(m+D)\le T/(8D)$. The inverse gap parameter $H'=N B$ satisfies
\[
 H'\le C d_*^2 Z^\nu\log^2 Z,\qquad H'\epsilon\le (N/T) B_0^{\nu-1}=o(1).
\]
Use \eqref{eq:schedule} with $H'$ in place of $H$. Its last output error is at most $ab/(8H')$ for small enough $\omega$. This may exceed $\epsilon$. The gap we will obtain is at least $ab/(4H')$.

Keep the guards and fillers of Appendix~\ref{sec:lower}. At each selected position allow a filler and $B$ different low choices in $V_i$. Give all $N B$ choices in that group distinct levels in $[z_i+a/4,z_i+a/2]$, spaced by $a/(4H')$ and ordered lexicographically by strip, letter, then position within strip. Run the pivot step at layer one using \emph{strips} in place of low ranks for the nested products. The same cuts cost at most a constant factor in strip count per pivot. When the query fixes a low outside the retired group keep only strictly earlier allowed strips in its group, setting unused rows high. A high option fixes only one position. Thus $C_2$ can ensure at least $m$ strips with at least $m$ positions per surviving group. Retain exactly this many, fixing unused positions high. Form $m$ bundles, each with one position per strip.

\subsection{Many letters at a shared cut}
For one bundle bin the records of all $B^m$ words of low choices by \eqref{eq:bins}. Since $\log(1/\theta_1)\le C\log S$ with $C$ independent of $C_1,C_2$ for sufficiently large $T$ (use $H'\le TS$ and $\log(2+TQ_*)\lesssim\log Z$), there are at most $B^{m/16}$ bins. Choose $C_1$ large enough also for the final collision below.

A pair $(j,t)\in[m]\times[B]$ is good when one bin contains words with an identical prefix before $j$, at least $k_0=\lfloor\sqrt B\rfloor$ distinct letters at $j$ at most $t$, and at least one letter there greater than $t$. At least $mB/4$ pairs are good. Otherwise at least $m/2$ indices have at least $B/2$ bad cut values. At $m'\ge m/2$ such indices allow only bad cut values as letters and fix one letter elsewhere. At least $(B/2)^{m'}$ words remain. Within each bin the prefix tree of the restricted words branches at most $k_0$ ways at each such index. If a prefix allowed $k_0+1$ letters, the $k_0$-th smallest would be a good cut among the allowed bad values. Thus there are at most $B^{m/16} k_0^{m'}$ words in total, a contradiction for sufficiently large $B$.

By averaging, at least a quarter of the bundles in the group admit one common good pair $(j,t)$. In each, choose its $k_0+1$ indicated words in a single bin. Replace the common prefix by fillers throughout. Record differences are unchanged. The minima now occur at $j$ by strip order. Each of the $k_0$ low choices lies below every selected high choice in the group by the common letter cut, even across bundles. Discard other bundles by setting them to their original fillers. This gives at least $m/4$ free blocks with $k_0$ distinct low letters and one high option. The local table argument uses only bounds on differences among alternatives, so it applies to these larger alphabets.

\subsection{The last layer}
All final queries are classification queries. Continue the previous column operations without trimming. If fewer than $D$ pivots are obtained, take one surviving group. Fix any other groups high. Use the at least $k_0^{m/4}$ words of low letters and bin their summed records as one bundle by \eqref{eq:bins} with tolerance $\theta_2$. There are at most $B^{m/16}$ bins. Two distinct words collide. Turn each identical letter at an identical block back to that block's high choice on both sides. Both words still have lows, and the remaining sets of low levels are disjoint. This forces the target gap $ab/(4H')$ while preserving the record difference. The output bound above and $2\epsilon=o(1/H')$ contradict approximation. Therefore \eqref{eq:cert} applies and the estimates of Appendix~\ref{sec:powers} prove \eqref{eq:powers} without replacing $Z$ in any threshold.

\section{Polynomial precision beyond the reciprocal length}\label{sec:many}
We prove \eqref{eq:many} of Theorem~\ref{thm:rank}. Fix $\gamma>0$, any fixed $L\ge1$, and $0<\epsilon\le T^{-1-\gamma}$. The aim is a $\log T$ factor at all depths. The two-layer argument of Appendix~\ref{sec:precision} yields a stronger dependence on $\epsilon$ in its own regime. Recursing on the order of the letters \emph{inside} each bundle alone would fail. If bundles have disjoint local alphabets, good local cuts need not overlap on the axis of actual values. We maintain a common ordered partition for this reason.

\paragraph{Initialization.}
Take $0<\delta<\min(\gamma,1/(2L))$, $B=\lfloor T^\delta\rfloor$, $m=\lfloor c_0 T^{1/L}\rfloor$ and $N=C_0m^L$. First choose a sufficiently large integer $C_0$ and then a small $c_0>0$ for $N\le T/(8D)$. In each group give all $N$ positions a filler and $B$ lows. Use $NB$ distinct levels in $[z_i+a/4,z_i+a/2]$ with spacing $a/(4NB)$, ordered by letter and then by position. Set $H'=NB$ in \eqref{eq:schedule}. We have $H'\epsilon=o(1)$ and
$\log(1/\theta_1)\lesssim\log(2+TQ_*)$.
Suppose
\begin{equation}\label{eq:manysmall}
 d_*\log(2+TQ_*) < c T^{1/L}\log T .
\end{equation}
Then \eqref{eq:bins} permits at most $B^{c_1m}$ bins at each stage, with any sufficiently small fixed $c_1>0$ by choosing $c$ small last. We show that fewer than $D$ pivots are impossible.

\paragraph{Invariant.}
Put $b_j'=\lfloor B^{1-j/(4L)}\rfloor$ for $0\le j<L$. Before round $\ell$ a surviving group has at least $c_{\ell} C_0 m^{L-\ell+1}$ blocks with $b_{\ell-1}'$ lows each and one high. Each low is identified by its block and alternative and has a distinct original level. All lows are below all highs and fixed levels. There is an ordered partition of the possible low values into $m$ consecutive base intervals, common to all blocks in that group, in each of which each individual block has at most $U_{\ell-1}$ low choices. We can take $U_0=1$ and $U_j=(C_4\log T)^j$ for a fixed $C_4$. Indeed initially split the sorted list into $m$ parts of equal size up to rounding. Successive occurrences of one position are $N$ ranks apart, and $B=o(m)$. All statements below hold for sufficiently large $T$.

\paragraph{Pivots.}
For $\ell<L$ run Appendix~\ref{sec:pivot} sorting all low alternatives in a group by value. A nested restriction removes the lowest specified fraction of \emph{alternatives}. Keep all high options. If a low query is pinned outside the retired group, retain in its group only allowed alternatives strictly earlier than the query level, excluding its own entire block. Starting with $n_0$ blocks of $b_0$ low choices each, a band between successive fractions therefore supplies at least $n_0 b_0/(2K_0)-b_0-2$ alternatives. When only a high query or a trim applies, the same lower bound holds. If at least $\lambda n_0 b_0$ alternatives remain, at least $\lambda n_0/2$ blocks have at least $\lambda b_0/2$ choices. Equalize these by restriction and set the other blocks high. This keeps a constant fraction of both counts after the bounded number of pivots and the trim. All new products are restrictions of those used for testing, and the base occupancy bound persists.

Write $n'$ for the surviving block count and $b'$ for their common number of lows. We have $b'\asymp b_{\ell-1}'$. Reduce $n'$ to a multiple of $m$ by fixing unused blocks high. We can assume $n'\ge m^2$ by choosing $C_0$ large, since each nonfinal compression below costs at most a constant times $m$ in block count.

\paragraph{A common grid and a balanced partition into bundles.}
Let $J=\lceil B^{1/3}\rceil$. Split all $n'b'$ ordered low alternatives into $m$ consecutive coarse cells with sizes differing by at most one. Within each coarse cell make \emph{two} ordered subdivisions, into $J$ fine cells and into $m$ children, each subdivision balanced to within one item. A coarse cell intersecting more than 256 old base intervals is called exceptional. There are at most $m/255$ exceptional cells since each such cell crosses at least 255 distinct old boundaries. Empty old intervals may first be deleted. Thus exceptional cells contain at most $n'b'/100$ options for large $T$. In every other coarse cell a single block contributes at most $u=256U_{\ell-1}$ items, and this also bounds its contribution in any subdivision.

There exists a partition of the blocks into bundles of $m$ such that in every nonexceptional coarse cell each bundle contributes at most $C_5 b'/J$ options to each fine cell and at most $U_\ell$ options to each child. To see this take a uniformly random permutation of the blocks and consider one bundle. For any of the specified subcells let $w_i\in[0,u]$ be the number of its options from block $i$, let $I_i$ indicate inclusion and put $X=\sum_i w_i I_i$, $\mu=\mathbb E X$. Distinct indicator products have expectation at most $(m/n')^k$ for $k$ distinct factors. Expanding the product gives
\[
 \mathbb E e^{X/u}\le\prod_i\left(1+\frac m{n'}(e^{w_i/u}-1)\right)
 \le \exp((e-1)\mu/u).
\]
Here $e$ denotes Euler's number. Hence $X\le 5\mu+10u\log T$ simultaneously by Markov's inequality and a union bound over at most $(n'/m)m(J+m)=n'(J+m)\le 2T^2$ choices. Fine cells have $\mu\lesssim b'/J+1$, and $b'/J$ dominates any fixed power of $\log T$. Children have $\mu\lesssim b'/m+1=O(1)$. This proves both bounds for fixed sufficiently large constants. By the bound on total exceptional mass, at least half the resulting bundles contain at most $mb'/16$ exceptional options.

\paragraph{Coarse sequences and fine cuts.}
For each such bundle, take the words selecting a low or the high at each block. Write the selected low values in strictly increasing order, ignoring high options. This sequence specifies the word, since every low value identifies its block and alternative. Bin the summed records as usual. Additionally bin by the ordered list of coarse cell indices in the sequence. The list is weakly increasing of length at most $m$, so there are at most $\binom{2m}{m}\le4^m$ possible lists. Thus at any fixed prefix of sequences in one bin all possible \emph{next} values belong to one coarse cell.

Call the end of a fine cell in a nonexceptional coarse cell good if some bin and some prefix allow at least $b_\ell'$ distinct next values at or below that cut and at least one next value above it. There are at least $c_2mJ$ good cuts in this bundle, with $c_2>0$ a fixed constant. Otherwise discard the exceptional cells and the fine cells ending at good cuts for the following counting argument. The discarded options number at most $mb'/16+c_2 C_5 mb'\le mb'/4$ for $c_2$ small. Thus at least $m/2$ blocks have at least $b'/2$ remaining low choices. Use $m'\ge m/2$ such blocks, allowing only the remaining lows in them and fixing every other block high.

Within any one bin the prefix tree of these restricted words now branches at most $b_\ell'+C_5 b'/J$ ways. Indeed, consider the last occupied fine cell of possible next values at a prefix. Earlier occupied cells together allow fewer than $b_\ell'$ values. Otherwise the end of the last such earlier cell is a good cut, since a greater value in the last occupied cell is possible. The last cell itself contributes at most $C_5 b'/J$. It follows that
\[
 (b'/2)^{m'}\le 4^m B^{c_1m}(b_\ell'+C_5 b'/J)^{m'} .
\]
This is impossible for $c_1<1/(16L)$ and sufficiently large $B$, as $b_\ell'/b'=O(B^{-1/(4L)})$. This proves the asserted number of good cuts.

There are at most $mJ$ fine cuts in the common grid. Averaging retains at least a fixed fraction of the bundles with one common good cut. In each retain $b_\ell'+1$ witnessing words in a single bin with the same prefix. Replace that prefix by the corresponding blocks' high options in all these words. The differences of records are unchanged. The next values become the respective minima, giving $b_\ell'$ lows and one high separated by the common cut. Discard the other bundles by setting them high. Crucially, a cut between two possible next values in one coarse cell is interior to that cell. In particular its right boundary is impossible because the larger next value must still lie inside the cell. Thus \emph{all retained minima across the group belong to the very same nonexceptional coarse cell}. Its $m$ children supply the next common base intervals. Each newly retained block has at most $U_\ell$ choices per child by the simultaneous load bound. This closes the invariant, and \eqref{eq:rawclose} gives the new table.

\paragraph{Last round.}
There are at least $c_L C_0 m$ blocks per surviving group before the classification queries. These are fixed queries, so a group surviving the pivots suffers no trimming. If there are fewer than $D$ pivots, use all words of low letters in one group, fixing other groups high. Their number exceeds $B^{c_1m}$ for small $c_1$. Collide two words by \eqref{eq:bins} and replace identical block assignments by highs on both sides. The resulting gap $ab/(4H')$ contradicts the output bound exactly as in Appendix~\ref{sec:precision}. All fractions in the induction were fixed independently of $c_1$ once $c_1<1/(16L)$, so there is no circular choice of constants. For $L=1$ only this last step is needed. The signed columns yield the claimed inverse-polynomial witnesses by $H'\le T^2$, \eqref{eq:schedule} and \eqref{eq:cert}, increasing $C_{D,L}$ if necessary.

\section{Matching construction with uniform attention}\label{sec:uniform}
This section proves Theorem~\ref{thm:uniform}. Here every $S_i=[T]$. Fix Lipschitz and magnitude bounds $K\ge1$ in maximum norm. Let
\[
 m=\lceil(8K/\epsilon)^{1/L}\rceil,\qquad
 1\le w\le m,\qquad
 W_\ell=m^{-\ell}\quad(0\le\ell\le L).
\]
We use $w$ channels per coordinate in parallel. We describe one coordinate until the last readout. All scalar quantities below are unscaled. Uniform attention averages over $U=T$ or $T+1$ rows, and a participating classification row serves as a dummy token of value one. The other rows carry numbers $y_t\in[0,1]$ approximating $f_i(x_t)$. Write $v=\min_{t\le U} y_t$. The classification row has the same dummy value when excluded.

\subsection{One refinement}
Suppose $v\in[A,A+W]$ with $W=W_{\ell-1}$. Initially $A=0$. Set
\[
 q=W/w,\quad \lambda=8m\log(2U)/W,\quad
 \eta=\log(2U)/\lambda=W/(8m),\quad
 \delta=e^{-\lambda q}/(2U).
\]
In particular $q\ge8\eta$. The $w$ channel values for row $t$ approximate
\[
 \psi_\lambda(y_t-A-(j-1)q),\qquad
 \psi_\lambda(u)=\min(1,e^{-\lambda u}),\quad j=1,\ldots,w
\]
to absolute error at most $\delta$. Let $H_j$ be the received averages. With $\rho(x)=\min(1,\max(0,x))$, define
\[
 s_j=q\rho\left(\frac{-\lambda^{-1}\log\max(H_j,\delta)-\eta}{q-2\eta}\right).
\]
Write $d_j=v-A-(j-1)q$. If $d_j\le0$, the true average is at least $1/U$ and $H_j\ge 1/(2U)$, so $s_j=0$. If $d_j\ge q$, the true average is at most $e^{-\lambda q}$, giving $s_j=q$. For $0<d_j<q$ the true average lies in $[e^{-\lambda d_j}/U,e^{-\lambda d_j}]$. The error allowance implies
\[
 \frac{e^{-\lambda d_j}}{2U}\le H_j\le 2 e^{-\lambda d_j}.
\]
Consequently the negative log estimate is within $\eta$ of $d_j$. The clipped affine rescaling in the formula for $s_j$ moves any number clipped to $[0,q]$ by at most $\eta$. Hence $|s_j-d_j|\le2\eta$ in this partial segment.

The progress variables are a prefix of full segments, at most one partial segment, and then zeros. Thus
\[
 B=A+\sum_j s_j,\qquad |B-v|\le2\eta .
\]
If $\ell<L$, use the ideal next left endpoint $B-4\eta$, approximated by a shared scalar $A'$ to error at most $\eta$. Then $v-A'$ lies between $\eta$ and $7\eta$, within the next width $8\eta=W_\ell$. In particular all actual endpoints lie in $[-1,1]$.

\subsection{One hidden layer suffices}
The formula for $B$ might appear to require first computing all $s_j$, then applying another nonlinear map. Instead, for \emph{any} scalar function $\Phi$, on these inputs we have the exact identity
\begin{equation}\label{eq:tel}
 \Phi(B)=\Phi(A)+\sum_{j=1}^w
 \left[\Phi(A+(j-1)q+s_j)-\Phi(A+(j-1)q)\right].
\end{equation}
Full segments telescope, zero segments cancel, and a partial segment terminates the sum.

For the new left endpoint take $\Phi(b)=b-4\eta$. For the next channel $k$ take
\[
 \Phi(b)=\psi_{\lambda'}(y_t-b+4\eta-(k-1)q')
\]
with the next layer's parameters. Each term in \eqref{eq:tel} uses only $A,H_j,y_t$, or fewer inputs. Approximate the endpoint with error at most $\min(\eta,\delta'/(2\lambda'))$ and each channel with error at most $\delta'/2$. The error in the endpoint adds at most $\delta'/2$ to the channel error because $\psi_{\lambda'}$ is $\lambda'$-Lipschitz. The endpoint subnet reads only shared slots, so the approximation is exactly the same in every row. This proves the induction for the actual approximate channels. No $s_j$ is required as an intermediate network state.

For the last FF apply \eqref{eq:tel} successively in every coordinate to $F$ with its arguments clipped to $[0,1]$. The result is a signed sum of at most $(2w+1)^D$ terms, each depending on at most $2D$ inputs, one common endpoint and at most one averaged channel per coordinate. This is an expansion of a single scalar function on the input to the last FF. Approximate the sum to error $\epsilon/4$ by parallel shallow networks. Since $2\eta_L=W_L/4$ and the token estimates may be taken within $\epsilon/(8K)$ of $f_i$, the total error is less than $\epsilon$.

\subsection{Entries, widths and encoding}
The primitive $s_j$ has global Lipschitz constant at most $2/(\lambda\delta)$ in $H_j$. All arguments in the expansion are in bounded intervals, with $\lambda,\lambda'$ polynomial in $m,\log(2U)$ and
\[
 \delta^{-1}=2U(2U)^{8m/w}
\]
in every round. Every term of every expansion, divided to account for the input scaling below, has magnitude, Lipschitz constant and required inverse approximation tolerance bounded by
\[
 (Tm)^{C_{d,D,L,K}m/w}.
\]
Indeed one may divide the error allowance by the number of terms before approximating them. Lemma~\ref{lem:compile} applies to each term in a dimension bounded by $\max(d,3,2D)$, independently of $w$. The terms are stacked in parallel, with zero input weights on unused slots counted in full.

For initialization approximate $f_i$ by a shallow network with values in $[0,1]$, to tolerance $\min\{\epsilon/(8K),\delta_1/(2\lambda_1)\}$. For example, approximate first to a third of this tolerance, then add that third and divide by one plus twice that third in the output affine map. Approximate each exact first channel as a function of $f_i(x_t)$ directly to $\delta_1/2$ on the input cube, without composing two trained layers. This meets the tolerance for the channels of the \emph{actual} approximations $y_t$ as well.

Use slots for $D$ token values, $D$ endpoints, $Dw$ transmitted channels and $Dw$ empty receiving slots. Scale all by $\alpha=1/(8Dw)$. Even allowing channel magnitudes up to two, row norms are at most one. Class initialization uses the same constant entries with $y_t=1$. Zero query and key matrices make every attention row uniform. Value and output projections copy the averaged channels into the blank slots, and residuals preserve the token and endpoint slots. Each intermediate FF copies the original token values exactly with the identity on their scaled positive range, emits the new endpoints and channels and clears the receive slots. The last FF ignores any residual on the transmitted slots. Scaling the inputs to these functions costs only polynomial factors in $w$. Splitting bounded coefficients as in Lemma~\ref{lem:compile} and including every zero matrix and every dense entry gives
\[
 n=2D+2Dw,\qquad
 \log(2+M)\le C_{d,D,L,K}(m/w)\log(2Tm).
\]
This realizes the entire width range with a common inverse temperature of one. There is no position code. The proof uses full sets in the initialization of the first channels.

\subsection{Proof of Corollary~\ref{cor:error}}\label{sec:error}
\begin{proof}
For the fixed budgets put $e=\max(1,2p,b)$. Since $Z\le(3+C_M^2+C_\beta)T^e$, every admissible network satisfies $\log Z\le(e+1)\log T$ for $T\ge 3+C_M^2+C_\beta$. Write $c_*$ for the constant in the $n'\log Z$ version of Theorem~\ref{thm:rank}. Choose $0<c<1$ below its accuracy threshold with $c_*(1-a)c^{-1/L}/2>e+1$. Take $T_0$ above both length thresholds with $cT_0^{(1-a)/2}\ge1$. If a network achieves error at most $c n^{-L}$, apply the theorem at this tolerance. Then $H_0=n^L/c\le T$ and $T/H_0\ge T^{(1-a)/2}$. The rank cap excludes the witness. Since $\log(2+T/H_0)\ge(1-a)\log(T)/2$, this forces $n'\log Z>(e+1)n\log T$, a contradiction to $n'\le n$, even for $n=1$. Thus each feasible error exceeds $c n^{-L}$ and its infimum is at least $c n^{-L}$. The lower bound includes the empty class.

For the upper bound take $m=\lfloor n/(2D)\rfloor-1\ge n/(4D)$ for $n\ge8D$. Choose $n_0$ so also $m^L>8K$. At $\epsilon=8K/m^L$ the ceiling in Theorem~\ref{thm:uniform} equals $m$ exactly. Set $w=m$. Rank is zero, $n'=2D(1+m)\le n$ and all inverse temperatures can be one. With $C_U$ the constant there, $M\le(2Tm)^{C_U}\le 2^{C_U}T^{(1+a/L)C_U}$ since $m\le n\le T^{a/L}$. Thus $C_M\ge2^{C_U}$, $p\ge(1+a/L)C_U$ and $C_\beta\ge1$ suffice. Take $C=8K(4D)^L$ and enlarge $T_0$ to at least $n_0^{L/a}$ so the window is nonempty.
\end{proof}

Let $\eta=\|Y_T-H_T\|_\infty\le T^{-a}$. Define $E^Y_r$ as the infimum of $\|N-Y_T\|_\infty$ over the same independently run networks, at depth $L$ with the same dimension and resource caps. The triangle inequality gives
\[
 \|N-Y_T\|_\infty\le\|N-H_T\|_\infty+\eta,\qquad
 \|N-H_T\|_\infty\le\|N-Y_T\|_\infty+\eta .
\]
Hence $E^Y_r\le E_r+\eta$ and $E_r\le E^Y_r+\eta$, without assuming attainment. If the class is empty both infima are $+\infty$ and these extended-real inequalities still hold. Thus $E^Y_r\ge c n^{-L}-T^{-a}$, positive as a bound precisely when $n^L<cT^a$. In particular $E^Y_r\ge (c/2)n^{-L}$ if $n^L\le(c/2)T^a$. For budgets admitting the construction, $E^Y_r\le C n^{-L}+T^{-a}\le(C+1)n^{-L}$ throughout the stated window. The lower argument works also below $n_0$. We make no such upper claim there.

\section{Bounded shallow approximation and rank sufficiency}\label{sec:positive}
\begin{lemma}[A fixed-dimensional shallow network]\label{lem:compile}
For fixed $q$ and $\vartheta\in(0,1]$, functions on $[-1,1]^q$ bounded by $B$ and satisfying
$|g(x)-g(y)|\le B\|x-y\|_\infty^\vartheta$
admit uniform approximation to tolerance $0<\nu<1$ by one hidden layer with activation $\rho$, unit entry bounds and width polynomial in $(1+B)/\nu$. The degree depends only on $q,\vartheta$.
\end{lemma}
\begin{proof}
Extend by coordinate reflection to a function of period four, preserving the modulus in periodic distance. Convolve with a product of copies of the nonnegative kernel
\[
 K_m(t)=b_m\left(\frac{\sin(m\pi t/4)}{\sin(\pi t/4)}\right)^4,\qquad -2\le t\le2 ,
\]
normalized to integral one. The fourth power is bounded by $C\min(m^4,|t|^{-4})$ and is at least $c m^4$ for $|t|\le1/m$. Thus $b_m\le C/m^3$ and the kernel's first absolute moment is $O(1/m)$. Jensen's inequality gives approximation error $O_q(Bm^{-\vartheta})$. Take $m$ polynomial in $(1+B)/\nu$ for error at most $\nu/2$. The kernel has trigonometric degree $2(m-1)$ by the geometric sum formula. Hence the convolution is a sum of $O_q(m^q)$ real sines and cosines of amplitudes at most $2B$.

For a nonzero frequency $k$ use the ridge $v=k^\top x/\|k\|_1$. Each univariate term as a function of $v\in[-1,1]$ has derivative bounded by $C_q Bm$. Interpolate by linear splines with mesh at most $\nu/(C'_q(1+B)m^{q+1})$ to give combined error at most $\nu/2$. Each slope jump is bounded by $2C_q Bm$. A hinge $(v-u)_+$ on this interval equals $2\rho((v-u)/2)$. The initial affine part uses a constant unit and $2\rho((v+1)/2)$. Split any large outgoing coefficient $c$ over $\lceil|c|\rceil$ identical units. This yields the polynomial bound. A bounded input interval of polynomial length, a known polynomial input rescaling, or an affine ridge with polynomial coefficients on a bounded box is handled by the same scaling of hinges. On a smaller cube extend first by clipping. No additional layer is needed.
\end{proof}

\subsection{Two layers, including zero residuals}
We give a self-contained proof of Theorem~\ref{thm:positive}. Put $R=2D-1$, $m=DR$, $\eta=\epsilon/(16K)$, $\alpha=1/(2D)$. Approximate each $f_i$ in the encoder by $\phi_i$ to error $\eta$. Set
\[
 r_{ti}=\tfrac14(1+\phi_i(x_t)+\ind_{\{t\notin S_i\}}),\qquad r_{\class,i}=1 .
\]
These scores are in $[0,1]$. For $r_i^*=\min_{s\le U}r_{si}$ we have $|4r_i^*-1-v_i|\le\eta$, since an ineligible row has penalized unperturbed value at least one. The penalty is additive and uses a charged position table.

Partition the $U$ participating rows into $D$ groups of sizes differing by at most one. Give the excluded classification row, if any, a duplicate group label. Embed $\alpha(e_{g(t)},r_t,0)$ in an $m$-dimensional bank, with $e_j$ a basis vector. Use the first block as query, the negative of the second as key and the second as value. At common inverse temperature $4\log(2U)/(\eta\alpha^2)$ the unscaled output for group $j$ is a convex average $y^{(j)}$ of the score vectors with weights proportional to $\exp[-4\log(2U)r_{sj}/\eta]$. The entropy bound on a soft minimum gives
\[
 r_i^*\le a_i:=\min_j y_i^{(j)}
 \le y_i^{(i)}\le r_i^*+\eta/4 .
\]
Indeed for probabilities proportional to $e^{-cx_s}$ the expected score differs from its minimum by at most $\log(U)/c$. This follows by writing the log partition function as entropy minus $c$ times the expected score.

\paragraph{When a residual preserves the label.}
The worker mechanism of \citet[Theorem 2 and Appendix E.3]{xie} has a direct adaptation here. The query is fixed for each group, so no guess of a final bit or Boolean decision margin is needed. When $e_1=1$ and $g(t)$ survives in a separate slot, emit
\[
 \rho\big(\alpha y_i^{(g(t))}+\alpha\ind_{\{g(t)=i\}}-\alpha\big)
 =\alpha\ind_{\{g(t)=i\}}\,y_i^{(i)} .
\]
If $m_i$ participating rows have label $i$, uniform attention followed by multiplication by $U/(\alpha m_i)$ recovers $y_i^{(i)}$. The ratio $U/m_i\le2D$ and the fixed state scaling are absorbed into the final shallow readout by Lemma~\ref{lem:compile}. Thus even the continuous bounded version with retained labels uses the earlier division of work. The next argument also works when the label disappears completely.

\paragraph{When labels can be lost.}
The distribution $\mu_i$ of these responses in coordinate $i$, counting participating rows with multiplicity, is a probability measure supported on at most $D$ points of $[0,1]$. Its minimum has mass at least $w=1/(2D)$. For any two such measures with minima $a<b$ and moment vectors $M_R$ of degrees one through $R$,
\[
 w(b-a)^R\le\int (b-x)\!\!\!\prod_{\substack{u\in\operatorname{supp}\mu\\u>b}}(x-u)^2\,d(\mu-\nu)(x)
 \le 2^R\|M_R(\mu)-M_R(\nu)\|_\infty .
\]
The polynomial is nonpositive on the second support and nonnegative on the first, its value at $a$ is at least $(b-a)^R$, and its absolute coefficient sum is at most $2^R$. The constant cancels. The exponent also follows from the Wasserstein estimate of \citet[Proposition 1 in the preprint]{wuyang}, since transporting the leftmost mass costs at least $w(b-a)$. Finite support matters. Counting atoms alone would permit a diffuse component.

Use $\sigma=1/(2\sqrt m)$. The first FF approximates each of the $m$ powers of the unscaled responses to error $\omega$ before multiplication by $\sigma$, using linear interpolation on $[0,1]$. This can keep each interpolated power in $[0,1]$. The second attention is uniform. Define on an arbitrary unscaled moment vector $v$ the function
\[
 Q(v)=\rho\left(\inf_\mu\left\{\min\operatorname{supp}\mu+
 2(\|v-M_R(\mu)\|_\infty/w)^{1/R}\right\}\right),
\]
where the infimum is over the finite-support measures above. This equals the minimum on attainable moment vectors by the inequality and is globally $1/R$-H\"older with constant $2 w^{-1/R}$. Choose $\omega=w(\eta/2)^R$. The pooled data divided by $\sigma$ give endpoint error at most $\eta$. The last FF directly approximates the single composite map
$F((\rho(4Q(v_i/\sigma)-1))_i)$ on its scaled inputs with error $\epsilon/4$ by Lemma~\ref{lem:compile}. The argument error per component is at most $6\eta$, so total error is at most $6K\eta+\epsilon/4<\epsilon$. All size bounds are polynomial in $1/\epsilon$ at fixed dimensions and regularity, plus the $O_D(T)$ position table. No infimum is evaluated during inference.

For any residual flags use two banks of $m$ coordinates. States occupy the first bank with the second zero. Each attention writes to the second bank, and each FF reads only that bank and clears it at output. Encoded row norms are at most $\alpha\sqrt{D+1}$ and the power vectors have norm at most $1/2$. The first layer has at most $D$ distinct probability rows and all subsequent rows are uniform. For extra depth, apply the uniform average in layer two and copy its scaled nonnegative moment vector in every row. Further uniform attention preserves this vector until the final readout. This proves the asserted stacked rank and the residual conventions.

\subsection{Additive positions under uniform attention}\label{sec:position}
Uniform attention can equivalently be implemented with all query matrices zero and inverse temperature one, so no large temperature enters this lower bound. For Corollary~\ref{cor:positions}, choose every $S_i$ equal to the first $\lfloor T/2\rfloor$ positions. Pair each variable row in the lower-bound construction with its own row in the second half, and put the low point and filler on opposite sides. The two options swap these inputs. The token features sum to a constant on each pair. The sum of position vectors is fixed as well. Thus the first uniform attention gives a constant output in every head throughout the entire product, under either classification convention. With or without residuals the first FF leaves each row a function only of its own pair option. The guards are fixed in the first half. These disjoint pairs provide exactly the initial conditions for the lower bound with $L-1$ rounds left. At depth one the fixed classification output cannot resolve even a single pair swap changing the minimum by a constant.

Conversely, for arbitrary nonempty sets, the position table supplies membership bits and the data state contains a scaled copy of $x_t$. The first attention can be zero in value with a residual. Its FF initializes the construction of Appendix~\ref{sec:uniform} for $L-1$ rounds. For each coordinate separately use the masked function $b f_i(x)+(1-b)$ for the membership bit $b$. It has a Lipschitz extension to the continuous bit interval $[0,1]$. Apply the same initialization directly to this function in dimension $d+1$, ignoring unrelated bits. A classification row uses all bits zero. Keep distinct input and output slots if necessary. The row dimension remains $O_{d,D}(w)$, and the table costs $O_{d,D}(Tw)$ dense entries. Its log cost is already covered. A jointly computed position-content encoder could perform this masking at the start. Strict additivity is essential for the delay argument.

\section{A large-temperature counterexample}\label{sec:escape}
We prove Theorem~\ref{thm:escape}. Here $d=1$, $S_i=[T]$, the classification row is excluded from keys and values, and residuals are allowed. Take distinct $c_i=i/(D+1)$ and $f_i(x)=(x-c_i)^2$. Initially let $F(z)=\sum_i z_i$. These functions meet the stated nondegeneracy conditions. They genuinely require $D$ minima. On an open product of $D$ small intervals on rising slopes, one distinct row wins each minimum and each row affects the output strictly. A putative representation by fewer continuous minima gives a finite closed cover of this box by its tuples of winning indices. On some relative interior a varying row would be missing and could be changed with the tuple fixed. This contradicts strict dependence. The same proof works for any nonzero coefficients in the sum.

\subsection{Compressing several minima into a small positive number}
Put $\gamma=A T^2\log T$ with $A=1000(D+1)^2$. A bounded-entry one-hidden-layer encoder can approximate each $e^{-\gamma f_i}$ multiplicatively within $e^{\pm1}$ by linear interpolation with mesh at most $1/(2\gamma)$. Indeed the logarithm has derivative of magnitude at most $2\gamma$, and interpolation stays between adjacent endpoint values. The outputs belong to $[e^{-\gamma},1]$ and the widths are polynomial in $T$ by the spline argument of Lemma~\ref{lem:compile}. Uniform attention supplies the means $x_i$ of these outputs. If $v_i=\min_t f_i(x_t^{\rm data})$, then
\[
 v_i-1/\gamma\le -\log(x_i)/\gamma
 \le v_i+(\log T+1)/\gamma .
\]

We need multiplication up to a polynomial \emph{factor} even for exponentially small inputs. Set $J=\lceil 8(D+1)\gamma\rceil$, $\mathcal A=\{2^{-j}:0\le j\le J\}$, $b_0=|\mathcal A|$. For $x,y\in[2^{-J},1]$ put
\[
 P(x,y)=\frac1{2b_0^2}\sum_{a,b\in\mathcal A}ab
 \left[\rho(x/a)+\rho(y/b)-\rho(x/a+y/b)\right].
\]
Every summand before the common prefactor is nonnegative. A nonzero summand requires $x/a+y/b>1$, so $a<2x$ or $b<2y$. Since the bracket is bounded by each of $x/a$ and $y/b$, the summand is at most $2xy$. The dyadics just below or equal to $x,y$ give at least $xy/4$. Hence
\begin{equation}\label{eq:mult}
 xy/(8b_0^2)\le P(x,y)\le xy.
\end{equation}
No large incoming coefficient is needed. For example $ab\,\rho(x/a+y/b)=\min(bx+ay,ab)$. With inputs scaled by $\alpha\le1/4$ the scaled cap is
$\rho(\alpha(bx+ay))-\rho(\alpha(bx+ay)-\alpha ab)$.
The two other terms are similar. Thus a product consumes one shallow FF of polynomial width.

Pad the leaves by exact ones to the next power of two. Use the first FF and then $\lceil\log_2 D\rceil-1$ residual FF layers with zero attention output and uniform weights to form a balanced tree of these products. Every leaf mean is at least $e^{-\gamma}$ by the interpolation range. Even using only $e^{-\gamma-1}/T$, induction over fewer than $2D$ product gates bounds each input below by $e^{-D\gamma-D}T^{-D}(8b_0^2)^{-2D}>2^{-J}$ for large $T$. The common root $p$ in every row satisfies
\[
 g=-\log(p)/\gamma,\qquad
 \left|g-\sum_i v_i\right|
 \le\frac{D(\log T+1)+2D\log(8b_0^2)}{\gamma}
 <\frac1{4T^2}.
\]
We have $0\le g\le D+1$. No layer explicitly takes the logarithm.

\subsection{Reading a logarithm from positional rows}
For $0\le j<T$, let the positional coordinate be $r_j=j/T$. With a grid $t_j=u+\Delta j$ use identical query rows with logits
\begin{equation}\label{eq:reader}
 j-p e^{\gamma t_j}=j-R^{j-z},
 \qquad R=e^{\gamma\Delta},\quad z=(g-u)/\Delta .
\end{equation}
Use value $r_j$ and let $Y_R(z)$ denote the received mean. Whenever $R\ge4$ and $1\le z\le T-1$,
\begin{equation}\label{eq:response}
 |T Y_R(z)-z|\le32,\qquad
 Y_R'(z)\ge c\log R/(T R)
\end{equation}
for an absolute $c>0$. To see this put $k=\lfloor z\rfloor$. In units of $e^k$, the unnormalized weights at $k,k-1$ are at least $e^{-1},e^{-2}$. At $k-m$, $m\ge0$, the weight is at most $e^{-m}$. At $k+1$ it is at most one since $R^{1-(z-k)}>1$, and at $k+m$, $m\ge2$, it is bounded by $\exp(m-4^{m-1})\le e^{-m}$. These series bound the normalizer by three and the first absolute moment about $z$ by 32 after normalization. Differentiation gives
$T Y_R'=(\log R)\operatorname{Cov}(j,R^{j-z})$.
In the pairwise covariance formula every contribution is nonnegative. The pair $k,k-1$ contributes at least a constant times $(1-1/R)/R$.

The same reader with the exponential terms $R^{j-z}$ multiplied individually by factors in $[1-\nu,1+\nu]$ for $0<\nu\le1/2$ changes its normalized mean by at most $C\nu$. Indeed interpolate these factors linearly. The derivative is bounded by $\nu$ times the mean of $R^{j-z}$, since the centered values have magnitude at most one. Its numerator after division by $e^k$ is bounded by the sum of $e^{j-k}X_j e^{-X_j/2}$ with $X_j=R^{j-z}$. For $j\le k$ this is bounded by a geometric sum. For $j=k+m>k$ use $X_j e^{-X_j/2}\le 4e^{-X_j/4}$ and $X_j\ge4^{m-1}$. The $k$ term alone bounds the normalizer below by $e^{-3/2}$. This estimate avoids a uniform absolute logit error on keys whose logits can be very negative.

\subsection{Two scales and implementation}
Take $B=D+3$, $C_0=128B$. First use $u=-1,\Delta=B/T$. Then $z\in[T/B,(1-1/B)T]$. Thus $\theta=-1+B Y_R(z)$ has $|\theta-g|\le32B/T$. For the second reader use
\[
 u'=\theta-C_0/T,\qquad \Delta'=2C_0/T^2 .
\]
Now $z'=(g-u')/\Delta'\in[3T/8,5T/8]$ and $R'=e^{\gamma\Delta'}=T^{2AC_0}$. The second inverse response on $[1,T-1]$, extended constantly beyond its range of inputs, has Lipschitz constant at most $C T R'$ by \eqref{eq:response}. Use relative exponential error $\nu=T^{-2AC_0-10}$. The inverse applied to the perturbed mean then recovers $z'$ to $O(T^{-9})$. The final FF approximates $u'+\Delta' Y_{R'}^{-1}(\cdot)$ to $1/(4T^2)$, reading $u'$ from the residual. This is a function of two coordinates with polynomial Lipschitz constant. The full error is strictly less than $T^{-2}$ for all sufficiently large $T$.

Here are the slots and weights realizing those formulas. Use a fixed scale $\alpha=1/(100(D+3)^2)$ and $B_{\rm off}=10(D+3)$. Set the common inverse temperature to $\beta=\alpha^{-2}e^{B_{\rm off}\gamma}$. In each reader the unscaled state contains $1,p,r_j,\kappa_j$ with
\[
 \kappa_j=\exp(\gamma(t_j-B_{\rm off})).
\]
A query projects the scaled $(1,p)$ and a key projects the scaled $(T e^{-B_{\rm off}\gamma}r_j,-\kappa_j)$. Their dot product times $\beta$ is exactly \eqref{eq:reader}. The value projection writes the scaled $r_j$ average into a blank slot. A first-grid key can be stored directly in the additive position table, along with $r_j$. The intervening product layers pass these slots and the constant by identity and place products in separate slots. The first average of the encoded input features also goes to a blank block.

After the first reader the shared FF copies $p,1,r_j$, retains $\theta$ by an affine map, clears the receiving slot and generates the second key. The desired unscaled key is the exponential of $\gamma$ times
$\theta-C_0/T+(2C_0/T)r_j-B_{\rm off}$.
The argument before multiplication by $\gamma$ is affine in two available scalars and stays in a fixed negative interval for all large $T$. On that interval a linear spline with mesh at most $\nu/(2\gamma)$ has relative error at most $\nu$ by the ratio of adjacent endpoint values. This is a polynomial number of knots. The key is always scaled down \emph{before} interpolation. Slopes are bounded by $\gamma$, and the affine ridge has a fixed bound on the sum of its coefficient magnitudes, allowing bounded-entry realization by normalization and copying. An excluded classification row may use $r_j=0$ and arbitrary valid grid-key slots because only its query matters. Signed affine copies, when needed, use $\rho(t)-\rho(-t)=t$ on $[-1,1]$. There are at most $10(D+3)$ slots and all unscaled emitted entries have magnitude at most $2(D+3)$ for large $T$. The chosen scaling keeps the row norms below one. Classification queries in the two readers are identical to the data queries. Thus only these two layers can have positive centered rank and each has rank at most one.

\subsection{Only two layers and three minima}\label{sec:escapetwo}
A related example already defeats a parameter-only bound at $D=3,L=2,h=1$ in the matching regime $0<a<1$. Use the same three functions $f_i$ and let $F(v)=-2v_1+v_2+v_3$. All partial derivatives remain nonzero. Set $\gamma=100T\log T$, $\beta=\alpha^{-2}e^{10\gamma}$. The first layer uses identical queries with score $-\gamma \widetilde f_1(x)$ at a key $x$, where $|\widetilde f_1-f_1|\le1/\gamma$. A scaled constant query and scaled key coefficient $-\gamma e^{-10\gamma}$ suffice. Its two value functions are
\[
 e^{-\gamma(1+f_i(x)-f_1(x))},\qquad i=2,3,
\]
interpolated to multiplicative factors $e^{\pm1}$, as above. The functions in the negative exponent are nonnegative, bounded by two and Lipschitz with a fixed constant. Hence the encoder has polynomial size. The resulting means satisfy
\[
 y_i=e^{-\gamma}
 \frac{\sum_t\exp(-\gamma f_i(x_t)+e_{it})}
 {\sum_t\exp(-\gamma f_1(x_t)+e_{1t})},\qquad
 |e_{it}|\le 2,\quad |e_{1t}|\le1 .
\]
Consequently $-\log(y_i)/\gamma$ differs from $1+v_i-v_1$ by at most $(\log T+3)/\gamma$. In fact $1+f_i(x)-f_1(x)\ge1/2$ and $1+v_i-v_1\ge7/16$ since $f_1\le9/16$. The interpolants lie between $e^{-2\gamma-1}$ and $e^{-\gamma/2+1}$. Thus $2^{-J}\le y_i\le1$ for large $T$. The first FF computes $p=P(y_2,y_3)$ using \eqref{eq:mult} and passes the positional reader slots from the residual. With $g=-\log(p)/\gamma$ we have $|g-2-F(v)|=O(1/T)$ and $0\le g\le5$ for large $T$. The second layer uses \eqref{eq:reader} with $u=-1,\Delta=7/T$. Its affine readout $-3+7Y_R(z)$ has error $O(1/T)$ by \eqref{eq:response}. This is below $T^{-a}$ for every fixed $0<a<1$ at sufficiently large $T$. All queries within each layer coincide, so the centered stack has rank at most two. The common inverse temperature is exponential in $O(T\log T)$.

\section{When the first layer alone is a bottleneck}\label{sec:first}
The additive records also recover a sharper first-layer statement when local information cannot pass the first layer. We give two versions to distinguish variation in a query from variation in its response.

\begin{proposition}[First-layer queries]\label{prop:first}
Let $e_1=0$ and let the encoder be continuous in each token. Let $\Lambda\ge1$ bound the Lipschitz amplification from the first layer's raw convex means to the final output on actual pairs of runs, in maximum row-head Euclidean norm. For each head and query $q$, let $p_q(s,x)=\beta_1\langle q,K u_s(x)\rangle$, including the fixed classification key if present. Use the pseudometric
\[
 d(q,q')=\sup_{s,x}(p_q-p_{q'})-\inf_{s,x}(p_q-p_{q'})
\]
within a head. Let $Q_\delta$ be the maximum over a \emph{single input} of the sum over heads of the maximum sizes of strictly $\delta$-separated subsets of their queries. Include classification queries. Set $\delta=\epsilon/(16D\Lambda)$ and $m=\lfloor T/8\rfloor$. For $T\ge32D$ let $B=\lfloor ab/(4m\epsilon)\rfloor\ge2$ with $a,b$ from Appendix~\ref{sec:lower}. If $Q_\delta<D$ and the network achieves uniform error $\epsilon$, then
\[
 m\log B\le Q_\delta(n+1)
 \log\left(2+\frac{8m(\sqrt n+1)\Lambda}{\epsilon}\right).
\]
\end{proposition}
\begin{proof}
The pseudometric is the oscillation seminorm modulo constant logits. At fixed input, the raw mean changes by at most $d(q,q')$, by integrating its derivative along the segment of score vectors. This derivative is an average of states multiplied by score increments minus their weighted mean increment.

At most $D-1$ positions have some head's query image of diameter greater than $2(D-1)\delta$. Otherwise choose these positions successively, avoiding the closed $\delta$-balls of previously chosen queries of the same head. A connected image covered by $k$ such balls has diameter at most $2k\delta$, since the intersections with the image form a connected intersection graph after removing empty sets. Each query image is connected by token continuity. Selections at distinct positions are independent and would give $D$ head-labelled queries simultaneously.

Fix the exceptional positions at $x_0$. At the all-filler input choose maximal separated sets in each head. Assign each row of each head a fixed representative within $\delta$ there. Every admissible variation of these rows remains within $(2D-1)\delta$ of its representative. For each representative in turn, select a free data row and a point in $\{x_0\}\cup\bigcup_j V_j$ maximizing its score over the still free row-point choices. Fix this anchor, dividing all weights for that representative by its anchor weight. Remaining free weights are at most one. Older fixed keys may be larger and cause no problem. One group $i$ has no anchor value in $V_i$. For each $j\ne i$ set a fresh row of $S_j$ at the minimizer of $f_j$, then select $m$ free positions of $S_i$. There are enough positions since at most $3(D-1)$ have been fixed.

At those $m$ positions use $B$ alternatives per position from $mB$ globally distinct levels in $[z_i,z_i+a]$, separated by at least $a/(mB)$. Other free rows are fillers. For each representative bin the sum of the changing normalized weights and the sum of those weights times the initial vectors in cubes of side $\epsilon/(4(\sqrt n+1)\Lambda)$. The coordinates lie in $[-m,m]$. If two distinct words fall in the same bins, replace every common letter by the filler at that same position. This preserves all coordinate differences. The remaining minima differ by at least $4\epsilon/b$ and the other minima are fixed. Each denominator is at least one, hence raw representative averages differ by at most $\epsilon/(4\Lambda)$. Returning to the actual queries costs at most $2(2D-1)\delta$. The two outputs differ by less than $\epsilon$, contradicting the target gap of at least $4\epsilon$. Counting bins proves the proposition. In particular only the two actual network runs enter the amplification bound.
\end{proof}

For one head with square $n$-dimensional projections one may use $\Lambda=\max(1,n^2G_1\prod_{\ell=2}^L G_\ell(1+n^2+4\beta_\ell n^4))$ for FF Lipschitz constants $G_\ell$. Indeed a row-state change of size $s$ in maximum row norm changes each later logit by at most $2\beta_\ell n^2s$, giving the displayed bound after projection and the optional residual. Multiple heads require the corresponding concatenation and projection norms.

\paragraph{First-layer rank with content-independent queries.}
Retain $e_1=0$ and the amplification bound $\Lambda$ of Proposition~\ref{prop:first}. Suppose first-layer queries depend only on positions and heads. Apply the single-stage argument of Appendix~\ref{sec:lower} using the full row state in \eqref{eq:record}, tolerance $\theta=c/(H\Lambda)$ and $L=1$ in the block counts. All first queries are now fixed on the product, so test all columns without pinning query options or trimming by rank. The raw comparison \eqref{eq:rawclose} applies at changed rows themselves. Thus the final output difference is bounded by $C_D\Lambda\theta$, small enough for the same contradiction. At $H\asymp H_0$, $k=\lfloor T/(8DH)\rfloor$ this gives a first-layer minor $\Delta_D(P_1)\gtrsim(TH\Lambda)^{-D}$ or $n\log(2+H\Lambda)\gtrsim H\log(2+T/H)$.

\paragraph{Content-dependent queries can transmit local data.}
Without first-layer residuals, even a centered attention matrix of rank one can pass each token separately to the next layer. Exclude the classification key. For scalar inputs let the two positional key types have counts $T_0,T_1$ within a factor two of each other, and take unscaled logits $0$ and $\lambda x_t$ for the two types, with values zero and one respectively. The received coordinate is $p_t=T_1 e^{\lambda x_t}/(T_0+T_1e^{\lambda x_t})$. For $0<\lambda\le1$ this has derivative at least $c\lambda$ on $[0,1]$. Encoding the type in a separate slot, scaling all coordinates by a constant and compensating in the projections or temperature gives the stated unit bounds. A shallow spline can recover $x_t$ to precision $\nu$ with width polynomial in $1/\nu,1/\lambda$. The probability rows are linear combinations of two fixed group averages, and centering leaves just one direction. This example explains the need to track subsequent layers. A first-layer residual could transmit the tokens even with uniform weights.

\section{Generated directions and output-preserving changes}\label{sec:intervene}
Write $J=\mathbf1\mathbf1^\top/T$ and $j=\mathbf1^\top/T$. Here both layers have one head, the classification key is excluded, and the last layer uses only its classification query. An intervention replaces specified probability rows during evaluation. All values and row maps are recomputed with the original weights.

\begin{proposition}[Two limits of interpreting the stack]\label{prop:intervene}
\leavevmode
\begin{enumerate}
\item For $T\ge D+1$ a network with $D$ nonzero singular values of $A$, all $1/2$, computes the scalar mean. Uniformizing one data query can change the answer, yet uniformizing all queries preserves it on every input.
\item Suppose $2D$ divides $T$, the sets are full and $F(v)=D^{-1}\sum_i v_i$. A fixed-row-dimension network of uniform error below $\epsilon/2$ can be changed to give exactly the same output with centered rank at most one by uniformizing layer one and attenuating the final probability row toward $j$. The attenuation may be chosen separately for each input, using the unmodified run.
\end{enumerate}
For the second construction with its fixed decoder, $\lceil\log_2\lceil1/\epsilon\rceil\rceil$ bits suffice to select an attenuation with uniform output error at most $\epsilon$. Already for two quadratic distances the worst-case requirement for this codebook model is $\Omega(\log(1/\epsilon))$ bits as $\epsilon\downarrow0$.
\end{proposition}

\begin{proof}
\textbf{Joint cancellation.}
Partition the positions into $D+1$ nonempty groups. Let $B$ average within each group. A logit increment $\log(1+T/|g|)$ inside the query's group $g$ gives normalizer $2T$, hence data block $P_1=(J+B)/2$. Set the first classification query and the final query to zero. The only nonzero block of the centered stack is $(B-J)/2$. Since $B$ and $J$ are orthogonal projections onto nested subspaces of dimensions $D+1$ and one, this gives the claimed spectrum. With no residuals and scalar values, $jP_1=j$. Replacing just row $t\in g$ by $j$ changes the result by $(\bar x-\bar x_g)/(2T)$, nonzero for the indicator of $g$. The joint change is zero.

For an explicit implementation store the group one-hot and $x_t\in[0,1]$ at scale $1/2$ in disjoint slots, with zero classification state. Project the label as query and apply the diagonal key multipliers $\log(1+T/|g|)/\log(1+T)$ at common inverse temperature $4\log(1+T)$. Copy the scaled scalar by value and output projections and $\rho$, clear the other slots, and double the final scalar by two identical units. This uses unit-bounded entries, row norms below one, $n=D+2$ and $O_D(T)$ dense parameters. This example computes a mean outside the asserted retrieval guarantee.

\textbf{Attenuation after a retrieval run.}
Let $\eta=\epsilon/8$ and let $\phi_i$ take values in $[0,1]$ with $\|\phi_i-f_i\|_\infty\le\eta$. Lemma~\ref{lem:compile} with the affine shrink of Appendix~\ref{sec:uniform} suffices. Put $c=\log(2T)/\eta$. Split positions into $D$ equal groups and split each group equally into tags $z=+1,-1$. For group $i$ use probabilities $p_{is}\propto\exp(-c\phi_i(x_s))$ and send the same approximations as values. Define
\[
 N=\frac1D\sum_i\sum_s p_{is}\phi_i(x_s),\qquad
 G=\frac1{DT}\sum_{i,s}\phi_i(x_s).
\]
For each $i$, the Gibbs mean decreases with the slope $c$ since its derivative is minus the variance. Thus $0\le G-N\le1$. The entropy estimate in Appendix~\ref{sec:positive} gives $|N-H|\le\eta+(\log T)/c<\epsilon/2$.

Here are all slots needed in \eqref{eq:model}. Take $\alpha=1/(4D)$ and $n=3D+4$. Store at scale $\alpha$ three $D$-vectors (group one-hot, $\phi$, blank), the two tag indicators, a blank scalar and a blank constant slot. The first classification state is zero. Project the group as query, the negative content as key and the content as value, writing into the third bank. Use $\beta=c/\alpha^2$ in both layers. With the first residual on, write $h_i$ for the scaled group bit and $u_i$ for the received scaled component. The first FF emits only
\[
 w=\sum_i\rho(u_i+h_i-\alpha),\qquad
 z_+=\alpha\ind_{\{z=+1\}},\qquad z_-=\alpha\ind_{\{z=-1\}},\qquad \alpha
\]
in the scalar, tag and constant slots. The tags are copied by $\rho$. Only the selected summand contributes, as $0\le u_i\le\alpha$. The classification row has zero scalar and tags. All old content is cleared. The final residual is off. Query with the constant and key with $(\log 3/c)z_+$, giving probabilities $P_s=3/(2T)$ on positive tags and $1/(2T)$ on negative ones. Send the scalar and both tag bits. From their means under any final row $p$, output
\[
 \alpha^{-1}\E_p w+2\alpha^{-1}\E_p(z_+-z_-)-1 .
\]
On nonnegative inputs this uses copies of $\rho$ with unit output signs and bias $-1$. All affine entries are bounded by one. The initial norm is at most $\alpha\sqrt{D+2}$ and the next norm at most $\alpha\sqrt3$. Even the intermediate residual sum has norm at most $\alpha\sqrt{2D+2}$. The dense count, including the position table, classification state, zero entries, copies and temperature slots, is $O_{d,D,K}(T+\epsilon^{-p_{d,D}})$.

The row $P$ gives every group mass $1/D$ and $\E_P z=1/2$, so the original answer is $N$. Uniformizing all first rows replaces the scalar mean by $G$ under either $j$ or $P$. For $p=(1-\lambda)j+\lambda P$ the answer becomes $G+\lambda-1$. Choose $\lambda=1+N-G\in[0,1]$. The only possibly nonzero centered row is $\lambda(P-j)$. The controller has access to $N$ outside the altered computation. This does not construct a self-contained rank-one retrieval network.

\textbf{A fixed codebook.}
Use the midpoints of $\lceil1/\epsilon\rceil$ equal intervals of $[0,1]$. The output moves by at most $\epsilon/2$. Conversely keep this decoder $G+\lambda-1$ and allow any fixed set of at most $2^b$ mixing coefficients. Take $D=2$, $d=1$, $f_i(x)=(x-i/3)^2$ and half the data at each of $1/2\pm t$ for $0\le t\le1/6$. With exact values the uniform mean is $G_0=1/36+t^2$, while $H=(1/6-t)^2$. Hence $1+H-G_0=1-t/3$ runs over an interval of length $1/18$. If $|G-G_0|\le\delta$, any successful coefficient lies within $\epsilon+\delta$ of that ideal value. Covering the interval forces
\[
 2^b\,2(\epsilon+\delta)\ge 1/18 .
\]
Here $\delta=\eta$ suffices by construction. In particular linear interpolation at mesh at most $2\sqrt\eta$ keeps these quadratics in $[0,1]$ with error at most $\eta$ by the quadratic interpolation formula. These bits count only a choice from this codebook. They do not measure the cost of computing the choice or lower-bound general interventions.
\end{proof}

\section{Reproducible finite checks}\label{sec:checks}
The supplement includes thirteen standard-library Python programs and their expected logs. These checks address particular failure modes of the proof. The continuum and asymptotic statements rely on the arguments above.

\begin{itemize}
\item[$\bullet$] \texttt{robustness.py} enumerates 4,096 binary arrays with missing diagonal, of which 406 meet the local restriction test. It checks perturbed rank-two examples, 768 reservoir identities, 1,600 record reconstructions (640 with previously excluded queries), 5,298 cuts, 80 block supplies and 54 cross-layer comparisons. Negative controls include a singular test after deleting a heavy owner, a false determinant obtained by mixing inputs and 320 failures when fixed queries are omitted. These are small algebraic tests of Appendix~\ref{sec:robust}.
\item[$\bullet$] \texttt{signed.py} verifies 38 rational three-layer signed determinants, 2,736 earlier-row identities, 2,622 compatible assignments for the mass bound and 32 nested cut comparisons. It checks the conversion from signed columns to ordinary minors, and rejects an inverse perturbation estimate missing a later block factor.
\item[$\bullet$] \texttt{spanlaw.py} tests 224 stochastic propagation steps and 588 squared influence inequalities. It verifies 924 reciprocal detectors, including 108 hits at $u=T$, and detects failures when the inverse or normalization is removed. It exhausts 1,360 unequal-weight response vectors on a four-value grid, including 1,300 with ties, checks 12 group roundings and exhibits a label collision for equal weights. It also tests 792 endpoint inequalities and detects 323 failures with single instead of doubled roots.
\item[$\bullet$] \texttt{bounds.py} compares 7,803 exact exponent triples and 192 truncation scales, and tests 390 level thinnings. It checks the cost of using a vector output, the support factor for a singular value and a failure of inferring a common value cut from disjoint local alphabets.
\item[$\bullet$] \texttt{cells.py} enumerates 6,245 words and 12,094 prefix nodes including shorter lists, with 685 original-block prefix resets. It checks 440 indicator moment bounds, subdivision boundaries and failures from omitting the ordered coarse list.
\item[$\bullet$] \texttt{stack.py} works over rational weights. It checks 208 minors after three successive table restrictions and block merges, and 704 perturbed triangular matrices. These are auxiliary, single-column algebraic tests. Controls include using the incompatible option of a self key as the maximum, choosing a weak pivot despite a stronger column, relabelling a previous column after a merge and perturbing an early row at the last layer's tolerance.
\item[$\bullet$] \texttt{merge.py} checks 101 digit bundles, 1,000 choices of an upper-half pivot with repeated levels, and an additive-position pair swap. It includes failures for non-nested digit activations and a missing spacer strip. \texttt{precision.py} uses 48 small alphabet bundles and 600 final pair tests. Reusing a level for different positions or leaving a common prefix unchanged can destroy the final gap.
\item[$\bullet$] \texttt{refine.py} checks 3,696 refinement rounds with perturbations of either sign, including interval endpoints, and 80 nonlinear joint expansions. Removing the logarithmic offset can leave several partial segments at once. This breaks the telescoping identity for nonlinear functions.
\item[$\bullet$] \texttt{thermal.py} checks 8,910 exact dyadic product summands, 135 moderate-ratio numerical response and inverse cases, 20 two-grid endpoint tests, 123 relative spline bounds and 24 examples with compensated values. A missing lower margin and omitted score compensation are tested separately. The floating-point probe omits negligible terms when the inner log exponential exceeds 50 and does not attempt a finite-precision inversion at the extreme theoretical scales.
\item[$\bullet$] \texttt{check\_first\_query.py} verifies 3,240 pairs of words for Proposition~\ref{prop:first}. Reindexing after deletion breaks 4,050 of the 6,480 record-difference checks. Replacing a common letter at its original position preserves every difference.
\item[$\bullet$] \texttt{intervention.py} verifies five projection examples, 768 attenuations and 73 exact points on the codebook interval. After replacing the first layer by uniform reads, keeping the final row unchanged gives $G$. Its difference from the target exceeds tolerance in 549 cases, and its difference from the original output exceeds tolerance in 540. It also rejects a reversed tag sign and incorrect group normalization.
\item[$\bullet$] \texttt{envelope.py} checks 1,080 integer width and ceiling choices for Corollary~\ref{cor:error} and 576 logarithmic inequalities at small and near-endpoint widths, including $a=999/1000$. The arithmetic uses illustrative positive constants. It also checks failure of a fixed lower-bound coefficient when the budget exponent is enlarged.
\end{itemize}

No program constructs all hidden units of the Fourier approximants. These finite checks do not constitute a machine-checked proof. Training is evaluated separately.

\section{Controlled training and verification}\label{sec:training}
\subsection{Common model and accounting}
Both experiments use \eqref{eq:model} with scalar tokens, two layers, one head, all data keys, no classification key, $e_1=1$ and $e_2=0$. The initial classification state is zero. Data positions carry cyclic one-hot group labels of equal multiplicity. First queries read only these labels. Keys and values read separate slots from the labels. The first classification query is zero. The first output projection writes into blank slots and the first FF erases the local content. The last layer has zero logits and reads the mean of the resulting data rows. All gates use the hard sigmoid $\rho$.

For encoder input dimension $p$, hidden widths $w_0,w_1,w_2$ and query and value dimensions $d_\ell^q,d_\ell^v$, we charge
\begin{align*}
 M={}&Tn+n+2+(p+1)w_0+(w_0+1)n+2n\sum_{\ell=1}^2(d_\ell^q+d_\ell^v)\\
 &+(n+1)w_1+(w_1+1)n+(n+1)w_2+w_2+1 .
\end{align*}
This includes the position table, classification state, two temperature slots even when tied, homogeneous projections, FF biases, zeros and replicated units. We also report optimizer tensor size, coordinates with an unmasked path to the output, and the latter count less elementary simplex or normalization redundancies. These counts need not equal the dimension of the realized function class.

For $c_j$ identical keys and values, their total probability equals the softmax at logits $z_j+\log c_j$ on distinct entries. Repetition counts implement this batching identity and are never features. We evaluate identical queries once. The controls independently expand every row on small matrices, including classification queries, and compare the outputs, probabilities and singular values or ranges.

\subsection{A. Learning which feature to retrieve}\label{sec:trainA}
Use the average of three full-set minima with $f_i=d_i^2$ and $d_i(x)=x,1-x,|2x-1|$ in that order. Set
\[
 T\in\{24,96,384\},\quad k\in\{0,1,2,4,8,16,32\},\quad n=9+6k,\quad \epsilon=T^{-5/8}.
\]
The three distances are supplied by the architecture. A learned increasing spline $\phi_i$ on $d_i$ starts at zero and has 16 equal segments with increments given by a softmax. Initial logits are log increments of $.65d^2+.35d$ plus independent Gaussian noise of standard deviation $.07$. For $j=0,\ldots,k-1$ define $H_{ij}=\rho(1/2+(c_{ij}-d_i)/w_{ij})$. In the interval $[\sqrt{j/k},\sqrt{(j+1)/k}]$ train a center at fraction $.31$ to $.69$ and a width of $.08$ to $.56$ times the interval length. At $k=0$ there are no such channels.

\paragraph{Entire forward map.}
Let $a$ index the three query groups, $i$ the three features and $t$ a data key. Write $W,B$ for two nonnegative row-stochastic $3\times3$ matrices, $\ell=\lceil\sqrt{1+6(k+1)}\rceil$, $\alpha=1/\ell$, $C=8\log(2T)/\epsilon$ and $\beta=C\ell^2$. Exactly $r$ groups have trainable $0<\gamma_a<C$, the rest have $\gamma_a=0$. With bars indicating means under the specified query,
\begin{align}
 z_{at}&=-\gamma_a\sum_i W_{ai}\phi_i(d_i(x_t)),\qquad
 p_{at}=\frac{\exp z_{at}}{\sum_u\exp z_{au}},\qquad
 \bar v_a=\sum_t p_{at}v(x_t),\nonumber\\
 u_a&=\sum_i B_{ai}\left[\pi_{i0}\overline{\phi_i}_a+
 \sum_{j=0}^{k-1}\pi_{i,j+1}\rho(1-\tau_{ij}\overline{H_{ij}}_a)\right],
 \qquad Y=b_0+\frac{a_0}{3}\sum_a u_a .\label{eq:routing}
\end{align}
Here $\pi_i$ is a probability vector, $.7T\le\tau_{ij}\le1.5T$, $.75\le a_0\le1.25$ and $|b_0|\le.15$. The $\pi_{i0}$ are one at $k=0$. Otherwise a sigmoid gives the direct weight and a softmax splits its complement. All groups receive the same bank of values, each through its own distribution.

\paragraph{What is learned.}
The fixed baseline has $W=B=I$. In the readout control $W=I$ and $B$ is learned. In the free arm every active row of $W$ and every row of $B$ is learned. Each trainable row is $x_i^2/\sum_j x_j^2$ in coordinates $i=1,2,3$, with independent $x_i$ initialized as $1+.26Z_i$ for $W$ and $1+.08Z_i$ for $B$, $Z_i$ standard normal. This parameterization includes the identity exactly and is exchangeable across features. There is no loss on correspondence, exclusivity or balance. The fit uses the scalar target alone. These matrices are network parameters fixed throughout inference.

At $r=2$ the third group is uniform. Thus the fixed baseline forgoes a direct query for $|2x-1|$. At $n=9$ we also fit the other two fixed omissions. Neither omission changes the target. At $r=0$ the readout control and free arm coincide and use the same fit. In the free arm at $r=2$, the uniform group may read any feature, and both active groups may prefer the same one. A learned division of labor is conditional on the three supplied distances, the group labels and the tied architecture.

\paragraph{Realizing the equations.}
Allocate three group slots, $3(k+1)$ transmitted features and as many blank slots, all scaled by $\alpha$. A query has coordinates $\alpha(\gamma_a/C)W_{ai}$, a key has coordinates $-\alpha\phi_i$. Identity value and output blocks copy every feature into the blanks. The residual sum has norm at most $\alpha\sqrt{1+6(k+1)}$. For unscaled group bit $h_a$, use
\[
 \rho\big(\alpha(\overline{\phi_i}+h_a-1)\big),\qquad
 \tau_{ij}\rho\big(\alpha(h_a/\tau_{ij}-\overline{H_{ij}})\big)
\]
for each possible pair $(a,i)$ on each row. The bars here use the row's probabilities. Weight by $B_{ai}\pi_{i0}$ or $B_{ai}\pi_{i,j+1}$ and sum. Only the matching group contributes, yielding the single coordinate $\alpha u_a$ and zero for the classification row. Split each outgoing threshold coefficient across $2T$ copies. The final FF applies $2\ell$ copies of $\rho$ to the scaled mean to recover the slope $a_0\ell$ and adds $b_0$.

A rising ramp of width $w$ is a difference of unit-slope hinges divided by $w$. For $|2x-1|$ use a pair on either side of $1/2$ with outgoing multiplier $2/w$. All positive arguments are at most one. A falling ramp is one minus a rising ramp. The widths satisfy $w_{ij}\ge .04/k$ when $k>0$. Hence unit entries suffice with
\begin{align*}
 (p,d_1^q,d_1^v,d_2^q,d_2^v)&=(1,3,3(k+1),1,1),\\
 (w_0,w_1,w_2)&=(128\lceil32/\ell\rceil+8k\lceil50k/\ell\rceil,\ 9(1+2kT),\ 2\ell).
\end{align*}
All arms use these shapes. The earlier diagonal realization used three group-feature pairs. Padding its six missing pairs with zeros leaves every prediction unchanged. The active coordinate count is $50+r+12k+3\mathbf1_{\{k>1\}}$ plus three per learned row of $W,B$. We exclude the constant one-entry softmax at $k=1$. Counts across caps at fixed $(T,n)$ match for dense $M$, $\beta$ and hidden widths. Across widths all three resources can change. This family has no successive-refinement guarantee.

\paragraph{Rank and specialization test different properties.}
The $T+2$ used rows consist of the first data queries and two uniform classification reads. Center over the original $T$ columns. At most $r$ distinct nonzero rows remain on any input. For a combined probability $p_{aj}$ on $c_j$ copies, use the entry $\sqrt{c_j}(p_{aj}/c_j-1/T)$ and multiply each distinct group row by $\sqrt{T/3}$. These are orthogonal compressions on spaces of equal coordinates. We include both classification rows, retain four singular values with zero padding and use absolute tolerance $10^{-10}$ in float64. Zero tail and high leading singular values alone cannot identify a retrieved feature.

For each length and seed, use 384 calibration sequences and 768 independent test sequences. Place three unique winners at distinct positions. Their respective distances are independent uniform draws on $[.005,.095]$ with a fair side for the central winner. Other tokens are uniform on $[.20,.29]$ or its reflection with equal probability. Cyclic shifts of random position triples balance each winner over all positions. Measure the probability assigned to each winner and whether it is the unique highest-probability key. Maximize the sum of calibration mean masses over injections from active groups to winners, with lexicographic tie breaking. Freeze this assignment before scoring the probe test. We require every assigned hit rate to reach $.90$ and every assigned mean mass to reach $.50$. A collision means that two independent calibration mass maximizers coincide. A weak group assigns less than $.10$ mean test mass to every winner. The three indicators are reported separately. A probe assignment never changes a prediction. A separate implementation uses linear interpolation and a direct softmax to recheck the winner masses and hit rates. The grid error criterion uses separate sequences.

\paragraph{A bound specific to the fixed baseline.}
At $k=0,r=3,W=B=I$, let $m_i,M_i$ be the extrema of $a_0\phi_i(d)-d^2$ on $[0,1]$. Check segment endpoints and quadratic vertices. Comparing minima and applying the entropy estimate in Appendix~\ref{sec:positive} bounds prediction minus target by the interval
\[
 \left[b_0+\tfrac13\sum_i m_i,\quad b_0+\tfrac13\sum_i(M_i+a_0\log T/\gamma_i)\right].
\]
For the 15 original fits, the larger absolute endpoint ranges from $.0173$ to $.0223$. This calculation uses floating point without directed rounding. It applies to the diagonal fits only and plays no role in the test criterion.

\subsection{B. Changing the gain of the detector}\label{sec:trainB}
Use $f_1=x^2$, $f_2=(1-x)^2$ and average the two minima on the first $T-s$ positions. Set $\epsilon=.05$. Let $e$ be the exclusion bit of a key. Use $J=32$ groups, one per choice of distance $d=x,1-x$ and threshold $t=(j+1/2)/16$, $0\le j<16$. Suppress the distance index below. Train $l_t=\sqrt{t-\delta_t^-}$ and $u_t=\sqrt{t+\delta_t^+}$ with $.003\le\delta_t^\pm\le.010$. For learned scores $.01\le C,P\le24$, set
\[
\begin{array}{c|ccc}
 &\phi_t & m_t &\text{logit of group }t\\ \hline
 \text{additive}&\rho((u_t-d)/(u_t-l_t)) & e & C\phi_t-Pm_t\\
 \text{joint}&\rho((u_t-d-e)/(u_t-l_t)) & 0 & C\phi_t .
\end{array}
\]
Use $P=0$ in the joint arm and when $s=0$. The additive content map finishes before the table supplies its group and exclusion bits. The joint encoder reads $e$ in a hidden preactivation. Every key remains present. The supremum of the data logit range is $C+P$ or $C$, respectively. For $d=x$, an eligible zero gives the maximum and a one, excluded if possible, gives the minimum. The classification query has range zero. The two arms agree at $s=0$.

For the matching group let $\mu_t$ denote the attention mean of $\phi_t-m_t$. With unscaled group bits $h_t$, the first FF produces the scaled version of
\[
 y_t=\rho\big(g(\mu_t+h_t-1-\zeta_t)\big),\qquad
 0\le\zeta_t\le.02,\qquad g\in\{2,4,8\}.
\]
On a row in a different group, use that row's mean in place of $\mu_t$. Since the mean is at most one, the gate then vanishes. The output is $1+b-J^{-1}\sum_t w_t\rho(g(\mu_t-\zeta_t))$. The bias satisfies $|b|\le.001$. Normalize entries in $[.9985,1.0015]$ to norm $\sqrt J$ to obtain $w$. Thus $\max_t|w_t-1|<.0031$. Varying $g$ changes the mean required for saturation by a factor of four after subtracting $\zeta_t$.

\paragraph{Exact gain.}
Use $n=5J$, $\alpha=1/12$, $\beta=24/\alpha^2$. Store $\alpha(h,\phi,m,0,0)$ and send the $\phi,m$ blocks to the blanks by coordinate projection and injection. The post-residual norm is at most $\alpha\sqrt{1+4J}<1$. Queries copy the group block, keys use coefficients $C/24,-P/24$. For $X_t=\alpha(\mu_t+h_t-1-\zeta_t)$ the matching output coordinate on this domain is
\[
 g\,[\rho(X_t)-\rho(X_t-\alpha/g)] .
\]
The bracket has slopes in $\{-1,0,1\}$ on the entire line and slope one on $(0,\alpha/g)$. The two preactivations for $t$ read $\alpha(h_t,\bar\phi_t,\bar m_t)$ with coefficients $(1,1,-1)$, where bars denote attention means and $\mu_t=\bar\phi_t-\bar m_t$. The offset $\zeta_t$ enters the bias. The triples are disjoint across $t$. Thus the realized FF on the ambient space has $\Lip(G_1)=g\sqrt3$, attained on an open linear region. The row norm is at most $\alpha\sqrt J$. The second uniform mean goes through a second projection and injection of norm one. Its scalar readout $1+b-\alpha^{-1}\sum_t w_t\rho(\cdot)_t$ has global Lipschitz constant $12\sqrt J$, attained when all coordinates lie in $(0,1)$. As $b_2=B_*=0$,
\[
 q_*=Q_*=(1+2g\sqrt3)(1+24\sqrt{32}).
\]
For $g=2,4,8$ these are $1084.297,2031.829,3926.894$ to three decimals, with respective caps $q=1088,2048,3936$ for both arms. These are gains of the specified full maps. The theorem concerns an infimum over a larger class of networks. In particular, neither its small-accuracy threshold nor $q_\epsilon$ is calibrated by these numbers.

\paragraph{Entry and size checks.}
Two hinges with arguments $(u_t-d)/2$ and $(l_t-d)/2$, subtracting $e/2$ for the joint model, give the scaled feature after differencing and multiplying by $2\alpha/(u_t-l_t)$. The gap is at least $.003$, so 56 copies per hinge suffice. The joint table supplies $e/2$ and $J$ scaled group bits, with one hidden copy per bit. Use $g$ copies of each first FF hinge and 13 per label in the final FF, plus one constant for the intercept. Thus $(d_1^q,d_1^v,d_2^q,d_2^v)=(J,2J,J,J)$ and
\[
 p=1+I(J+1),\qquad (w_0,w_1,w_2)=((112+I)J,2gJ,13J+1),
\]
where $I=1$ for joint and zero otherwise. The active coordinate count is $4J+2$ plus one if $P$ is enabled. The gain budget matches across encodings. The joint encoder uses a larger input layer and the number of first FF copies grows with $g$.

\paragraph{A sufficient uniform error test for each fitted network.}
Let $v_i$ be the eligible minimum of the squared distance. If $v_i\ge t+.010$ then all eligible features vanish and all excluded values $\phi_t-m_t$ are nonpositive. The matching response is zero. If $v_i\le t-.010$, at least one eligible feature equals one. To force the response to one, it suffices to have $\mu_t\ge u=1/g+.02$. These three sufficient thresholds are $.52,.27,.145$, strictly between zero and one.

Subtract $u$ from each value and divide the unnormalized sum by $e^C$. A unit eligible feature contributes $1-u$. For $h>0$ define
\[
 D_C(h)=\max_{0\le v\le1}(h-v)e^{C(v-1)}
 =\begin{cases}
 h e^{-C} & Ch\le1,\\
 h-1 & C(h-1)\ge1,\\
 e^{-1+C(h-1)}/C & \text{otherwise}.
 \end{cases}
\]
The derivative has the sign of $C(h-v)-1$, so these are the two boundary values and the value at the clipped stationary point. Each other eligible key costs at most $D_C(u)$. An excluded additive key costs at most $e^{-P} D_C(1+u)$, including when the maximum is interior. A joint excluded key has feature zero, so its cost is $u e^{-C}$. Consequently it suffices that
\[
 1-u-(T-s-1)D_C(u)-s
 \begin{cases}
 e^{-P}D_C(1+u)&\text{additive},\\
 u e^{-C}&\text{joint}
 \end{cases}
 >0 .
\]
For each stored score $z$ use the rational value $\max(0,\lfloor1000z\rfloor-1)/1000$. The verifier checks that this rational is at most the binary input. Decreasing $C$ cannot decrease the maximum because it suffices to maximize over $v\le h$. Likewise decreasing $P$ cannot decrease the cost. In each resulting branch every exponential has form $e^{-x}$ with $x\ge0$. Replace it by the upper bound $1/\sum_{j=0}^{49}x^j/j!$ in rational arithmetic. The reported margin is the resulting lower bound. The two verifiers use separate implementations of the clipped extrema and polynomial evaluation.

A positive margin forces the correct saturated response outside the ambiguous band of radius $.010$. The fractional count of midpoints above either $v_i\pm.010$ differs from the corresponding clipped interval length by at most $1/32$, including ties. The unweighted prediction therefore differs from the target by at most $1/32+.010$. Restoring $w$ and $b$ adds at most $.0031+.001$, giving $.04535<.05$ in real arithmetic at each of the three slopes. A nonpositive margin alone gives no verdict. Appendix~\ref{sec:stress} gives direct violations for 57 of the 610 scalar-only fits. The certificate uses the prescribed analytic bounds on the nonscore parameters, independently of the sampled maximum.

\subsection{Optimization, test streams and decision rules}\label{sec:trainprotocol}
\paragraph{Training.}
We used float64 on CPU with one numerical thread per fit, PyTorch 2.15.0 and NumPy 2.5.4. Every cell used seeds $103,211,307,401,503$. We optimized by Adam with moments $(.9,.999)$, stabilizer $10^{-8}$, fresh batches of 48 and a cosine multiplier from 1 toward $.08$. In A the initial rates were $.048$ on slope and direct-mixture logits, $.026$ on the new routing coordinates, $.014$ elsewhere. In B they were $.065$ on $C,P$ and $.018$ elsewhere. All runs use their final iterate with no selection. A has 3,200 updates. At the largest $T$ and smallest $g$ the positive margin in B was still increasing near 3,200 steps in development. We chose 6,400 updates for every new B run before evaluating the new test stream.

For batch errors $e_b$ define $\mathcal L=\operatorname{mean}(e_b^2)+.5\sqrt{\operatorname{mean}(e_b^4)+10^{-20}}$. A minimizes $\mathcal L$. Both B objectives add $.00012R$ to favor smaller range. The auxiliary objective also adds $.05(\operatorname{mean}Z+\max Z)$ with
\[
 Z_{bt}=\mathbf1_{\{v_i\le t-.010\}}\,(1/g+.15-\mu_t)_+^2
\]
for each training sequence and threshold of component $i$. This uses true threshold labels, and recovers a target of $.40$ at $g=4$. The required mean changes with $g$, so this experiment varies the auxiliary objective along with the gain. The scalar-only control uses just $\mathcal L+.00012R$ at every $g$. Neither objective uses the analytic certificate, predicted log laws or any test inputs. Both retain the distance and threshold features of the detector.

\paragraph{What is paired.}
At each $(T,s)$ the arms and budgets share the same training draws and test inputs within an experiment. For A take $s=0$. Starting content and scalar parameters agree where shapes match. The same five initialization seeds are reused across lengths. Thus counts across lengths are descriptive, with no assumption of independent replications. The optimizer cycles through finite-support sequences with multiplicities. These include singleton changes, rare extrema and near ties, with narrow clusters in A and detector edges and excluded competitors in B. The code specifies initial distributions and the eight-batch cycle. Two development seeds ($71119,84689$) are excluded. The experimental protocol and evaluation code were hashed locally before the new test stream. All data are generated, with distinct stream keys for training, development, probe calibration, probe testing and held-out errors.

A reuses 315 earlier fixed fits, trains 315 readout controls, 210 additional free fits and 30 other fixed omissions. B crosses $T=16\,384,65\,536,262\,144$ with all three $g$ and takes the distinct values
\[
 s\in\{0,q/4,q,2q,4q,T/2,3T/4\},\qquad s\le3T/4 .
\]
The 61 triples, two encodings, two objectives and five seeds give 1,220 fits, training both arms even at $s=0$. We re-evaluate the 80 historical controls ($T=65\,536$, $g=4$, 3,200 steps) separately on this held-out stream. Endpoints are shared controls. Unless specified, test errors use this stream and exclude the probe in Appendix~\ref{sec:stress}.

\paragraph{Held-out errors.}
A uses 1,024 sequences per stratum (i.i.d.\ uniform, few rare tokens, near ties, one-token changes, narrow clusters), 257 constants including both endpoints and one sequence with all three minimizers. B uses 16 i.i.d.\ uniform sequences, 512 each with few rare values, near ties, one-token changes, outside competitors, detector edges and mixed multiplicities, and two endpoints. Near ties place two distances within $10^{-3}$. We score one-token pairs individually and report difference errors separately. Training omits fully i.i.d.\ uniform sequences. Controls force error at least $1/3$ in A and $1/4$ in B for any constant.

Passing requires all held-out absolute errors within tolerance and compliance with rank and gain caps. In A we report the smallest grid dimension passing for all five seeds, without extrapolation or assumed monotonicity. In B separate flags track held-out passes and certificates across all ten networks, retaining every range. Paired differences use per-seed values, including maxima possibly attained on different inputs. We report sample standard deviations. The supplement gives predictions, strata, numerical rank histograms, probe matrices, score decompositions, fixed-budget and fixed-length contrasts and paired input hashes.

\paragraph{B results.}
The largest original held-out error was $.04213$ without threshold labels ($T=262\,144,g=2,s=T/2$, joint, seed 211) and $.03497$ with labels ($T=262\,144,g=8,s=q$, additive, seed 401), both on mixed inputs. Margins exceeded $.127$ with labels and were negative without. The post hoc probe found 57 scalar-only violations (47 after merging identical pairs at $s=0$). The signed bias $b$ exceeded $.00095$ in 610/610 supervised and 326/610 scalar-only fits, compared with 13/80 earlier fits. We charge $.001$ throughout.

\newcommand{\widthdata}{%
24 & 0 & 21 & 21 & 21 & 21, 21, 21, 21, 21 & .3265 & $.3223\pm .0037$ & 5/5 \\
 & 2 & 15 & 15 & 15 & 15, 15, 15, 15, 15 & .1927 & $.1772\pm .0154$ & 5/5 \\
 & 3 & 9$^\dagger$ & 9$^\dagger$ & 9$^\dagger$ & 9, 9, 9, 9, 9 & .0095 & $.0087\pm .0008$ & 0/5 \\
\midrule
96 & 0 & 57 & 57 & 57 & 57, 57, 57, 57, 57 & .3388 & $.3363\pm .0021$ & 5/5 \\
 & 2 & 57 & 57 & 57 & 33, 33, 33, 33, 57 & .1836 & $.1752\pm .0054$ & 5/5 \\
 & 3 & 9$^\dagger$ & 9$^\dagger$ & 9$^\dagger$ & 9, 9, 9, 9, 9 & .0093 & $.0085\pm .0007$ & 0/5 \\
\midrule
384 & 0 & 201$^\dagger$ & 201$^\dagger$ & 201$^\dagger$ & 201, 201, 201, 201, 201 & .3449 & $.3415\pm .0029$ & 5/5 \\
 & 2 & 105 & 201$^\dagger$ & 201$^\dagger$ & 201, 201, 201, 105, 201 & .2094 & $.1910\pm .0173$ & 5/5 \\
 & 3 & 9$^\dagger$ & 9$^\dagger$ & 9$^\dagger$ & 9, 9, 9, 9, 9 & .0131 & $.0103\pm .0016$ & 0/5 \\
}
\newcommand{\omissiondata}{%
24 & $x$ & .2684 & $.2499\pm .0112$ & 5/5 &  &  &  \\
 & $1-x$ & .2675 & $.2488\pm .0130$ & 5/5 &  &  &  \\
 & $|2x-1|$ & .2417 & $.2288\pm .0165$ & 5/5 & $.1704\pm .0127$ & $.1772\pm .0154$ & $.0068\pm .0067$ \\
\midrule
96 & $x$ & .2745 & $.2631\pm .0077$ & 5/5 &  &  &  \\
 & $1-x$ & .2721 & $.2615\pm .0085$ & 5/5 &  &  &  \\
 & $|2x-1|$ & .2439 & $.2354\pm .0106$ & 5/5 & $.1706\pm .0096$ & $.1752\pm .0054$ & $.0047\pm .0058$ \\
\midrule
384 & $x$ & .2738 & $.2693\pm .0039$ & 5/5 &  &  &  \\
 & $1-x$ & .2724 & $.2667\pm .0048$ & 5/5 &  &  &  \\
 & $|2x-1|$ & .2481 & $.2398\pm .0108$ & 5/5 & $.1841\pm .0202$ & $.1910\pm .0173$ & $.0069\pm .0308$ \\
}
\newcommand{\roledata}{%
9 & 0 & 0 & 5 & 15 & 0 & 15 & 15 & 0 & 0 & 0 \\
15 & 5 & 15 & 0 & 0 & 0 & 15 & 15 & 0 & 0 & 0 \\
21 & 5 & 15 & 0 & 0 & 0 & 15 & 15 & 0 & 0 & 0 \\
33 & 9 & 13 & 0 & 2 & 0 & 15 & 15 & 0 & 0 & 0 \\
57 & 10 & 12 & 0 & 3 & 2 & 15 & 11 & 0 & 3 & 4 \\
105 & 11 & 0 & 2 & 14 & 11 & 15 & 5 & 1 & 8 & 10 \\
201 & 15 & 0 & 13 & 15 & 15 & 15 & 3 & 1 & 12 & 12 \\
}
\newcommand{\stratumdata}{%
24 & 9 & 0 & .2291 & .3203 & .3061 & .3263 & .3013 & .3265 & .5880 & -- & $.3136\pm .0041$ \\
 &  & 2 & .0706 & .1927 & .1863 & .1376 & .1015 & .1303 & .2117 & 2.708 & $.1685\pm .0158$ \\
 &  & 3 & .0049 & .0071 & .0057 & .0087 & .0095 & .0059 & .0103 & 2.641 & -- \\
\addlinespace[2pt]
 & 201 & 0 & .0088 & .0143 & .0130 & .0145 & .0116 & .0119 & .0186 & -- & $.0001\pm .0017$ \\
 &  & 2 & .0085 & .0120 & .0149 & .0153 & .0124 & .0176 & .0186 & .053 & $.0021\pm .0017$ \\
 &  & 3 & .0097 & .0121 & .0131 & .0140 & .0115 & .0136 & .0184 & .011 & -- \\
\midrule
96 & 9 & 0 & .1966 & .3183 & .3172 & .3368 & .3247 & .3388 & .5956 & -- & $.3278\pm .0020$ \\
 &  & 2 & .0465 & .1769 & .1836 & .1623 & .1124 & .1438 & .2636 & 5.598 & $.1667\pm .0057$ \\
 &  & 3 & .0038 & .0085 & .0082 & .0093 & .0042 & .0062 & .0101 & 5.566 & -- \\
\addlinespace[2pt]
 & 201 & 0 & .0047 & .0139 & .0144 & .0154 & .0146 & .0142 & .0207 & -- & $.0001\pm .0023$ \\
 &  & 2 & .0048 & .0158 & .0133 & .0142 & .0134 & .0154 & .0202 & .173 & $.0007\pm .0014$ \\
 &  & 3 & .0051 & .0126 & .0146 & .0153 & .0117 & .0121 & .0175 & .086 & -- \\
\midrule
384 & 9 & 0 & .1810 & .3157 & .3193 & .3444 & .3373 & .3449 & .5955 & -- & $.3312\pm .0029$ \\
 &  & 2 & .0380 & .1879 & .2094 & .1581 & .1497 & .1543 & .2615 & 11.284 & $.1807\pm .0161$ \\
 &  & 3 & .0022 & .0092 & .0095 & .0131 & .0038 & .0064 & .0139 & 11.268 & -- \\
\addlinespace[2pt]
 & 201 & 0 & .0053 & .0142 & .0135 & .0153 & .0144 & .0113 & .0222 & -- & $.0021\pm .0011$ \\
 &  & 2 & .0045 & .0154 & .0152 & .0145 & .0152 & .0131 & .0224 & .058 & $.0023\pm .0010$ \\
 &  & 3 & .0044 & .0127 & .0122 & .0130 & .0120 & .0111 & .0179 & .244 & -- \\
}
\newcommand{\budgetdata}{%
\multicolumn{13}{@{}l}{\textit{With positive threshold labels}}\\
16384 & 2 & .0313 & 70/70 & 70/70 & 15.77 & 13.05 & 7.34 & 8.69 & 9.42 & 10.17 & 10.79 & 11.16 \\
 & 4 & .0329 & 60/60 & 60/60 & 10.59 & 8.51 & 6.97 & 8.32 & 8.93 & 9.43 & 9.43 & 9.29 \\
 & 8 & .0338 & 60/60 & 60/60 & 9.00 & 7.57 & 6.98 & 8.20 & 8.57 & -- & 8.58 & 8.33 \\
\addlinespace[2pt]
65536 & 2 & .0310 & 70/70 & 70/70 & 18.20 & 14.11 & 7.29 & 8.67 & 9.39 & 10.12 & 12.14 & 12.53 \\
 & 4 & .0341 & 70/70 & 70/70 & 12.37 & 8.90 & 6.93 & 8.33 & 8.98 & 9.69 & 10.83 & 10.80 \\
 & 8 & .0341 & 70/70 & 70/70 & 10.54 & 7.73 & 6.93 & 8.30 & 8.93 & 9.51 & 9.91 & 9.72 \\
\addlinespace[2pt]
262144 & 2 & .0319 & 70/70 & 70/70 & 20.70 & 15.21 & 7.25 & 8.57 & 9.28 & 10.00 & 13.44 & 13.94 \\
 & 4 & .0339 & 70/70 & 70/70 & 14.15 & 9.30 & 6.89 & 8.26 & 8.96 & 9.64 & 12.24 & 12.29 \\
 & 8 & .0350 & 70/70 & 70/70 & 12.09 & 7.89 & 6.88 & 8.23 & 8.93 & 9.60 & 11.28 & 11.09 \\
\midrule
\multicolumn{13}{@{}l}{\textit{Scalar loss and range penalty only}}\\
16384 & 2 & .0381 & 70/70 & 0/70 & 9.71 & 7.00 & 6.95 & 8.29 & 8.91 & 9.44 & 9.69 & 9.40 \\
 & 4 & .0331 & 60/60 & 0/60 & 8.61 & 6.53 & 6.48 & 7.77 & 8.31 & 8.60 & 8.60 & 8.31 \\
 & 8 & .0344 & 60/60 & 0/60 & 7.77 & 6.34 & 6.26 & 7.45 & 7.76 & -- & 7.76 & 7.47 \\
\addlinespace[2pt]
65536 & 2 & .0410 & 70/70 & 0/70 & 11.10 & 7.00 & 6.97 & 8.34 & 9.02 & 9.68 & 11.07 & 10.79 \\
 & 4 & .0346 & 70/70 & 0/70 & 10.00 & 6.54 & 6.51 & 7.86 & 8.53 & 9.16 & 9.99 & 9.70 \\
 & 8 & .0342 & 70/70 & 0/70 & 9.16 & 6.35 & 6.31 & 7.65 & 8.28 & 8.83 & 9.15 & 8.86 \\
\addlinespace[2pt]
262144 & 2 & .0421 & 70/70 & 0/70 & 12.48 & 7.00 & 6.98 & 8.36 & 9.05 & 9.74 & 12.46 & 12.17 \\
 & 4 & .0365 & 70/70 & 0/70 & 11.39 & 6.54 & 6.51 & 7.89 & 8.58 & 9.26 & 11.37 & 11.08 \\
 & 8 & .0341 & 70/70 & 0/70 & 10.55 & 6.36 & 6.33 & 7.70 & 8.38 & 9.05 & 10.53 & 10.24 \\
}
\newcommand{\changedata}{%
16384 & 2 & $-1.239$ & .432 & $-.808$ & $-1.176$ & $10.789\pm .039$ & 8.645 & $11.158\pm .024$ & 0/5 \\
16384 & 4 & $-.885$ & .409 & $-.476$ & $-.341$ & $9.425\pm .023$ & 7.816 & $9.290\pm .024$ & 5/5 \\
16384 & 8 & $-.740$ & .425 & $-.315$ & $-.071$ & $8.577\pm .018$ & 7.452 & $8.333\pm .010$ & 5/5 \\
65536 & 2 & $-1.252$ & .438 & $-.814$ & $-1.201$ & $12.138\pm .055$ & 8.701 & $12.525\pm .045$ & 0/5 \\
65536 & 4 & $-.882$ & .415 & $-.467$ & $-.437$ & $10.826\pm .027$ & 7.993 & $10.796\pm .032$ & 4/5 \\
65536 & 8 & $-.746$ & .429 & $-.317$ & $-.124$ & $9.912\pm .014$ & 7.679 & $9.719\pm .007$ & 5/5 \\
262144 & 2 & $-1.150$ & .444 & $-.706$ & $-1.209$ & $13.439\pm .072$ & 8.639 & $13.942\pm .042$ & 0/5 \\
262144 & 4 & $-.878$ & .419 & $-.459$ & $-.510$ & $12.240\pm .026$ & 8.065 & $12.290\pm .012$ & 0/5 \\
262144 & 8 & $-.770$ & .414 & $-.357$ & $-.163$ & $11.285\pm .018$ & 7.749 & $11.091\pm .033$ & 5/5 \\
\midrule
Prior 65536 & 4 & $-.874$ & .416 & $-.458$ & $-.431$ & $10.835\pm .010$ & 8.002 & $10.808\pm .016$ & 5/5 \\
}

\clearpage
\subsection{A. Separating query learning, readout freedom and width}\label{sec:trainresultsA}
\begin{table}[ht]
\centering
\caption{First passing dimension on the grid $9,15,21,33,57,105,201$. Each of the first three arms must pass on all five seeds at that width. A dagger marks either grid boundary and a dash means no pass. At $r=0$ the last two arms share a fit. The four rightmost columns refer to the free arm, with individual widths in seed order and the error statistics evaluated at $n=9$ regardless of success. Errors are maxima per seed.}
\label{tab:width}
\small
\begin{tabular*}{\linewidth}{@{\extracolsep{\fill}}rrrrrlrrr@{}}
\toprule
 & & \multicolumn{3}{c}{First common $n$} & & \multicolumn{3}{c}{Free arm at $n=9$}\\
\cmidrule(lr){3-5}\cmidrule(l){7-9}
$T$ & $r$ & Fixed & Readout & Free & Individual $n$ & Worst & Mean $\pm$ SD & Misses\\
\midrule
\widthdata
\bottomrule
\end{tabular*}
\end{table}

\begin{table}[ht]
\centering
\caption{All three omissions at $r=2,n=9$. The first error columns use diagonal maps. The readout control learns the decoder for the middle omission. The free arm has no specified omission. Its comparison is shown once per length, with a paired difference of maxima. No assignment was selected on these data.}
\label{tab:omit}
\small
\begin{tabular*}{\linewidth}{@{\extracolsep{\fill}}rlrrrrrr@{}}
\toprule
 & &\multicolumn{3}{c}{Fixed} &\multicolumn{3}{c}{Mean $\pm$ SD}\\
\cmidrule(lr){3-5}\cmidrule(l){6-8}
$T$ & Omitted & Worst & Mean $\pm$ SD & Misses & Readout & Free & Free $-$ readout\\
\midrule
\omissiondata
\bottomrule
\end{tabular*}
\end{table}

\paragraph{Where the small-width improvement comes from.}
At $n=9,r=2$, changing only the decoder lowers the mean of the maxima relative to the diagonal baseline by $.0585,.0648,.0557$ in order of increasing length. Freeing the query directions as well gives slightly larger means in all three comparisons (Table~\ref{tab:omit}). At $T=384$ the latter paired change is $+.0069\pm.0308$. Thus the comparison to the fixed baseline alone would misattribute a readout effect. At $r=3$ the calibration assignments stay the same across all three lengths for three of the five seeds. These assignments are used solely for diagnosis.

\paragraph{Changing the allocation.}
At $T=384$ increasing $n$ from 9 to 201 raises $M$ from $19\,355$ to $94\,904\,995$, $w_1$ from 9 to $221\,193$ and $\beta$ from about $19\,722$ to $493\,055$. These counts include the dense nine-pair allocation even for diagonal maps. At $n=9$ the free arms have 59, 67 and 71 active optimizer coordinates for caps $0,2,3$ before removing normalization redundancies. The two-query readout control has 61. Fixed-width comparisons hold the dense shapes constant but still differ in the number of trainable coordinates.

\paragraph{Error accounting.}
The largest error was $.37572$ on rare extrema at $T=96,n=9,r=0$ (fixed, seed 503). Among new fits the largest was $.34495$ on controls at $T=384,n=9,r=0$ (learned readout, seed 307). The miss counts were 107/315 for the original diagonal weights (109/315 on their earlier test), 30/30 for the extra omissions, 112/315 for the readout controls and 50/210 for additional free fits. At $T=384,r=2$ the fixed baseline reached the grid criterion at $n=105$, while both learned decoders first passed at 201 (Table~\ref{tab:width}). Inclusion of the diagonal weights in the free model does not guarantee that Adam will find them.

\clearpage
\subsection{A. Does success imply specialization?}\label{sec:roles}
\begin{table}[ht]
\centering
\caption{Free queries, 15 fits per cap and width (three lengths, five seeds). Each entry counts fits. Spec.\ requires the frozen assignment to pass both probe criteria. Coll.\ counts collisions and Weak counts fits with at least one weak group. The final column of each block counts error passes that fail the specialization test. These events can overlap.}
\label{tab:roles}
\small
\begin{tabular*}{\linewidth}{@{\extracolsep{\fill}}rrrrrrrrrrr@{}}
\toprule
&\multicolumn{5}{c}{$r=2$}&\multicolumn{5}{c}{$r=3$}\\
\cmidrule(lr){2-6}\cmidrule(l){7-11}
$n$ & Pass & Spec. & Coll. & Weak & Pass only & Pass & Spec. & Coll. & Weak & Pass only\\
\midrule
\roledata
\bottomrule
\end{tabular*}
\end{table}

\begin{table}[ht]
\centering
\caption{Grid endpoints, free arm with the shared $r=0$ control. Maximum absolute errors over all five seeds per stratum. Change scores the difference within each one-token pair. Peak gives the smallest across seeds of the maximum observed $\sigma_r$ including the probes, for $r>0$. The last column compares worst errors to $r=3$ at fixed width and length (paired mean $\pm$ sample SD).}
\label{tab:hard}
\small
\begingroup
\setlength{\tabcolsep}{2.4pt}
\begin{tabular*}{\linewidth}{@{\extracolsep{\fill}}rrrrrrrrrrrr@{}}
\toprule
$T$ & $n$ & $r$ & i.i.d. & Few & Tie & Single & Narrow & Anchors & Change & Peak & Error $-$ error at $r=3$\\
\midrule
\stratumdata
\bottomrule
\end{tabular*}
\endgroup
\end{table}

\paragraph{Failing in opposite ways.}
With two active queries, all 15 fits at $n=15$ passed the probe test, but only five passed the error test. At $n=201$ the counts reverse to zero specialized and 15 accurate fits. At this width 13 of the 15 fits had a collision, and every fit had a weak group. Three-query fits all passed the error test at every width, yet 26 of 105 missed the probe criterion (Table~\ref{tab:roles}). Wide models can read threshold occupancies through diffuse attention. The probes cannot distinguish every possible alternative mechanism.

\paragraph{Rank versus retrieval.}
Every fit reached its cap numerically on at least one input. The largest excluded singular value over grid and probe tests was below $3.0\cdot10^{-15}$. At $T=384,n=9$ every free two-query fit reached $\sigma_2>11$ on some input, yet every fit had a weak group. Among these five fits the largest error was $.0380$ on i.i.d.\ sequences and $.2094$ on near ties (Table~\ref{tab:hard}). Across all 299 failures, 115 attained their worst error on a one-token pair and none on the i.i.d.\ stratum.

\clearpage
\subsection{B. Two costs and two training objectives}\label{sec:trainresultsB}
\begin{table}[ht]
\centering
\caption{Matched gains. Each row pools both arms, all $s$ and five seeds at fixed $(T,g)$. Worst and Test refer only to the original held-out set (post hoc results in Table~\ref{tab:stress}). $J_0$ denotes mean joint range at $s=0$ and $e_0=J_0-\log(T/q)$. The last six columns give mean paired differences $R_{\rm add}-R_{\rm joint}$ at the indicated $s$. A dash lies outside the domain. Coincident settings use the same fits. Scalar-only rows are sample diagnostics.}
\label{tab:budgets}
\small
\begingroup
\setlength{\tabcolsep}{2.5pt}
\begin{tabular*}{\linewidth}{@{\extracolsep{\fill}}rrrrrrrrrrrrr@{}}
\toprule
& & & & & \multicolumn{2}{c}{Full set} &\multicolumn{6}{c}{Gap at exclusion count $s$}\\
\cmidrule(lr){6-7}\cmidrule(l){8-13}
$T$ & $g$ & Worst & Test & Cert. & $J_0$ & $e_0$ & $q/4$ & $q$ & $2q$ & $4q$ & $T/2$ & $3T/4$\\
\midrule
\budgetdata
\bottomrule
\end{tabular*}
\endgroup
\end{table}

\begin{table}[ht]
\centering
\caption{Increasing exclusions from half to three quarters, with threshold supervision. Lowercase $\delta$ denotes the change in a mean coefficient or range, and subscripts $a,j$ denote additive and joint. $G_f$ is the paired range gap at $s=fT$ (mean $\pm$ sample SD). $e_{1/2}=G_{1/2}-\log(1+T/(2q))$ uses the mean gap. Falls counts seeds with smaller gaps. Prior uses 3,200 steps.}
\label{tab:change}
\small
\begingroup
\setlength{\tabcolsep}{2.5pt}
\begin{tabular*}{\linewidth}{@{\extracolsep{\fill}}rrrrrrrrrr@{}}
\toprule
$T$ & $g$ & $\delta C_a$ & $\delta P$ & $\delta R_a$ & $\delta R_j$ & $G_{1/2}$ & $e_{1/2}$ & $G_{3/4}$ & Falls\\
\midrule
\changedata
\bottomrule
\end{tabular*}
\endgroup
\end{table}

\paragraph{Residuals.}
Without threshold labels the mean full-set $R_{\rm joint}-\log(T/q)$ varied by less than $.016$ over lengths at each fixed gain. Despite this agreement, 20 of the 90 scalar-only full-set records violate $.05$ on the separate probe (Table~\ref{tab:stress}). With labels a sixteenfold length increase raised mean joint range by $4.93,3.56,3.09$ at $g=2,4,8$, compared with $\log16=2.77$. At $T=65\,536$ raising $q$ from 1088 to 3936 reduced this range by $7.66$. Across the 52 positive-exclusion settings, mean supervised gaps minus $\log(1+s/q)$ ranged from $6.66$ to $8.74$.

\paragraph{Reversals.}
From half to three quarters excluded, mean $P$ rose but mean $C_a$ fell further in all nine supervised settings (Table~\ref{tab:change}). The sign of the gap change also depends on $C_j$. The earlier fits had $\delta P=+.416$, $\delta C_a=-.874$ and $\delta C_j=-.431$, so the additive range fell by $.458$ and the gap by $.027$. These are arithmetic decompositions, with no causal attribution to the optimizer.

\clearpage
\subsection{B. A post hoc stress test}\label{sec:stress}
\newcommand{\stressrows}{%
All fits & 57/610 & 0/610 & Additive & 10/305 & 0/305 \\
$T=16\,384$ & 0/190 & 0/190 & Joint & 47/305 & 0/305 \\
$T=65\,536$ & 27/210 & 0/210 & $s=0$ & 20/90 & 0/90 \\
$T=262\,144$ & 30/210 & 0/210 & $s>0$ & 37/520 & 0/520 \\
$g=2$ & 57/210 & 0/210 & Additive, $s>0$ & 0/260 & 0/260 \\
$g=4$ & 0/200 & 0/200 & Joint, $s>0$ & 37/260 & 0/260 \\
$g=8$ & 0/200 & 0/200 & Merged & 47/565 & 0/565 \\
}

The original held-out maximum of $.04213$ does not guarantee uniform error at most $.05$. We tested one input family chosen after seeing the results. Each of the 61 settings $(T,g,s)$ contributes two objectives, two encodings and five seeds. We used all 1,220 final fits, excluding the 80 historical controls. We kept the training runs and the original held-out test unchanged.

\paragraph{One input per fit.}
Write $v^{[j]}$ for $j$ copies of $v$. For $k=(T-s-2)/2$, use
\[
 X_{T,s}=\big(\underbrace{.399369,\ .472322^{[k]},\ .528009^{[k]},\ .598712}_{T-s\ \mathrm{eligible}},\
              \underbrace{.5^{[s]}}_{\mathrm{excluded}}\big).
\]
Every $k$ is a nonnegative integer. The target is $H_T(X_{T,s})=(.399369^2+(1-.598712)^2)/2=.1602638285525$. For a given threshold query, keys of equal content and exclusion bit have identical logits and values. Their positions affect the query group but do not otherwise enter the key or value. Multiplying each contribution to both softmax sums by its multiplicity therefore gives the exact mean. Each of the 32 query groups has $T/32$ rows. The second read averages them uniformly, without a classification key, as in Appendix~\ref{sec:trainB}.

\begin{table}[ht]
\centering
\caption{Post hoc violations of the $.05$ tolerance by fitted record. Each cell gives violations divided by records in that subset. Labels denote threshold supervision. Subsets overlap. Only the last cell pair merges identical zero-exclusion fits.}
\label{tab:stress}
\small
\begin{tabular*}{\linewidth}{@{\extracolsep{\fill}}lrrlrr@{}}
\toprule
Subset & Scalar only & With labels & Subset & Scalar only & With labels \\
\midrule
\stressrows
\bottomrule
\end{tabular*}
\end{table}

\paragraph{Which fits fail?}
All 57 violations occur at $g=2$, in 10 of the 61 settings. At $s=0$, the two encodings have $e=P=0$ and the same formula. For each objective, the two fits within each of the 45 matched pairs have byte-identical parameter tensors. Counting each such pair once removes ten scalar-only violations and gives $47/565$ versus $0/565$. We make no further claim of functional distinctness. Of 305 scalar-only pairs, both arms fail in ten, only the joint arm fails in 37 (all at $s>0$), and neither fails in 258. These counts describe one selected input family. They cannot estimate a population failure rate or establish a general disadvantage of joint encoding.

\paragraph{Largest observed error.}
The scalar-only joint fit at $(T,g,s)=(262\,144,2,1088)$ with seed 211 had held-out maximum $.03858031$. On this input it predicts $.2142529941839256$ with error $.0539891656314256$. The grid's original held-out maximum came from $s=T/2$ instead. The smallest violation is $.0500671453448634$. The largest observed error bounds the supremum from below. We do not know the exact supremum. The supplement lists all 57 records in \texttt{experiments/stress/violations.csv}.

\paragraph{Numerical checks.}
We interpret stored binary64 parameters as exact numbers in the real formulas. Predictions at 36 and 72 decimal digits differed by less than $2\cdot10^{-35}$. Separately, integer interval arithmetic rounded outwards on a $10^{-36}$ grid, using integer square roots and monotone clipping. For each exponential argument $x$ we checked $|x|\le32$. At $|x|/64\le1/2$ the tail past degree 32 is at most $2/(2^{33}33!)<10^{-36}$. Six squarings and, for negative $x$, a reciprocal give the enclosure. Every 72-digit estimate lay in its interval. Error intervals had width below $1.2\cdot10^{-31}$. We count a violation only if the lower endpoint exceeds $.05$. In all other cases the upper endpoint was at most $.05$. This checks the real formula, without a guarantee for arbitrary floating-point implementations.

\paragraph{Uniform guarantees.}
The separate rational margin in Appendix~\ref{sec:trainB} exceeded $.127$ for all 610 fits with labels, certifying uniform error at most $.04535$. No scalar-only fit passed that sufficient test (maximum margin below $-.148$). The probe rules out uniform error at most $.05$ for 57 of them. It leaves the other 553 undecided. These observations about particular fits do not contradict the bounds on infima in Theorem~\ref{thm:span}.

\end{document}